%% file: mmse-bounded.tex
\pdfoutput=1
\RequirePackage{fix-cm}
\documentclass[11pt,reqno]{amsart}
\input{preamble}

\begin{document}
\title{The MMSE conjecture holds for bounded inputs}
\author{Jose Antonio Lara Benitez}
\address{Lawrence Berkeley National Laboratory, Berkeley, California, USA}
\address{Department of Statistics, University of California, Berkeley, California, USA}
\address{International Computer Science Institute, Berkeley, California, USA}
\email{jlarabenitez@lbl.gov}
\date{}
\input{sections/00_abstract}
\maketitle

\input{sections/01_introduction}
\input{sections/02_contour}
\input{sections/03_balance}
\input{sections/04_matching}
\input{sections/05_motion}
\input{sections/06_box}
\input{sections/07_passages}
\input{sections/08_common}
\input{sections/09_modes}
\input{sections/10_open}
\input{sections/11_formal}
\input{sections/12_declarations}

\input{sections/13_references}
\end{document}

%% file: preamble.tex
\usepackage[letterpaper,textwidth=6.2in,textheight=8.8in,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{longtable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{ink}{RGB}{22,65,97}
\definecolor{rust}{RGB}{166,74,32}
\usepackage[unicode,colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
 pdfauthor={Jose Antonio Lara Benitez},
 pdftitle={The MMSE conjecture holds for bounded inputs}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\e}{\mathrm e}
\newcommand{\He}{\mathrm{He}}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\DeclareMathOperator{\sgn}{sgn}

\newcommand{\id}[1]{{\small\texttt{#1}}}

\newcommand{\leantag}{manuscript-2026-12-25}
\newcommand{\leanbase}{https://github.com/JALB-epsilon/mmse-bounded/blob/\leantag/}
\newcommand{\src}[2]{\href{\leanbase lean/#1.lean\#L#2}{\id{#1}}}

\newcommand{\lean}[1]{\leavevmode\marginpar[\raggedleft\hyperlink{lean:#1}{\footnotesize\textsf{Lean}}]{\raggedright\hyperlink{lean:#1}{\footnotesize\textsf{Lean}}}\ignorespaces}
\makeatletter\AtBeginDocument{\@mparswitchfalse}\makeatother

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.4em,itemsep=2pt}
\allowdisplaybreaks[1]

\tikzset{
 figlabel/.style={font=\footnotesize},
 axis/.style={-{Stealth[length=5pt]},black!45,line width=.5pt},
 to/.style={-{Stealth[length=4.5pt]},black!65,line width=.6pt,rounded corners=4pt},
}
\newcommand{\figcross}[2][]{\draw[line width=.8pt,#1] (#2) ++(-2.4pt,-2.4pt)--++(4.8pt,4.8pt)
 (#2) ++(-2.4pt,2.4pt)--++(4.8pt,-4.8pt);}

%% file: sections/00_abstract.tex
\begin{abstract}
Let $X$ be a bounded real random variable, observed as $\sqrt s\,X+Z$ with an independent standard Gaussian noise $Z$. We prove
that the minimum mean-square error (MMSE) in estimating $X$ from this observation, as a function of the signal-to-noise ratio $s$,
determines the law of $X$ up to translation and reflection. Guo, Wu, Shamai and Verd\'u conjectured this for all inputs. In an earlier paper we showed that
the conjecture is false in general, and here we show that it is true for bounded inputs. It is enough to know the MMSE on an infinite bounded set of signal-to-noise ratios. If two bounded inputs
do not have the same law up to translation and reflection, then the absolute value of the difference of their MMSE functions is at least $s^n$ near $s=0$ for some integer $n$. We make no further
assumption on the laws: they can be discrete, singular or absolutely continuous, and they can be asymmetric. In the proof we consider the
moment generating functions of the laws weighted by $\e^{-sx^2/2}$, which solve the heat equation with time $-s$. We continue them to negative $s$ and follow their complex zeros. We show that each
zero settles at a fixed place relative to a moving real point, and that the zeros of two inputs with the same MMSE function match. A
comparison of two solutions between matched zeros then shows that the laws are equal. All numbered results have been formally verified in Lean~4.
\end{abstract}

%% file: sections/01_introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{The result}
Let $X$ be a real random variable and let $Z$ be a standard Gaussian independent of $X$. The \emph{minimum
mean-square error} (MMSE) of $X$ at the signal-to-noise ratio $s$ is
\begin{equation}\label{mmsedef}
 M_X(s)=\E\big[(X-\E[X\mid\sqrt s\,X+Z])^2\big]\qquad(s\ge0).
\end{equation}
It is the smallest mean-square error with which $X$ can be estimated from the observation $\sqrt s\,X+Z$. How much does the function $M_X$ tell
us about the law of $X$? A translation or a reflection of $X$ does not change it. We call two laws \emph{congruent} if one of
them is the image of the other under a map $x\mapsto b+\eta x$ with $b\in\R$ and $\eta\in\{-1,1\}$. In 2011 Guo, Wu, Shamai and
Verd\'u \cite[Conjecture~1]{guo} conjectured that congruence is the only ambiguity: if $M_X=M_Y$, then the laws of $X$ and $Y$
are congruent.

This is false in general. In \cite{lb} we constructed two incongruent laws of variance one with the same MMSE function, and He \cite{he} constructed
such laws that also have the same moments of every order. All these laws have unbounded support. We show in this paper that unbounded support is necessary: for bounded random variables the conjecture is true.

\begin{theorem}\label{main}\lean{main}
Let $X$ and $Y$ be bounded real random variables. The following are equivalent.
\begin{enumerate}
\item\label{m1} The laws of $X$ and $Y$ are congruent.
\item\label{m2} $M_X(s)=M_Y(s)$ for every $s\ge0$.
\item\label{m3} $M_X(s)=M_Y(s)$ for every $s$ in some infinite bounded subset of $(0,\infty)$.
\item\label{m4} There is a sequence $s_k>0$ tending to zero such that, for every integer $n\ge0$,
\begin{equation}\label{flat}
 M_X(s_k)-M_Y(s_k)=o(s_k^n)\qquad(k\to\infty).
\end{equation}
\end{enumerate}
\end{theorem}

The equivalence of \ref{m2}, \ref{m3} and \ref{m4} for bounded random variables is known \cite[Theorem~1.4]{lb}. The new statement is that they imply \ref{m1}, a question that was left open in \cite{lb,he}.

There is no other assumption on the two laws. They can have atoms, singular parts and densities, they can be asymmetric, and nothing is
known in advance about their supports. The set in \ref{m3} can be very sparse. For example, the values of $M_X$ at the points
$s=2^{-2^k}$, $k\in\N$, determine every bounded law up to congruence. In \ref{m4} the same sequence is used for all $n$, and nothing is assumed about other values of $s$. If the laws are not congruent, then \ref{m4} fails for every
sequence, and this gives a lower bound in a neighborhood of zero.

\begin{theorem}\label{separation}\lean{separation}
Let $X$ and $Y$ be bounded real random variables whose laws are not congruent. Then there are an integer $n\ge0$ and a
number $\delta>0$ such that
\[
 |M_X(s)-M_Y(s)|\ge s^n\qquad(0<s<\delta).
\]
\end{theorem}

\begin{proof}
If not, then for every $n\ge1$ there is $s_n\in(0,1/n)$ with $|M_X(s_n)-M_Y(s_n)|<s_n^n$. The sequence $(s_n)$
satisfies \eqref{flat}, and the laws are congruent by Theorem~\ref{main}.
\end{proof}

The result can also be read as a statement about entropy. By the identity of Guo, Shamai and Verd\'u \cite{immse}, the differential entropy
of $X+\sqrt t\,Z$ is
\[
 h(X+\sqrt t\,Z)=\frac12\log(2\pi\e t)+\frac12\int_0^{1/t}M_X(s)\dd s\qquad(t>0).
\]
So if $X$ and $Y$ are bounded and not congruent, then Theorem~\ref{separation} and the continuity of the MMSE imply that the difference of their MMSE functions has constant sign near zero, and hence the entropies of $X+\sqrt t\,Z$ and $Y+\sqrt t\,Z$ are
different for all sufficiently large $t$. In particular the entropies along any sequence $t_k\to\infty$ determine a bounded law up to congruence.

\subsection{Related results}
The counterexamples in \cite{lb} are constructed by a method that cancels errors across scales while all masses stay positive. We introduced it in \cite{bmsgauss} to answer a question of Braverman, Mallows and
Shepp \cite{bms}: the first absolute moments of all partial sums do not characterize the Gaussian law. The present paper goes in the opposite direction, and that method plays no role here.

Koide \cite{koide} and Badalov \cite{badalov} proved that the MMSE function identifies laws of finite support among each other. Badalov \cite{badalovtail} also showed that its values at all large $s$ identify two-point laws and uniform laws on finite arithmetic progressions among all laws of finite variance. In \cite{lb} we showed that a law of finite
support is identified among all laws of compact support by the values of its MMSE function on any infinite subset of $(0,\infty)$. For laws with
$\E\e^{\beta X^2}<\infty$ for some $\beta>0$, and in particular for bounded random variables, Koide \cite[Theorem~3.3]{koide} proved identification if both
centered laws are symmetric or if one of the moment generating functions has only imaginary zeros. For other classes of laws see \cite{ledoux,mps,yamana} and the discussion
in \cite{lb}. We do not know of an earlier result for two arbitrary bounded laws.

Two questions remain open for general bounded laws. First, the infinite set in Theorem~\ref{main}\ref{m3} is assumed to be bounded. If one of the two laws has finite support, then any infinite set is sufficient \cite{lb}, even one that tends to infinity. For two general bounded laws, however, we do not
know whether the values on an unbounded discrete set determine the law. Second, the integer $n$ in Theorem~\ref{separation} must depend on the two laws, because incongruent laws on $[0,1]$ can have as many equal moments as we like. We do not know an explicit bound for $n$ in terms of the laws.

\subsection{The idea of the proof}\label{sec:idea}
For a nonconstant bounded $X$ the function $M_X$ is smooth on $[0,\infty)$ \cite[Proposition~7]{guo} and analytic on $(0,\infty)$ \cite[Lemma~9.4]{lb}, but it is not analytic at zero \cite{zhang}. So the information in \eqref{flat} cannot be extended to
positive $s$ by a convergent series. We extract it by contour integrals, as in \cite{lb}. Koide \cite{koide} and Badalov \cite{badalov} use a Borel transform instead, following Zhang \cite{zhang}. For a law $\rho$ of compact support let
\begin{equation}\label{Fdef}
 F_\rho(T,z)=\int_\R\e^{Tx^2/2+zx}\dd\rho(x)\qquad(T,z\in\C).
\end{equation}
This is an entire function of two variables with $\partial_TF_\rho=\frac12\partial_z^2F_\rho$, and $F_\rho(0,\cdot)$ is the moment generating function
of $\rho$. The MMSE at $s>0$ is a Gaussian average of a rational expression in $F_\rho(-s,\cdot)$ and its derivatives, with poles at the zeros of
$F_\rho(-s,\cdot)$. We follow these zeros as $T$ changes from small to large values.

For imaginary $z$ the function $F_\rho(T,z)$ is a trigonometric integral. De Bruijn \cite{debruijn} studied how the factor $\e^{Tx^2/2}$ changes the zeros of such integrals. Csordas, Smith and Varga \cite{csv} and Rodgers and Tao \cite{rt} described the motion of the zeros by forces between pairs of zeros and used it to bound the de Bruijn--Newman constant from below. The integrands in these two papers are even. Our law $\rho$ need not be symmetric, and we follow each zero of $F_\rho$ for all times $T>0$.

The proof has four parts, and Figure~\ref{fig:map} shows how they are arranged. Sections~\ref{sec:contour}--\ref{sec:matching} reduce Theorem~\ref{main} to two theorems about zeros: every zero settles at a fixed place relative to a moving real point (Theorem~\ref{index}), and two laws with the same ends are equal if infinitely many of their zeros have the same relative place and, at all large times, the same values of two further functions
(Theorem~\ref{coincide}). Sections~\ref{sec:motion}--\ref{sec:passages} prove the first of these theorems, and Sections~\ref{sec:common}--\ref{sec:open} prove the second one.

\begin{figure}[t]
\centering
\input{figures/02_map}
\caption{How the results of the sections depend on one another. The middle row reduces Theorem~\ref{main} to Theorems~\ref{index}
and~\ref{coincide}, which are proved in the upper and in the lower row. The lower row also uses Definition~\ref{commondef} from Section~\ref{sec:matching}. Figure~\ref{fig:proof} shows the dependencies between all numbered statements.}
\label{fig:map}
\end{figure}

\emph{Equations between zeros.} Let $\mu$ and $\nu$ be the laws of $X$ and $Y$. If \eqref{flat} holds, then the
residues at the zeros of $F_\mu$ and $F_\nu$ near each point, which up to their sign we call weights, satisfy exact equations for small complex $s$ (Section~\ref{sec:contour}). Since the
reflected laws have the same MMSE functions, the opposite zeros of $\mu$ and of $\nu$ appear in the same equation. This is the difficulty:
an equation can have two terms on each side. To separate them we continue the zeros to positive time, $T=-s>0$, and let $T\to\infty$.

\emph{The place of a zero.} As $T\to\infty$, the measure $\e^{Tx^2/2}\rho$ concentrates at the two ends of the support, which we place at $\pm K$. Let
$a(T)$ be the real point at which the positive and the negative half of $\e^{Tx^2/2+a(T)x}\rho$ have the same mass. Near this point $F_\rho(T,\cdot)$ is close to a
multiple of $\cosh(K(z-a(T)))$, whose zeros are $a(T)+\ii(n+\frac12)\pi/K$ with $n\in\Z$ (Figure~\ref{fig:zeros}). The main step of the first half of the paper,
Theorem~\ref{index}, says that \emph{every} zero that we follow from $T=0$ settles at one of these points, with a fixed index $n$. The difficulty is that the half laws may approach the ends of
the support arbitrarily slowly, and that zeros can collide. But the variances of the two half laws are integrable in time (Section~\ref{sec:balance}), and this integral controls the
total motion of a single zero relative to $a(T)$ (Sections~\ref{sec:motion}--\ref{sec:passages}).

\begin{figure}[t]
\centering
\input{figures/01_zeros}
\caption{The zeros of $F_\rho(T,\cdot)$ for a law with five atoms and $K=1$, computed numerically. Above, the measure $\e^{Tx^2/2+a(T)x}\rho$, normalized. Its positive and
negative halves have the same mass, and they concentrate at the two ends, drawn as thick lines. Below, the five zeros with $-4<\im z<12$ and their paths since $T=0$. They approach the points
$a(T)+\ii(n+\frac12)\pi/K$ on the dashed lines. By Theorem~\ref{index} every zero has such an index~$n$.}
\label{fig:zeros}
\end{figure}

\emph{Common indices.} Once every zero settles at a fixed index, the terms in our equations have known sizes at late times. Comparing them, we see that either $\mu$ and $\nu$ are congruent, or after translations and a reflection infinitely many
zeros of $\mu$ and $\nu$ are matched one by one. Two matched zeros have the same index, the same weight, and the same value of a second function, whose critical points are the zeros. We call their indices common. This is done in Section~\ref{sec:matching}.

\emph{Recovery of the law.} It remains to show that two laws with infinitely many common indices are equal, which is
Theorem~\ref{coincide}. The difference of the two distribution functions has a transform $G$, which also solves the heat equation. Since the weights and the critical values agree, $G$ has a zero near each matched pair of zeros. On the vertical
segment between such a zero and its conjugate the heat equation runs backwards, and one sine function dominates as $T\to\infty$ (Figure~\ref{fig:modes}). For $\mu$ it is the sine with $2n+1$ half waves. Since $G$ is
smaller than $F_\mu$, it is dominated by a sine with fewer half waves, which grows at a smaller exponential rate. Hence $G$ is exponentially small compared with $F_\mu$. Two cases remain. If the support of $\mu$ has a gap next to
each end, then the mean square of $G$ on the segment is, up to bounded factors, a pure exponential $\e^{\varkappa^2T}$ with $\varkappa<K$. We show that the transform of a real function on a bounded interval cannot have
such a size on these segments. In the other case the variance $v$ of the half laws is not exponentially small, so it is much larger than all exponentially small errors, and we can expand
in powers of $v$. We expand the zeros and the sizes of the dominant sine functions to first order in $v$ and compare two common indices $n\ge0$ for which the dominant sines of $G$ have the same parity. All terms cancel
except for one of the exact size $v$. Its derivative is of the order $v^2$ up to exponentially small terms, and since $v$ is integrable, this is a contradiction. This is done in Sections~\ref{sec:common}--\ref{sec:open}.

\subsection{Conventions}
A \emph{law} is a probability measure on $\R$, and all laws in this paper have compact support. For a law $\rho$ we denote by $\rho^*$ its reflection, the image under $x\mapsto-x$.
We write $M_\rho$ for the MMSE function of a random variable with law $\rho$. The letters $C$ and $c$ denote positive constants, which may change from line to line.
They may depend on the laws and on fixed indices, but not on the time $T$. We put
\[
 q_n=\Big(n+\frac12\Big)\pi\qquad(n\in\Z).
\]
The word \textsf{Lean} in the margin leads from a statement to its formal version, which is listed in Section~\ref{sec:formal}.

%% file: figures/02_map.tex
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw=ink!60,rounded corners=2pt,align=center,figlabel,fill=white,
   minimum width=3.2cm,minimum height=1.36cm,inner sep=2pt},
  goal/.style={box,fill=ink!13},
  head/.style={font=\footnotesize\itshape,rotate=90}]
 \newcommand{\mapbox}[6]{
  \node[#1] (#2) at (#3) {Section~\ref{#4}\\[1pt]#5\\[1pt]#6};}
 \mapbox{box}{a}{0,2.5}{sec:motion}{Forces of zeros}{Lemmas~\ref{localrep}--\ref{global}}
 \mapbox{box}{b}{3.75,2.5}{sec:box}{Two drifts}{Lemma~\ref{box}}
 \mapbox{goal}{c}{7.5,2.5}{sec:passages}{No zero escapes}{Theorem~\ref{index}}
 \mapbox{box}{d}{0,0}{sec:contour}{Equations of zeros}{Proposition~\ref{trace}}
 \mapbox{box}{e}{3.75,0}{sec:balance}{Place of a zero}{Proposition~\ref{late}}
 \mapbox{box}{f}{7.5,0}{sec:matching}{Common indices}{Proposition~\ref{matching}}
 \node[goal] (g) at (11.25,0) {MMSE conjecture\\[1pt]for bounded inputs\\[1pt]Theorem~\ref{main}};
 \mapbox{box}{h}{3.75,-2.5}{sec:common}{Zeros of $G$}{Proposition~\ref{diffzero}}
 \mapbox{box}{i}{7.5,-2.5}{sec:modes}{One mode wins}{Propositions~\ref{close}, \ref{alone}}
 \mapbox{goal}{j}{11.25,-2.5}{sec:open}{Expansion in $v$}{Theorem~\ref{coincide}}
 \foreach \u/\v in {a/b,b/c,d/e,e/f,f/g,h/i,i/j} \draw[to] (\u)--(\v);
 \draw[to] (e.north east)--(c.south west);
 \draw[to] (c)--(f); \draw[to] (e)--(h); \draw[to] (j)--(g);
 \draw[to] (a.south)--++(0,-.57)-|(e.north);
 \node[head] at (-1.93,2.5) {Every zero settles};
 \node[head] at (-1.93,0) {Reduction};
 \node[head] at (1.82,-2.5) {Recovery};
\end{tikzpicture}

%% file: figures/01_zeros.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \c in {0,1,2} \fill[black!5,rounded corners=2pt] (\c*5.2-2.05,-4.05) rectangle (\c*5.2+2.05,3.25);
 \node[figlabel,minimum height=4mm] (a) at (0,3.55) {$T=0$};
 \node[figlabel,minimum height=4mm] (b) at (5.2,3.55) {$T=4$};
 \node[figlabel,minimum height=4mm] (c) at (10.4,3.55) {$T=16$};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (a.east)--(b.west) node[midway,yshift=7pt,figlabel,black!75]{\strut heat equation};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (b.east)--(c.west) node[midway,yshift=7pt,figlabel,black!75]{\strut heat equation};
 \begin{scope}[shift={(0.0,1.95)}]
  \draw[axis] (-1.65,0)--(1.72,0) node[above,figlabel,black,inner sep=3.5pt,xshift=-3pt]{$x$};
  \draw[rust,line width=1.9pt] (-1.250,0)--(-1.250,0.449);
  \draw[ink,line width=1.3pt] (-0.625,0)--(-0.625,0.601);
  \draw[ink,line width=1.3pt] (0.125,0)--(0.125,0.435);
  \draw[ink,line width=1.3pt] (0.750,0)--(0.750,0.467);
  \draw[rust,line width=1.9pt] (1.250,0)--(1.250,0.148);
  \node[figlabel,anchor=north,inner sep=3pt] at (-1.25,0) {$-K$}; \node[figlabel,anchor=north,inner sep=3pt] at (1.25,0) {$K$};
 \end{scope}
 \begin{scope}[shift={(-0.95,-2.0)}]
  \draw[axis] (-.85,0)--(2.67,0); \draw[axis] (0,-.8)--(0,3.3) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
  \draw[black!45,line width=.5pt,densely dashed] (0.111,-.8)--(0.111,3.05); \node[figlabel,anchor=north,inner sep=2pt] at (0.111,-.8) {$a(T)$};
  \figcross[ink,line width=1pt]{0.235,-0.681}
  \figcross[ink,line width=1pt]{0.235,0.681}
  \figcross[ink,line width=1pt]{0.000,1.571}
  \figcross[ink,line width=1pt]{0.541,1.968}
  \figcross[rust,line width=1.5pt]{2.050,2.141}
 \end{scope}
 \begin{scope}[shift={(5.2,1.95)}]
  \draw[axis] (-1.65,0)--(1.72,0) node[above,figlabel,black,inner sep=3.5pt,xshift=-3pt]{$x$};
  \draw[rust,line width=1.9pt] (-1.250,0)--(-1.250,0.775);
  \draw[ink,line width=1.3pt] (-0.625,0)--(-0.625,0.275);
  \draw[ink,line width=1.3pt] (0.125,0)--(0.125,0.152);
  \draw[ink,line width=1.3pt] (0.750,0)--(0.750,0.389);
  \draw[rust,line width=1.9pt] (1.250,0)--(1.250,0.509);
 \end{scope}
 \begin{scope}[shift={(4.25,-2.0)}]
  \draw[axis] (-.85,0)--(2.67,0); \draw[axis] (0,-.8)--(0,3.3) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
  \draw[black!45,line width=.5pt,densely dashed] (0.387,-.8)--(0.387,3.05); \node[figlabel,anchor=north,inner sep=2pt] at (0.387,-.8) {$a(T)$};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.235,-0.681) (0.247,-0.667) (0.259,-0.653) (0.272,-0.640) (0.284,-0.628) (0.295,-0.616) (0.307,-0.604) (0.318,-0.593) (0.329,-0.582) (0.340,-0.572) (0.350,-0.562) (0.360,-0.552) (0.369,-0.543) (0.379,-0.535) (0.387,-0.527) (0.396,-0.519) (0.404,-0.511) (0.412,-0.504) (0.419,-0.498) (0.426,-0.491) (0.433,-0.485) (0.433,-0.485)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.235,0.681) (0.247,0.667) (0.259,0.653) (0.272,0.640) (0.284,0.628) (0.295,0.616) (0.307,0.604) (0.318,0.593) (0.329,0.582) (0.340,0.572) (0.350,0.562) (0.360,0.552) (0.369,0.543) (0.379,0.535) (0.387,0.527) (0.396,0.519) (0.404,0.511) (0.412,0.504) (0.419,0.498) (0.426,0.491) (0.433,0.485) (0.433,0.485)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.000,1.571) (0.077,1.548) (0.143,1.526) (0.201,1.505) (0.251,1.485) (0.295,1.466) (0.332,1.447) (0.365,1.430) (0.392,1.413) (0.416,1.398) (0.436,1.383) (0.454,1.370) (0.468,1.357) (0.481,1.345) (0.492,1.334) (0.501,1.324) (0.509,1.314) (0.516,1.306) (0.522,1.297) (0.527,1.289) (0.531,1.282) (0.531,1.282)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.541,1.968) (0.581,1.986) (0.634,1.998) (0.696,2.004) (0.756,2.002) (0.797,1.993) (0.816,1.982) (0.820,1.973) (0.815,1.966) (0.807,1.961) (0.796,1.957) (0.785,1.954) (0.773,1.952) (0.762,1.951) (0.751,1.950) (0.741,1.950) (0.731,1.949) (0.722,1.949) (0.713,1.950) (0.704,1.950) (0.696,1.950) (0.696,1.950)};
  \draw[rust!45,line width=.9pt] plot coordinates {(2.050,2.141) (1.897,2.158) (1.741,2.178) (1.587,2.205) (1.442,2.238) (1.324,2.277) (1.234,2.316) (1.166,2.352) (1.111,2.385) (1.065,2.414) (1.026,2.440) (0.991,2.464) (0.960,2.486) (0.932,2.506) (0.906,2.524) (0.882,2.541) (0.860,2.556) (0.840,2.570) (0.821,2.583) (0.803,2.595) (0.787,2.606) (0.787,2.606)};
  \figcross[ink,line width=1pt]{0.433,-0.485}
  \figcross[ink,line width=1pt]{0.433,0.485}
  \figcross[ink,line width=1pt]{0.531,1.282}
  \figcross[ink,line width=1pt]{0.696,1.950}
  \figcross[rust,line width=1.5pt]{0.787,2.606}
 \end{scope}
 \begin{scope}[shift={(10.4,1.95)}]
  \draw[axis] (-1.65,0)--(1.72,0) node[above,figlabel,black,inner sep=3.5pt,xshift=-3pt]{$x$};
  \draw[rust,line width=1.9pt] (-1.250,0)--(-1.250,1.045);
  \draw[ink,line width=1.3pt] (-0.625,0)--(-0.625,0.005);
  \draw[ink,line width=1.3pt] (0.125,0)--(0.125,0.001);
  \draw[ink,line width=1.3pt] (0.750,0)--(0.750,0.016);
  \draw[rust,line width=1.9pt] (1.250,0)--(1.250,1.034);
 \end{scope}
 \begin{scope}[shift={(9.45,-2.0)}]
  \draw[axis] (-.85,0)--(2.67,0); \draw[axis] (0,-.8)--(0,3.3) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
  \draw[black!45,line width=.5pt,densely dashed] (0.550,-.8)--(0.550,3.05); \node[figlabel,anchor=north,inner sep=2pt] at (0.550,-.8) {$a(T)$};
  \draw[black!45,line width=.5pt,densely dashed] (.35,-0.393)--(1.6,-0.393); \node[figlabel,anchor=west,inner sep=2pt] at (1.61,-0.393) {$n=-1$};
  \draw[black!45,line width=.5pt,densely dashed] (.35,0.393)--(1.6,0.393); \node[figlabel,anchor=west,inner sep=2pt] at (1.61,0.393) {$n=0$};
  \draw[black!45,line width=.5pt,densely dashed] (.35,1.178)--(1.6,1.178); \node[figlabel,anchor=west,inner sep=2pt] at (1.61,1.178) {$n=1$};
  \draw[black!45,line width=.5pt,densely dashed] (.35,1.963)--(1.6,1.963); \node[figlabel,anchor=west,inner sep=2pt] at (1.61,1.963) {$n=2$};
  \draw[black!45,line width=.5pt,densely dashed] (.35,2.749)--(1.6,2.749); \node[figlabel,anchor=west,inner sep=2pt] at (1.61,2.749) {$n=3$};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.235,-0.681) (0.259,-0.653) (0.284,-0.628) (0.307,-0.604) (0.329,-0.582) (0.350,-0.562) (0.369,-0.543) (0.387,-0.527) (0.404,-0.511) (0.419,-0.498) (0.433,-0.485) (0.445,-0.474) (0.457,-0.464) (0.467,-0.456) (0.476,-0.448) (0.485,-0.441) (0.492,-0.435) (0.499,-0.430) (0.505,-0.425) (0.510,-0.421) (0.515,-0.417) (0.519,-0.414) (0.523,-0.411) (0.527,-0.409) (0.530,-0.407) (0.532,-0.405) (0.535,-0.403) (0.537,-0.402) (0.539,-0.401) (0.541,-0.400) (0.542,-0.399) (0.544,-0.398) (0.545,-0.397) (0.546,-0.397) (0.547,-0.396) (0.548,-0.396) (0.549,-0.395) (0.549,-0.395) (0.550,-0.395) (0.550,-0.394) (0.551,-0.394) (0.551,-0.394)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.235,0.681) (0.259,0.653) (0.284,0.628) (0.307,0.604) (0.329,0.582) (0.350,0.562) (0.369,0.543) (0.387,0.527) (0.404,0.511) (0.419,0.498) (0.433,0.485) (0.445,0.474) (0.457,0.464) (0.467,0.456) (0.476,0.448) (0.485,0.441) (0.492,0.435) (0.499,0.430) (0.505,0.425) (0.510,0.421) (0.515,0.417) (0.519,0.414) (0.523,0.411) (0.527,0.409) (0.530,0.407) (0.532,0.405) (0.535,0.403) (0.537,0.402) (0.539,0.401) (0.541,0.400) (0.542,0.399) (0.544,0.398) (0.545,0.397) (0.546,0.397) (0.547,0.396) (0.548,0.396) (0.549,0.395) (0.549,0.395) (0.550,0.395) (0.550,0.394) (0.551,0.394) (0.551,0.394)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.000,1.571) (0.143,1.526) (0.251,1.485) (0.332,1.447) (0.392,1.413) (0.436,1.383) (0.468,1.357) (0.492,1.334) (0.509,1.314) (0.522,1.297) (0.531,1.282) (0.538,1.269) (0.543,1.258) (0.547,1.248) (0.550,1.240) (0.552,1.232) (0.554,1.225) (0.555,1.220) (0.556,1.215) (0.556,1.210) (0.557,1.206) (0.557,1.203) (0.557,1.200) (0.557,1.197) (0.557,1.195) (0.557,1.193) (0.557,1.191) (0.557,1.190) (0.556,1.188) (0.556,1.187) (0.556,1.186) (0.556,1.185) (0.556,1.184) (0.556,1.183) (0.556,1.183) (0.556,1.182) (0.556,1.182) (0.555,1.181) (0.555,1.181) (0.555,1.181) (0.555,1.180) (0.555,1.180)};
  \draw[ink!45,line width=.9pt] plot coordinates {(0.541,1.968) (0.634,1.998) (0.756,2.002) (0.816,1.982) (0.815,1.966) (0.796,1.957) (0.773,1.952) (0.751,1.950) (0.731,1.949) (0.713,1.950) (0.696,1.950) (0.682,1.951) (0.669,1.952) (0.657,1.953) (0.646,1.954) (0.637,1.955) (0.628,1.956) (0.620,1.957) (0.614,1.957) (0.607,1.958) (0.602,1.959) (0.597,1.959) (0.592,1.960) (0.588,1.960) (0.585,1.961) (0.581,1.961) (0.579,1.961) (0.576,1.962) (0.574,1.962) (0.572,1.962) (0.570,1.962) (0.568,1.962) (0.567,1.962) (0.565,1.963) (0.564,1.963) (0.563,1.963) (0.562,1.963) (0.561,1.963) (0.560,1.963) (0.560,1.963) (0.559,1.963) (0.559,1.963)};
  \draw[rust!45,line width=.9pt] plot coordinates {(2.050,2.141) (1.741,2.178) (1.442,2.238) (1.234,2.316) (1.111,2.385) (1.026,2.440) (0.960,2.486) (0.906,2.524) (0.860,2.556) (0.821,2.583) (0.787,2.606) (0.757,2.626) (0.731,2.643) (0.708,2.657) (0.688,2.670) (0.670,2.680) (0.655,2.689) (0.642,2.697) (0.630,2.704) (0.620,2.710) (0.612,2.715) (0.604,2.720) (0.597,2.723) (0.592,2.727) (0.587,2.730) (0.582,2.732) (0.579,2.734) (0.575,2.736) (0.573,2.738) (0.570,2.739) (0.568,2.740) (0.566,2.741) (0.565,2.742) (0.563,2.743) (0.562,2.744) (0.561,2.745) (0.560,2.745) (0.560,2.746) (0.559,2.746) (0.558,2.746) (0.558,2.747) (0.558,2.747)};
  \figcross[ink,line width=1pt]{0.551,-0.394}
  \figcross[ink,line width=1pt]{0.551,0.394}
  \figcross[ink,line width=1pt]{0.555,1.180}
  \figcross[ink,line width=1pt]{0.559,1.963}
  \figcross[rust,line width=1.5pt]{0.558,2.747}
 \end{scope}
 \node[figlabel] at (0,-3.4) {the zeros of the moment};
 \node[figlabel] at (0,-3.8) {generating function};
 \node[figlabel] at (5.2,-3.4) {half of the mass moves};
 \node[figlabel] at (5.2,-3.8) {to each end $\pm K$};
 \node[figlabel] at (10.4,-3.4) {each zero has settled};
 \node[figlabel] at (10.4,-3.8) {at its index $n$};
\end{tikzpicture}

%% file: sections/02_contour.tex
\section{Equations between zeros}\label{sec:contour}

Let $\mu$ and $\nu$ be laws with compact support. In this section we assume that
\begin{equation}\label{agree}
 M_\mu(s_k)-M_\nu(s_k)=o(s_k^n)\quad(k\to\infty)\qquad\text{for every }n\ge0,
\end{equation}
where $s_k>0$ is a sequence with $s_k\to0$, and we derive equations between the zeros of $F_\mu$ and $F_\nu$ at small complex times.

\subsection{Weights}
The integrand of our contour integrals contains the Gaussian factor $\e^{z^2/(2T)}$ with $T=-s$, and it has poles at the zeros of $F_\rho(T,\cdot)$. The residue at a simple zero $\zeta$ will be $-W_\rho(T,\zeta)$, where for $T\ne0$ we define the \emph{weight} of a zero $\zeta$ of $F_\rho(T,\cdot)$ as
\begin{equation}\label{weightdef}
 W_\rho(T,\zeta)=\e^{\zeta^2/(2T)}\,\partial_zF_\rho(T,\zeta).
\end{equation}
The reflected law satisfies $F_{\rho^*}(T,z)=F_\rho(T,-z)$, and therefore
\begin{equation}\label{weightmirror}
 W_{\rho^*}(T,-\zeta)=-W_\rho(T,\zeta).
\end{equation}
If $\rho_b$ is the translate of $\rho$ by $b\in\R$, then $F_{\rho_b}(T,z)=\e^{Tb^2/2+zb}F_\rho(T,z+Tb)$. So $\zeta-Tb$ is
a zero of $F_{\rho_b}(T,\cdot)$, and it has the same weight,
\begin{equation}\label{weightshift}
 W_{\rho_b}(T,\zeta-Tb)=W_\rho(T,\zeta).
\end{equation}

We next describe how a zero of the moment generating function $F_\rho(0,\cdot)$ splits at small times. By the heat equation the new zeros lie at a distance $O(\sqrt{|T|})$ from the old one, so we put $T=-\varepsilon^2$ with a complex $\varepsilon$. Let $w\ne0$ be such a zero of order $m\ge1$. Let $\He_m$
be the monic Hermite polynomial with $\He_{m+1}=x\He_m-\He_m'$. If
$F_\rho(0,w+x)=\sum_{l\ge m}c_lx^l$, then
\begin{equation}\label{hermite}
 F_\rho(-\varepsilon^2,w+\varepsilon x)=\sum_{l\ge m}c_l\,\varepsilon^l\,\He_l(x).
\end{equation}
The roots of $\He_m$ are real and simple. By the implicit function theorem there is for each root $\lambda$ a holomorphic function $x_\lambda$ near $0$ with $x_\lambda(0)=\lambda$ such that
\begin{equation}\label{branch}
 \zeta_\lambda(\varepsilon)=w+\varepsilon x_\lambda(\varepsilon),\qquad F_\rho(-\varepsilon^2,\zeta_\lambda(\varepsilon))=0,
\end{equation}
and by Rouch\'e's theorem these are all zeros near $w$. They are simple for small $\varepsilon\ne0$. If $F_\rho(0,w)\ne0$, we put $m=0$, and there are no zeros near $w$.

\subsection{Contour integrals}

\begin{prop}\label{trace}\lean{trace}
Assume \eqref{agree} and let $w\ne0$. Denote by $\Sigma_\rho(\varepsilon)$ the sum of the weights $W_\rho(-\varepsilon^2,\cdot)$ over the zeros \eqref{branch} near $w$. Then for all
small complex $\varepsilon\ne0$
\begin{equation}\label{traceeq}
 \Sigma_\mu(\varepsilon)+\Sigma_{\mu^*}(\varepsilon)=\Sigma_\nu(\varepsilon)+\Sigma_{\nu^*}(\varepsilon).
\end{equation}
\end{prop}

\begin{proof}
For a law $\rho$ put $Q_\rho=\partial_z^2F_\rho-(\partial_zF_\rho)^2/F_\rho$. If $X$ has the law $\rho$ and $s>0$, then the density of
$\sqrt s\,X+Z$ at $y$ is $(2\pi)^{-1/2}\e^{-y^2/2}F_\rho(-s,\sqrt sy)$, and the first two conditional moments of $X$ are
$\partial_zF_\rho/F_\rho$ and $\partial_z^2F_\rho/F_\rho$ at $(-s,\sqrt sy)$. With $z=\sqrt sy$ we get
\begin{equation}\label{average}
 M_\rho(s)=\frac1{\sqrt{2\pi s}}\int_\R\e^{-z^2/(2s)}\,Q_\rho(-s,z)\dd z .
\end{equation}
A reflection does not change the MMSE. We can therefore make the integrand even in $z$, and we put
\[
 D(s,z)=\big(Q_\mu+Q_{\mu^*}-Q_\nu-Q_{\nu^*}\big)(-s,z).
\]
Then $D$ is even in $z$. Let $\mathcal U$ be the complement of the zeros of the four functions $F_\rho(0,\cdot)$, $\rho\in\{\mu,\mu^*,\nu,\nu^*\}$. It is open and
connected, it contains $\R$, and $D$ is holomorphic near $\{0\}\times\mathcal U$. For real $z$ and $s\ge0$ we have $0\le Q_\rho(-s,z)\le C\e^{C|z|}$. So the part of \eqref{average}
with $|z|>r$ is exponentially small in $1/s$, and \eqref{agree} gives for every $r>0$ and $n\ge0$
\begin{equation}\label{flatint}
 \int_{-r}^r\e^{-z^2/(2s)}D(s,z)\dd z=o(s^n)\qquad(s=s_k,\ k\to\infty).
\end{equation}

We claim that for every circle $\Gamma\subset\mathcal U$
\begin{equation}\label{periodzero}
 \oint_\Gamma\e^{-z^2/(2s)}D(s,z)\dd z=0\qquad\text{for all small complex }s\ne0 .
\end{equation}
This is \cite[Section~7]{lb}; we recall the argument. The idea is to write the integrand as a derivative in $z$, whose integral over $\Gamma$ vanishes, plus a remainder of arbitrarily high order in $s$. Write $D=\sum_{j\ge0}s^jD_j(z)$. We look for holomorphic functions $\Psi_j$ on
$\mathcal U$ with $\Psi_0=0$ and
\begin{equation}\label{psirec}
 z\Psi_{j+1}=\Psi_j'-D_j+d_j,\qquad d_j=D_j(0)-\Psi_j'(0).
\end{equation}
Since $D_j$ is even, all $\Psi_j$ are odd near zero. Let $R_j=\sum_{l\ge0}s^lD_{j+l}-\Psi_j'$, so that $R_0=D$ and $R_j(0,0)=d_j$. Then
\begin{equation}\label{remrec}
 \e^{-z^2/(2s)}R_j=\e^{-z^2/(2s)}(d_j+sR_{j+1})+s\,\partial_z\big(\e^{-z^2/(2s)}\Psi_{j+1}\big).
\end{equation}
We show by induction that $d_j=0$ and that $R_j$ satisfies \eqref{flatint}. If $R_j$ satisfies \eqref{flatint}, then dividing by $\sqrt{2\pi s}$ and letting $s=s_k\to0$ gives $d_j=R_j(0,0)=0$. Integrating \eqref{remrec} over $[-r,r]$ then gives \eqref{flatint} for $R_{j+1}$, because the boundary terms contain $\e^{-r^2/(2s)}$. To control the remainders on $\Gamma$, we note that $|\Psi_j|+|\Psi_j'|\le C\vartheta^j$ on every compact subset of $\mathcal U$, for some $\vartheta$. This follows from the equations $\Psi_j'=D_j+z\Psi_{j+1}$: comparing Taylor coefficients, we see that a bound of this form at one point extends to a disc about it, and the bound holds at $0$, where $\Psi_j(0)=0$. Finally, we integrate \eqref{remrec} over $\Gamma$ and iterate it $n$ times. The left side of \eqref{periodzero} is
$s^n\oint_\Gamma\e^{-z^2/(2s)}R_n\dd z$, which is at most $C_s(|s|\vartheta)^n$. For $|s|\vartheta<\frac12$ this tends to zero as $n\to\infty$, which proves the claim.

Now let $\Gamma$ be a small circle about $w$. At a simple zero $\zeta$ of $F_\rho(-s,\cdot)$ the residue of $\e^{-z^2/(2s)}Q_\rho(-s,z)$ is
$-\e^{-\zeta^2/(2s)}\partial_zF_\rho(-s,\zeta)=-W_\rho(-s,\zeta)$. So \eqref{periodzero} with $s=\varepsilon^2$ is \eqref{traceeq}.
\end{proof}

The equation \eqref{traceeq} splits into one equation for each number $\lambda$. Indeed, by \eqref{branch} the weight of the zero $\zeta_\lambda(\varepsilon)$ is
\begin{equation}\label{splitform}
 W_\rho(-\varepsilon^2,\zeta_\lambda(\varepsilon))=\e^{-w^2/(2\varepsilon^2)}\,\e^{-w\lambda/\varepsilon}\,g_\lambda(\varepsilon)
\end{equation}
with a function $g_\lambda$ that is holomorphic near zero. We let $\varepsilon=w/r$ with $r\to+\infty$. Then $\e^{-w\lambda/\varepsilon}=\e^{-\lambda r}$, and for different $\lambda$ these
exponentials have different rates. The holomorphic coefficient of the largest one must vanish identically, and then the next one, and so on. So for each $w\neq0$ and each $\lambda\in\R$, the terms with this $\lambda$ already satisfy \eqref{traceeq} on their own.

We write these equations in terms of $\mu$ and $\nu$ only. For a law $\rho$ let $m_\rho(w)$ be the order of the zero of $F_\rho(0,\cdot)$ at $w$. The number $\lambda$
occurs for $\rho$ if $\He_{m_\rho(w)}(\lambda)=0$, and it occurs for $\rho^*$ if $\He_{m_\rho(-w)}(\lambda)=0$. Let
\begin{equation}\label{countdef}
 N_\rho(w,\lambda)\in\{0,1,2\}
\end{equation}
be the number of these occurrences. By \eqref{weightmirror} the second one contributes $-W_\rho$ at a zero of $F_\rho$ that starts at $-w$. So for all $w\ne0$ and $\lambda$
\begin{equation}\label{pointeq}
 \sum\pm W_\mu(-\varepsilon^2,\cdot)=\sum\pm W_\nu(-\varepsilon^2,\cdot),
\end{equation}
where the left side has $N_\mu(w,\lambda)$ terms and the right side has $N_\nu(w,\lambda)$ terms. If a side has two terms, they have opposite signs and belong to two different zeros of the same function, one near $w$ and one near $-w$.

\subsection{Critical values}
Besides the weights, we need a second quantity that agrees on zeros matched one by one. In Section~\ref{sec:common} its difference for $\mu$ and $\nu$ will be a multiple of the transform $G$ from the introduction, and its values at the matched zeros will give us the zeros of $G$. Let
\begin{equation}\label{critdef}
 J(x)=\int_0^x\e^{y^2/2}\dd y,\qquad H_\rho(T,z)=\int_\R J\Big(\sqrt T\,x+\frac z{\sqrt T}\Big)\dd\rho(x),
\end{equation}
where $\sqrt T>0$ for $T>0$. At a time $T=-\varepsilon^2$ with complex $\varepsilon\ne0$ we take $\sqrt T=-\ii\varepsilon$, which is the positive root if $\varepsilon=\ii\sqrt T$ with $T>0$. Then
\begin{equation}\label{critderiv}
 \partial_zH_\rho(T,z)=\frac1{\sqrt T}\,\e^{z^2/(2T)}F_\rho(T,z),
\end{equation}
so the zeros of $F_\rho(T,\cdot)$ are the critical points of $H_\rho(T,\cdot)$. Differentiation in $T$ gives, along a differentiable curve $\zeta(T)$ of
zeros,
\begin{equation}\label{critalong}
 \frac{\dd}{\dd T}H_\rho(T,\zeta(T))=\frac{W_\rho(T,\zeta(T))}{2\sqrt T}.
\end{equation}

Suppose that for some $w\ne0$ and $\lambda$ the equation \eqref{pointeq} has exactly one term on each side, and that both come from the point $w$ itself, so that the equation is
$W_\mu(-\varepsilon^2,\zeta(\varepsilon))=W_\nu(-\varepsilon^2,\xi(\varepsilon))$. By \eqref{critalong} the difference of the critical values does not depend on $\varepsilon$. To see that it is zero, we let $\varepsilon\to0$ along the ray on which $w/\sqrt T$ is purely imaginary. By \eqref{branch} the arguments of $J$ are $w/\sqrt T+O(1)$ in both integrals, and $J'$ tends to zero uniformly on the segments between such points. So
\begin{equation}\label{criteq}
 H_\mu(-\varepsilon^2,\zeta(\varepsilon))=H_\nu(-\varepsilon^2,\xi(\varepsilon)).
\end{equation}

%% file: sections/03_balance.tex
\section{The place of a zero}\label{sec:balance}

We now study the zeros of a single law at large positive times, and we show how to continue the small-time equations to all positive times. A translation puts the support of a nonconstant law into a symmetric position, and by \eqref{weightshift} it does
not change the weights. We say that a law $\rho$ \emph{has the ends $\pm K$}, where $K>0$, if its support is contained in
$[-K,K]$ and contains both $K$ and $-K$. We fix such a law and write $F=F_\rho$ and $W=W_\rho$.

\subsection{The balance point}
As $T\to\infty$, the weight $\e^{Tx^2/2}$ concentrates $\rho$ near the two ends $\pm K$. To balance the two ends, we split $\rho$ into its restrictions $\rho_+$ and $\rho_-$ to the positive and negative half lines, giving each half of any atom at zero. For
real $T$ and $a$ let
\[
 S_\pm(T,a)=\int\e^{Tx^2/2+ax}\dd\rho_\pm(x) .
\]
The function $\log(S_+/S_-)$ is strictly increasing in $a$, and it tends to $\pm\infty$ as $a\to\pm\infty$. So there is exactly one number $a(T)$ with $S_+(T,a(T))=S_-(T,a(T))$. We call it the \emph{balance
point}, and we write $S(T)$ for the common value, so that $F(T,a(T))=2S(T)$. Let $\E_\pm$ be the expectation for the probability measure
\[
 S(T)^{-1}\e^{Tx^2/2+a(T)x}\dd\rho_\pm(x),
\]
and let $m_\pm$ and $v_\pm$ be its mean and its variance. Let $d$ be the midpoint and $k$ half the distance of the two means, and let $v$ be the sum of the two variances. We also need two functions $\delta$ and $B$, which will describe the phase and the size of the weights in \eqref{weightformeq}:
\begin{equation}\label{parameters}
\begin{gathered}
 m_\pm=d\pm k,\qquad v=v_++v_-,\qquad\delta=d+\frac aT,\\
 B=2Sk\,\e^{a^2/(2T)}.
\end{gathered}
\end{equation}

\begin{lemma}\label{balance}\lean{balance}
The function $a$ is continuously differentiable. As $T\to\infty$,
\[
 \frac{a(T)}T\to0,\qquad a'(T)\to0,\qquad m_\pm(T)\to\pm K,\qquad v_\pm(T)\to0 .
\]
\end{lemma}

\begin{proof}
The implicit function theorem gives the first statement. Let $\epsilon>0$ be small. If $a=\epsilon T$, then
$Tx^2/2+ax\le TK^2/2$ on the support of $\rho_-$, whereas near $x=K$ the exponent is larger by a multiple of $T$. So $S_+>S_-$ at $a=\epsilon T$ for large $T$, and in the
same way $S_+<S_-$ at $a=-\epsilon T$. This proves $a=o(T)$. Hence, on the support of $\rho_+$, the exponent $Tx^2/2+ax$ has its largest value near $x=K$, and the weighted
probability measure gives an exponentially small mass to $[0,K-\eta]$ for every fixed $\eta>0$. This and the same argument for $\rho_-$ give the limits of $m_\pm$ and $v_\pm$. We differentiate $S_+=S_-$ and obtain
\[
 a'(m_+-m_-)=\tfrac12\big(\E_-X^2-\E_+X^2\big),
\]
that is,
\begin{equation}\label{aprime}
 a'=-d-\frac{v_+-v_-}{4k},
\end{equation}
which tends to zero.
\end{proof}

The next lemma is simple, but it is the reason why all that follows is possible. The variance can tend to zero arbitrarily slowly, and yet it is integrable.

\begin{lemma}\label{variance}\lean{variance}
We have $\int^\infty v(T)\dd T<\infty$. For large $T$
\begin{equation}\label{unit}
 v(t)\le Cv(T)\qquad(T\le t\le T+1),
\end{equation}
and
\begin{equation}\label{rates}
\begin{gathered}
 k'=O(v),\qquad d'=O(v),\qquad\Big(\frac aT\Big)'=-\frac\delta T+O\Big(\frac vT\Big),\\
 (\log S)'=\frac{k^2-d^2}2+O(v),\qquad(\log B)'=\frac{k^2-\delta^2}2+O(v).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Let $X$ be a random variable with the weighted law on the positive half and $D=X-m_+$. The exponent has the time derivative $X^2/2+a'X$, and so
\[
 m_+'=\E_+\big[D(X^2/2+a'X)\big]=(m_++a')v_++\tfrac12\E_+D^3\ge\Big(\frac{m_+}2+a'\Big)v_+ ,
\]
because $D\ge-m_+$. The factor on the right tends to $K/2$. Since $m_+$ is bounded, $v_+$ is integrable. For $v_-$ we argue in the same way. Since $D$ is bounded, we also see that $m_\pm'=O(v_\pm)$, which gives the bounds for $k'$ and $d'$.
Similarly $v_+'=\E_+[D^2(X^2/2+a'X)]-v_+\E_+[X^2/2+a'X]=O(v_+)$, and this gives \eqref{unit}. The equation for $a/T$ follows from \eqref{aprime}. Next,
\[
 (\log S)'=\E_+\Big[\frac{X^2}2+a'X\Big]=\frac{m_+^2+v_+}2+a'm_+=\frac{(d+k)^2}2-d(d+k)+O(v)=\frac{k^2-d^2}2+O(v),
\]
and the derivative of $a^2/(2T)$ is $-\frac12(\delta^2-d^2)+O(v)$. With $k'=O(v)$ this proves the last equation.
\end{proof}

\subsection{The zeros near the balance point}
Near the balance point, the function $F$ is close to a hyperbolic cosine, so its zeros lie near the points $a+\ii q_n/k$. We establish this approximation for complex times near a real time, so that later we can bound derivatives in time by Cauchy's estimate. It also gives the local behavior of each zero and its weight.

\begin{lemma}\label{frame}\lean{framelemma}
For every $U$ and large $T$, uniformly for complex $|t|\le1$ and $|u|\le U$,
\begin{equation}\label{frameeq}
 F(T+t,a-dt+u)=2S\,\e^{t(k^2-d^2)/2+du}\big(\cosh(ku)+O(v)\big),
\end{equation}
where $a,d,k,S,v$ are taken at $T$. Let $n\in\Z$, and let $z_n$ be a continuous function with $F(T,z_n(T))=0$ and $z_n=a+\ii q_n/k+O(v)$ for large $T$. Then for large $T$
\begin{equation}\label{localzeroeq}
 z_n(T+t)=a-dt+\ii\frac{q_n}k+\omega(t)\qquad(-1<t<1),
\end{equation}
where $\omega$ is holomorphic for complex $|t|<1$, $|\omega|\le Cv(T)$, and the right side is a zero of $F(T+t,\cdot)$ for all these $t$. The zero is simple, and its weight is
\begin{equation}\label{weightformeq}
 W(T,z_n)=\ii(-1)^nB\,\exp\Big(\ii\frac{q_n\delta}k-\frac{q_n^2}{2Tk^2}\Big)\big(1+O(v)\big).
\end{equation}
\end{lemma}

\begin{proof}
On the half with the sign $\pm$ we write $X=m_\pm+D$. For $s=u-dt$ the exponent is
\[
 \frac{tX^2}2+sX=\frac{tm_\pm^2}2+sm_\pm+(tm_\pm+s)D+\frac{tD^2}2,\qquad
 \frac{tm_\pm^2}2+sm_\pm=\frac{t(k^2-d^2)}2+du\pm ku .
\]
We take expectations. Since $\E_\pm D=0$ and $D$ is bounded, the terms with $D$ give a factor $1+O(v_\pm)$, and \eqref{frameeq} follows. The zeros of $\cosh(ku)$ are $\ii q_n/k$, and they are uniformly simple. By
Rouch\'e's theorem $F(T+t,\cdot)$ has exactly one zero at a distance $O(v)$ from $a-dt+\ii q_n/k$, and it is holomorphic in $t$. For the weight we use
$\partial_zF(T,z_n)=2Sk\,\e^{\ii dq_n/k}(\sinh(\ii q_n)+O(v))$ with $\sinh(\ii q_n)=\ii(-1)^n$, and
\[
 \frac{z_n^2}{2T}=\frac{a^2}{2T}+\ii\frac{aq_n}{Tk}-\frac{q_n^2}{2Tk^2}+O(v). \qedhere
\]
\end{proof}

\begin{definition}\label{indexdef}
A continuous function $z$ with $F(T,z(T))=0$ for $T\ge T_0$ \emph{has the index} $n\in\Z$ if
\begin{equation}\label{zeroform}
 \Big|z(T)-a(T)-\ii\frac{q_n}{k(T)}\Big|\le Cv(T)\qquad\text{for large }T .
\end{equation}
\end{definition}

If $z$ has the index $n$, then its conjugate has the index $-n-1$, since $q_{-n-1}=-q_n$. For large $T$ there is only one zero with a given index. The next theorem is the main result of the first half of the paper.

\begin{theorem}\label{index}\lean{index}
Let $\rho$ be a law with the ends $\pm K$. Every continuous function $z$ on a half line $[T_0,\infty)$ with $F_\rho(T,z(T))=0$ has an index.
\end{theorem}

We first use this theorem to compare two laws, and we give its proof in Sections~\ref{sec:motion}--\ref{sec:passages}. There we show that $z-a$ is bounded. The rest is easy: on every disc $|u|\le U$ the functions $F(T,a+u)$, divided by $2S\e^{du}$, converge to
$\cosh(Ku)$, and so a continuous bounded path of zeros $z-a$ must stay near one of the points $\ii q_n/K$ for all large $T$. Then \eqref{zeroform} follows from Lemma~\ref{frame}.

\subsection{Continuation from small times}
The equations of Section~\ref{sec:contour} hold for small times. The next proposition carries them to all positive times. Zeros can collide on the way, and then the choice of a
continuation is not unique, but there is always a choice that keeps the equations.

\begin{prop}\label{late}\lean{late}
Let $\rho_1,\dots,\rho_N$ be laws, and let $\zeta_i$ be functions that are holomorphic near $0$, with $F_{\rho_i}(-\varepsilon^2,\zeta_i(\varepsilon))=0$ for small $\varepsilon\ne0$. Suppose that finitely many homogeneous linear equations with constant
coefficients hold between the numbers $W_{\rho_i}(-\varepsilon^2,\zeta_i(\varepsilon))$ and $H_{\rho_i}(-\varepsilon^2,\zeta_i(\varepsilon))$ for small $\varepsilon\ne0$, and that in each equation the coefficients of the numbers $H_{\rho_i}$ have the sum zero. Then there are $t_0>0$ and continuous functions $z_i$ on $[t_0,\infty)$ with the
following properties.
\begin{enumerate}
\item $F_{\rho_i}(T,z_i(T))=0$ for $T\ge t_0$, and the same linear equations hold between $W_{\rho_i}(T,z_i(T))$ and $H_{\rho_i}(T,z_i(T))$ for $T>t_0$.
\item If $\rho_i=\rho_j$ and $\zeta_i\ne\zeta_j$, then $z_i(T)\ne z_j(T)$ for every $T\ge t_0$ at which $z_i(T)$ is a simple zero.
\end{enumerate}
\end{prop}

By the condition on the coefficients of the numbers $H_{\rho_i}$ an additive constant in the function $J$ of \eqref{critdef} plays no role. It is satisfied in our applications, and the proof does not use it.

\begin{proof}
For $\varepsilon=\ii\sqrt T$ with small $T>0$ we have $-\varepsilon^2=T$. So near a small time $t_0>0$ the functions $\zeta_i$ are holomorphic functions of $T$, and different ones have different values at $t_0$ if $t_0$ is small.
To avoid collisions, we shift the time variable slightly off the real axis. By \eqref{hermite}, which holds at every time and at every zero, the points in $\C^2$ at which $F_{\rho_i}(T,\cdot)$ has a multiple zero are isolated. So only countably many times $T\in\C$ have a multiple zero, and there are arbitrarily small $\sigma>0$
such that no such time lies on the line $\{T+\ii\sigma\}$. On this line the simple zeros move holomorphically, as long as they do not escape to infinity. They cannot escape in a finite time, by Lemma~\ref{global} below, whose proof does not use this section,
and the bound in this lemma is uniform for small $\sigma$. So all $\zeta_i$ continue along the half line, and the linear equations continue with them. Two different zeros of the same function stay different.

We now let $\sigma\to0$ to return to the real axis. On each compact interval of times the paths are uniformly bounded, again by Lemma~\ref{global}. They are also equicontinuous. Indeed, given a time $T_1$ and $\epsilon>0$, we surround the zeros of $F_{\rho_i}(T_1,\cdot)$ in a
large disc by disjoint circles of radius less than $\epsilon$. For $T+\ii\sigma$ near $T_1$, all zeros in the disc stay inside these circles, and a continuous path cannot leave its circle. So a subsequence converges locally uniformly to continuous functions $z_i$, and the
equations hold in the limit. To verify the second property, suppose that $z_i(T)=z_j(T)$ is a simple zero with $\rho_i=\rho_j$ and $\zeta_i\ne\zeta_j$. For small $\sigma$ along the subsequence, both continuations lie near this point, while $F_{\rho_i}(T+\ii\sigma,\cdot)$ has only one zero there. So the two continuations agree at $T+\ii\sigma$, which is impossible.
\end{proof}

%% file: sections/04_matching.tex
\section{Matching the indices}\label{sec:matching}

We now use Theorem~\ref{index} to compare the zeros of the two laws at large times. Our goal in this section is to prove the proposition below: either the two laws are congruent, or after translations and reflections they share infinitely many indices in the following sense.

\begin{definition}\label{commondef}
Let $\mu$ and $\nu$ be laws with the ends $\pm K$. An integer $n$ is a \emph{common index} if there are continuous zeros $z$ of $F_\mu(T,\cdot)$ and $y$ of $F_\nu(T,\cdot)$, both with
the index $n$, such that for all large $T$
\begin{equation}\label{commoneq}
 W_\mu(T,z)=W_\nu(T,y),\qquad H_\mu(T,z)=H_\nu(T,y).
\end{equation}
\end{definition}

If $n$ is a common index, then so is $-n-1$, by complex conjugation.

\begin{prop}\label{matching}\lean{matching}
Let $\mu$ and $\nu$ be laws of compact support that satisfy \eqref{agree}. Then $\mu$ and $\nu$ are congruent, or there are $K>0$, a translate $\mu'$ of
$\mu$ or of $\mu^*$ and a translate $\nu'$ of $\nu$ or of $\nu^*$ such that $\mu'$ and $\nu'$ have the ends $\pm K$ and infinitely many common indices.
\end{prop}

In Sections~\ref{sec:common}--\ref{sec:open} we prove the second main result of the paper, which shows that the two laws are also congruent in the second case. Together with the proposition above, this gives the main theorem.

\begin{theorem}\label{coincide}\lean{coincide}
Two laws with the ends $\pm K$ and with infinitely many common indices are equal.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{main}]
Congruent laws have the same MMSE function, so \ref{m1} implies \ref{m2}, and \ref{m2} implies \ref{m3}. Suppose that \ref{m3} holds. The MMSE of a bounded
random variable is analytic on $(0,\infty)$ \cite[Lemma~9.4]{lb}. So the two functions agree if the set in \ref{m3} has an accumulation point $s_0>0$, and if zero is the only accumulation point, then \ref{m4} is clear. In both cases \ref{m4} follows; see also \cite[Theorem~1.4]{lb}. Finally, \ref{m4} is \eqref{agree} for the laws of $X$ and $Y$, and
Proposition~\ref{matching} and Theorem~\ref{coincide} give \ref{m1}.
\end{proof}

\subsection{Zeros at time zero}
We now prove Proposition~\ref{matching}. After three facts about the zeros at time zero, we compare the sizes of the two sides of \eqref{pointeq} at large times. This shows that the two laws have the same ends and that, unless they are congruent, the two sides always have the same number of terms. If only finitely many equations have a side with one term, then the equations at small times show that the laws are congruent. If there are infinitely many such equations, they give infinitely many common indices.

 Let $\rho$ be a law of compact support. Its moment generating function $F_\rho(0,\cdot)$ is of exponential type and has the value $1$ at zero.

\emph{If $\rho$ is not a point mass, then $F_\rho(0,\cdot)$ has infinitely many zeros.} Otherwise Hadamard's theorem gives $F_\rho(0,z)=p(z)\e^{\alpha z}$ with a polynomial $p$ and $\alpha\in\R$. This is bounded on the
imaginary axis, so $p$ is constant.

\emph{If $F_\rho(0,\cdot)$ and $F_\tau(0,\cdot)$ have the same zeros with multiplicities, then $\tau$ is a translate of $\rho$.} Indeed, Hadamard's theorem gives $F_\rho(0,z)=\e^{\alpha z}F_\tau(0,z)$, and $\alpha$ is the difference of the
mean values.

\emph{The numbers $N_\rho(w,\lambda)$, $\lambda\in\R$, determine the two orders $m_\rho(w)$ and $m_\rho(-w)$ up to a permutation.} The polynomials $\He_m$ have simple roots, and their smallest root strictly decreases with $m$. So we find the larger order from the smallest $\lambda$ with $N_\rho(w,\lambda)\neq0$, and then
the other one. In particular
\begin{equation}\label{ordersum}
 \sum_\lambda N_\rho(w,\lambda)=m_\rho(w)+m_\rho(-w),
\end{equation}
and if $m_\rho(w)\ne m_\rho(-w)$, then $N_\rho(w,\lambda)=1$ for some $\lambda$. In this case we call the point $w$ \emph{unbalanced} for $\rho$.

\begin{figure}[t]
\centering
\input{figures/07_matching}
\caption{From equations to common indices. Left (schematic, without the conjugate zeros): at small times the zeros of $F_\mu$ (crosses) and of $F_\nu$ (circles) lie near points $\pm w$, and each side of \eqref{pointeq} has at most two terms. Middle: the modulus of the main term, divided by $B$, of a side with one term, for the index $1$, and with two terms, for the indices $0,1$ and $0,2$. It is computed from \eqref{weightformeq} with $k=K=1$ and $\delta=0$. By comparing the three limits we show that the two sides have the same number of terms if neither law is symmetric. Right (schematic): at large times each index belongs to one zero of each law. Infinitely many equations with one term on each side give, possibly after a reflection, infinitely many common indices, and with $n$ also $-n-1$ is common.}
\label{fig:matching}
\end{figure}

\subsection{Sizes at late times}
Let $\mu$ and $\nu$ satisfy \eqref{agree}. If both are point masses, they are congruent. Otherwise we may exchange the laws, and we suppose that $\mu$ is not a point mass. We translate it so that it has the ends $\pm K$, and if $\nu$ is not a point mass, we translate it so that it has the
ends $\pm L$. We now compare the sizes of the two sides of \eqref{pointeq} at large times (Figure~\ref{fig:matching}). Fix $w\ne0$ and $\lambda$. By Proposition~\ref{late} the equation continues to large times, and by Theorem~\ref{index} each zero in it has an index. For large $T$ the zeros are simple by Lemma~\ref{frame}, so by Proposition~\ref{late} two different zeros of the same function stay different, and they have different indices. So
for large $T$ the equation becomes
\begin{equation}\label{lateeq}
 \sum\pm W_\mu(T,z)=\sum\pm W_\nu(T,y).
\end{equation}
Since $v_\mu+v_\nu$ is integrable, there is a sequence $T_i\to\infty$ with $T_i\big(v_\mu(T_i)+v_\nu(T_i)\big)\to0$. We evaluate the two sides at these times. By \eqref{weightformeq} a side with one term, of the law $\mu$ and with the index $n$, satisfies
\begin{equation}\label{oneterm}
 \frac{|W_\mu(T,z)|}{B_\mu}=1-\frac{q_n^2}{2K^2T}+o\Big(\frac1T\Big)\qquad(T=T_i).
\end{equation}
A side with two terms is a difference $\pm(W_\mu(T,z)-W_\mu(T,z'))$ with different indices $n$ and $l$. If $n$ and $l$ have different parity, then its modulus divided by $B_\mu$ tends to $2$. If they have the same parity, then the quotient tends to $0$. In this case $q_n^2\ne q_l^2$, since
$-n-1$ and $n$ have different parity, and by \eqref{oneterm} the quotient is at least $c/T_i$. So for every nonempty side
\begin{equation}\label{sidesize}
 \log|\text{side}|=\log B_\mu+O(\log T)=\frac{K^2}2\,T+o(T)\qquad(T=T_i),
\end{equation}
because $(\log B_\mu)'\to K^2/2$ by \eqref{rates}. For $\nu$ the same holds with $L$. In particular, a nonempty side is not zero for large $T_i$, so $N_\mu(w,\lambda)\ne0$ if and only if $N_\nu(w,\lambda)\neq0$. Since $\mu$ is not a point mass, $F_\mu(0,\cdot)$ has zeros, so $\nu$ is not a point mass either. Comparing \eqref{sidesize} for $\mu$ and $\nu$ then gives $K=L$.

\subsection{Symmetric laws}
We next compare the numbers $N_\mu$ and $N_\nu$. The argument depends on whether the laws are symmetric.

\emph{Two symmetric laws.} If $\mu=\mu^*$ and $\nu=\nu^*$, then $N_\mu$ and $N_\nu$ have only the values $0$ and $2$. So $N_\mu=N_\nu$, all orders of the zeros agree, and $\nu$ is a translate of $\mu$. Both have the ends $\pm K$, so
$\mu=\nu$.

\emph{One symmetric law.} Let $\mu=\mu^*$ and $\nu\ne\nu^*$. The orders $m_\nu(w)$ and $m_\nu(-w)$ cannot agree for all $w$, because otherwise $\nu^*$ would be a translate of $\nu$ with the same ends, giving $\nu=\nu^*$. So there are $w$ and $\lambda$ with $N_\nu(w,\lambda)=1$. The side of $\mu$ has two
terms. They start at opposite points $\pm w$, and since $\mu$ is symmetric, we can choose the second zero in \eqref{pointeq} as the negative of the first one. The two terms are then equal, and the
side is $2W_\mu(T,z)$. So $B_\mu/B_\nu\to\frac12$ along $T_i$. If there were also $w,\lambda$ with $N_\nu(w,\lambda)=2$, then we would obtain in the same way that $B_\mu/B_\nu$ tends to $1$ or to $0$. Hence $N_\nu\le1$ everywhere, and
$N_\nu(w,\lambda)=1$ exactly if $\He_{m_\mu(w)}(\lambda)=0$. By \eqref{ordersum}, $m_\mu(w)=m_\nu(w)+m_\nu(-w)$ for all $w$. This is the order of the zero at $w$ of the function
\[
 F_\nu(0,z)F_\nu(0,-z),
\]
which is the moment generating function of $X-X'$, where $X$ and $X'$ are independent with the law $\nu$. So $\mu$ is a translate of the law of $X-X'$. But the ends of this law are $\pm2K$ and the ends of $\mu$ are $\pm K$, a contradiction.

\emph{No symmetric law.} Now both laws have unbalanced points. There are $w,\lambda$ with $N_\mu(w,\lambda)=1$. If $N_\nu(w,\lambda)=1$, then $B_\mu/B_\nu\to1$ along $T_i$, and if $N_\nu(w,\lambda)=2$, then $B_\mu/B_\nu$ tends to $2$ or to $0$. We exchange the laws and
see in the same way that $B_\nu/B_\mu$ tends to $1$, $2$ or $0$ along $T_i$. Both statements are true only if
\[
 \frac{B_\mu}{B_\nu}\longrightarrow1\qquad(T=T_i).
\]
Then two sides of the same equation have the same number of terms,
\begin{equation}\label{samecount}
 N_\mu(w,\lambda)=N_\nu(w,\lambda)\qquad\text{for all }w\ne0,\ \lambda\in\R .
\end{equation}
In particular, $m_\mu(w)+m_\mu(-w)=m_\nu(w)+m_\nu(-w)$, and $\mu$ and $\nu$ have the same unbalanced points. We now distinguish whether there are finitely many or infinitely many of them.

\subsection{Finitely many unbalanced points}\label{sec:finite}
Suppose that $\mu$ has only finitely many unbalanced points. We show that $\mu$ is congruent to $\nu$. Let
\[
 r(z)=\frac{F_\mu(0,z)}{F_\nu(0,z)},\qquad s(z)=\frac{F_\nu(0,-z)}{F_\nu(0,z)} .
\]
We will use the equations at small times to show that $r$ is an exponential function, possibly after replacing $\nu$ by $\nu^*$. We call a point \emph{balanced} if it is not unbalanced. At a balanced point $w$ the functions $F_\mu(0,\cdot)$ and $F_\nu(0,\cdot)$ have zeros of the same order at $w$ and at $-w$. By \eqref{samecount} the functions $F_\mu(0,z)F_\mu(0,-z)$ and $F_\nu(0,z)F_\nu(0,-z)$ have the same zeros, and both are even, so they are equal. This means that
\begin{equation}\label{rr}
 r(z)\,r(-z)=1 .
\end{equation}

To determine $r$, we extract the leading term of the equation for $(w,\lambda)$ at balanced zeros $w$. For a function $g$ that is holomorphic and not zero at $w$ let
\[
 \Lambda_w(g)=g(w)\exp\Big(-w\,\frac{g'(w)}{g(w)}\Big).
\]
This is multiplicative in $g$. Let $w\neq0$ be a balanced zero of order $m\ge1$, let $\lambda$ be a root of $\He_m$, and write $F_\rho(0,z)=(z-w)^mg_\rho(z)$ for $\rho\in\{\mu,\mu^*,\nu,\nu^*\}$. By \eqref{hermite} the function
$x_\lambda$ in \eqref{branch} satisfies $x_\lambda(\varepsilon)=\lambda+\varepsilon\,g_\rho'(w)/g_\rho(w)+O(\varepsilon^2)$, because $\He_{m+1}(\lambda)=-\He_m'(\lambda)$. So the weight in \eqref{splitform} is
\[
 W_\rho(-\varepsilon^2,\zeta_\lambda(\varepsilon))=\e^{-w^2/(2\varepsilon^2)-w\lambda/\varepsilon}\,\varepsilon^{m-1}\,\e^{-\lambda^2/2}\He_m'(\lambda)\big(\Lambda_w(g_\rho)+O(\varepsilon)\big).
\]
The leading coefficients in the equation for $(w,\lambda)$ give
\begin{equation}\label{leadeq}
 \Lambda_w(g_\mu)+\Lambda_w(g_{\mu^*})=\Lambda_w(g_\nu)+\Lambda_w(g_{\nu^*}).
\end{equation}
Now $g_\mu=rg_\nu$, $g_{\nu^*}=sg_\nu$, and by \eqref{rr} $g_{\mu^*}=(s/r)g_\nu$. We divide by $\Lambda_w(g_\nu)$ and put $A=\Lambda_w(r)$ and $A'=\Lambda_w(s)$. Then $A+A'/A=1+A'$, that is,
\[
 (A-1)(A-A')=0 .
\]
There are infinitely many balanced zeros $w$, and they tend to infinity. So for infinitely many of them $\Lambda_w(r)=1$, or for infinitely many of them $\Lambda_w(r/s)=1$. In the second case we replace $\nu$ by $\nu^*$, which replaces $r$ by $r/s$. So we may assume the first case.

The zeros of $F_\mu(0,\cdot)$ and $F_\nu(0,\cdot)$ differ only at the finitely many unbalanced points. By Hadamard's theorem $r(z)=\e^{\alpha z}R(z)$ with a rational function $R$. The number of zeros of $R$ is equal to the number of its poles, because the
unbalanced points come in pairs $\pm w$ with $m_\mu(w)+m_\mu(-w)=m_\nu(w)+m_\nu(-w)$. So $R$ is holomorphic at infinity and $R(\infty)\ne0$. As $\Lambda_w(\e^{\alpha z})=1$, we have $R(w)\exp(-wR'(w)/R(w))=1$ for infinitely many $w$ that tend to infinity, and by the
identity theorem this holds for all $w$ near infinity. Let $\log R=\sum_{l\ge0}c_lz^{-l}$ near infinity. Then
\[
 \log R-z(\log R)'=\sum_{l\ge0}(l+1)c_lz^{-l}
\]
is constant. So $c_l=0$ for $l\ge1$, and $R$ is constant. Hence $F_\mu(0,z)=\e^{\alpha z}F_\nu(0,z)$, and $\mu$ is a translate of $\nu$.

\subsection{Infinitely many unbalanced points}\label{sec:infinite}
\begin{proof}[Proof of Proposition~\ref{matching}]
By what we have shown, it remains to consider two laws $\mu$ and $\nu$ with the ends $\pm K$ such that \eqref{samecount} holds and such that $\mu$ has infinitely many unbalanced points.
For each unbalanced point $w$ we choose $\lambda$ with $N_\mu(w,\lambda)=1$. Then the equation \eqref{pointeq} has one term on each side. After replacing $w$ by $-w$, we may assume that the zero of
$\mu$ starts at $w$. The zero of $\nu$ starts at $w$ for infinitely many of the chosen points, or it starts at $-w$ for infinitely many of them. In the second case we replace $\nu$ by $\nu^*$. So there are infinitely
many points $w$ with an equation
\[
 W_\mu(-\varepsilon^2,\zeta(\varepsilon))=W_\nu(-\varepsilon^2,\xi(\varepsilon)),
\]
where both zeros start at $w$. By \eqref{criteq} the critical values agree as well. Take any finite number of these points. By Proposition~\ref{late} all equations continue to large times at once, and by Theorem~\ref{index} the zeros of $\mu$ and $\nu$ that start at $w$ have indices
$n=n(w)$ and $l=l(w)$. Since we continue all zeros together, they stay different, as above. So for different $w$ the indices $n(w)$ are different, and so are the $l(w)$.

We show that $n(w)=l(w)$. By \eqref{oneterm}
\[
 \frac{B_\mu}{B_\nu}=1+\frac{q_n^2-q_l^2}{2K^2T}+o\Big(\frac1T\Big)\qquad(T=T_i).
\]
Since $B_\mu/B_\nu$ does not depend on the chosen points, the integer $(2n+1)^2-(2l+1)^2$ is the same for all of them. A nonzero integer has only finitely many factorizations, and the indices $n(w)$ are different. So if we choose sufficiently many points $w$, this integer must be zero, that is, $l=n$ or $l=-n-1$. The two weights are equal, and by \eqref{weightformeq} their quotient has a positive real limit only if $n$ and $l$ have the same parity. As
$-n-1$ and $n$ have different parity, $l=n$. So $\mu$ and $\nu$ have as many common indices as we like, and hence infinitely many.
\end{proof}

%% file: figures/07_matching.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \c in {0,1,2} \fill[black!5,rounded corners=2pt] (\c*5.2-2.05,-2.87) rectangle (\c*5.2+2.05,2.25);
 \node[figlabel,minimum height=4mm] (a) at (0,2.55) {\strut small times};
 \node[figlabel,minimum height=4mm] (b) at (5.2,2.55) {\strut one side of an equation};
 \node[figlabel,minimum height=4mm] (c) at (10.4,2.55) {\strut large times};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (a.east)--(b.west) node[midway,yshift=7pt,figlabel,black!75]{\strut continue};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (b.east)--(c.west) node[midway,yshift=7pt,figlabel,black!75]{\strut compare};
 \draw[axis] (-1.75,0)--(1.8,0); \draw[axis] (0,-1.85)--(0,2.05) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
  \draw[black!45,line width=.5pt,densely dotted] (1.00,0.70) circle (.27);
  \figcross[ink,line width=1.2pt]{0.91,0.67} \filldraw[rust,fill=white,line width=1.1pt] (1.09,0.73) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=9pt] at (1.00,0.70) {$w$};
  \draw[black!45,line width=.5pt,densely dotted] (-1.00,-0.70) circle (.27);
  \fill[black!45] (-1.00,-0.70) circle (1.1pt);
  \node[figlabel,anchor=east,inner sep=9pt] at (-1.00,-0.70) {$-w$};
  \draw[black!45,line width=.5pt,densely dotted] (-0.75,1.40) circle (.27);
  \figcross[ink,line width=1.2pt]{-0.84,1.37} \filldraw[rust,fill=white,line width=1.1pt] (-0.66,1.43) circle (2.1pt);
  \node[figlabel,anchor=east,inner sep=9pt] at (-0.75,1.40) {$w'$};
  \draw[black!45,line width=.5pt,densely dotted] (0.75,-1.40) circle (.27);
  \figcross[ink,line width=1.2pt]{0.66,-1.43} \filldraw[rust,fill=white,line width=1.1pt] (0.84,-1.37) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=9pt] at (0.75,-1.40) {$-w'$};
 \begin{scope}[shift={(3.75,-1.6)}]
  \draw[black!35,line width=.5pt,densely dashed] (0,1.35)--(2.95,1.35) (0,2.7)--(2.95,2.7);
  \draw[axis] (0,0)--(3.2,0) node[above,figlabel,black,inner sep=3pt,xshift=-1pt]{$T$};
  \draw[axis] (0,0)--(0,3.55);
  \node[figlabel,anchor=east,inner sep=3pt] at (0,1.35) {$1$}; \node[figlabel,anchor=east,inner sep=3pt] at (0,2.7) {$2$};
  \draw[rust,line width=1.4pt,densely dashed] plot coordinates {(0,0) (0.005,0.010) (0.007,0.055) (0.012,0.208) (0.019,0.409) (0.027,0.591) (0.037,0.739) (0.048,0.863) (0.060,0.974) (0.074,1.077) (0.088,1.177) (0.103,1.272) (0.119,1.362) (0.137,1.448) (0.155,1.528) (0.173,1.602) (0.193,1.671) (0.214,1.735) (0.235,1.794) (0.257,1.848) (0.280,1.897) (0.303,1.943) (0.328,1.985) (0.353,2.024) (0.378,2.060) (0.405,2.093) (0.432,2.123) (0.459,2.152) (0.487,2.178) (0.516,2.202) (0.546,2.225) (0.576,2.246) (0.607,2.266) (0.638,2.284) (0.670,2.302) (0.703,2.318) (0.736,2.333) (0.770,2.347) (0.804,2.361) (0.839,2.373) (0.874,2.385) (0.910,2.396) (0.947,2.407) (0.984,2.417) (1.021,2.426) (1.059,2.435) (1.098,2.444) (1.137,2.452) (1.177,2.460) (1.217,2.467) (1.258,2.474) (1.299,2.481) (1.340,2.487) (1.383,2.493) (1.425,2.499) (1.468,2.505) (1.512,2.510) (1.556,2.515) (1.601,2.520) (1.646,2.525) (1.691,2.529) (1.737,2.533) (1.784,2.537) (1.831,2.541) (1.878,2.545) (1.926,2.549) (1.974,2.552) (2.023,2.556) (2.072,2.559) (2.121,2.562) (2.171,2.565) (2.222,2.568) (2.273,2.571) (2.324,2.574) (2.376,2.576) (2.428,2.579) (2.481,2.581) (2.534,2.584) (2.587,2.586) (2.641,2.588) (2.695,2.591) (2.750,2.593)};
  \draw[rust,line width=1.4pt,densely dashed] plot coordinates {(0,0) (0.005,0.010) (0.007,0.055) (0.012,0.208) (0.019,0.409) (0.027,0.590) (0.037,0.734) (0.048,0.844) (0.060,0.928) (0.074,0.992) (0.088,1.041) (0.103,1.079) (0.119,1.105) (0.137,1.122) (0.155,1.131) (0.173,1.133) (0.193,1.129) (0.214,1.119) (0.235,1.104) (0.257,1.087) (0.280,1.066) (0.303,1.044) (0.328,1.020) (0.353,0.995) (0.378,0.969) (0.405,0.943) (0.432,0.917) (0.459,0.891) (0.487,0.866) (0.516,0.841) (0.546,0.816) (0.576,0.792) (0.607,0.769) (0.638,0.746) (0.670,0.724) (0.703,0.703) (0.736,0.683) (0.770,0.663) (0.804,0.644) (0.839,0.626) (0.874,0.608) (0.910,0.592) (0.947,0.575) (0.984,0.559) (1.021,0.544) (1.059,0.530) (1.098,0.516) (1.137,0.502) (1.177,0.489) (1.217,0.477) (1.258,0.465) (1.299,0.453) (1.340,0.442) (1.383,0.431) (1.425,0.421) (1.468,0.411) (1.512,0.401) (1.556,0.392) (1.601,0.383) (1.646,0.374) (1.691,0.366) (1.737,0.358) (1.784,0.350) (1.831,0.342) (1.878,0.335) (1.926,0.328) (1.974,0.321) (2.023,0.314) (2.072,0.308) (2.121,0.302) (2.171,0.296) (2.222,0.290) (2.273,0.284) (2.324,0.278) (2.376,0.273) (2.428,0.268) (2.481,0.263) (2.534,0.258) (2.587,0.253) (2.641,0.249) (2.695,0.244) (2.750,0.240)};
  \draw[ink,line width=1.4pt] plot coordinates {(0,0) (0.015,0.000) (0.018,0.000) (0.024,0.000) (0.032,0.003) (0.043,0.012) (0.055,0.033) (0.068,0.069) (0.083,0.117) (0.100,0.175) (0.117,0.238) (0.136,0.303) (0.156,0.367) (0.177,0.429) (0.200,0.487) (0.223,0.542) (0.247,0.593) (0.273,0.640) (0.299,0.683) (0.326,0.723) (0.354,0.760) (0.383,0.794) (0.413,0.825) (0.444,0.853) (0.476,0.880) (0.508,0.904) (0.541,0.927) (0.575,0.948) (0.610,0.967) (0.646,0.985) (0.683,1.002) (0.720,1.017) (0.758,1.032) (0.796,1.046) (0.836,1.058) (0.876,1.070) (0.917,1.081) (0.959,1.092) (1.001,1.102) (1.044,1.111) (1.088,1.120) (1.132,1.128) (1.177,1.136) (1.223,1.143) (1.269,1.150) (1.316,1.157) (1.364,1.163) (1.412,1.169) (1.461,1.174) (1.510,1.180) (1.561,1.185) (1.611,1.190) (1.663,1.194) (1.715,1.199) (1.767,1.203) (1.821,1.207) (1.874,1.211) (1.929,1.215) (1.984,1.218) (2.039,1.222) (2.095,1.225) (2.152,1.228) (2.209,1.231) (2.267,1.234) (2.326,1.237) (2.385,1.240) (2.444,1.242) (2.504,1.245) (2.565,1.247) (2.626,1.249) (2.688,1.252) (2.750,1.254)};
  \node[figlabel] at (1.75,2.93) {two terms}; \node[figlabel] at (2.1,1.6) {one term}; \node[figlabel] at (2.05,.62) {two terms};
 \end{scope}
 \begin{scope}[shift={(10.4,0)}]
  \draw[axis] (-1.75,0)--(1.8,0); \draw[axis] (-1.65,-1.85)--(-1.65,2.05) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
  \draw[black!45,line width=.5pt,densely dashed] (-.95,-1.85)--(-.95,1.95);
  \fill[ink!18,rounded corners=3pt] (-1.15,.645) rectangle (-.63,1.005) (-1.15,-1.005) rectangle (-.63,-.645);
  \figcross[ink,line width=1.2pt]{-.95,-1.375} \filldraw[rust,fill=white,line width=1.1pt] (-.79,-1.405) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt,black!60] at (-.52,-1.375) {$n=-3$};
  \figcross[ink,line width=1.2pt]{-.95,-0.825} \filldraw[rust,fill=white,line width=1.1pt] (-.79,-0.855) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt] at (-.52,-0.825) {$n=-2$ common};
  \figcross[ink,line width=1.2pt]{-.95,-0.275} \filldraw[rust,fill=white,line width=1.1pt] (-.79,-0.305) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt,black!60] at (-.52,-0.275) {$n=-1$};
  \figcross[ink,line width=1.2pt]{-.95,0.275} \filldraw[rust,fill=white,line width=1.1pt] (-.79,0.305) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt,black!60] at (-.52,0.275) {$n=0$};
  \figcross[ink,line width=1.2pt]{-.95,0.825} \filldraw[rust,fill=white,line width=1.1pt] (-.79,0.855) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt] at (-.52,0.825) {$n=1$ common};
  \figcross[ink,line width=1.2pt]{-.95,1.375} \filldraw[rust,fill=white,line width=1.1pt] (-.79,1.405) circle (2.1pt);
  \node[figlabel,anchor=west,inner sep=2pt,black!60] at (-.52,1.375) {$n=2$};
 \end{scope}
 \node[figlabel] at (0,-2.2) {one term per law at $w$,};
 \node[figlabel] at (0,-2.58) {two terms at $\pm w'$};
 \node[figlabel] at (5.2,-2.2) {its modulus divided by $B$};
 \node[figlabel] at (5.2,-2.58) {tends to $1$, $2$ or $0$};
 \node[figlabel] at (10.4,-2.2) {equal weights and critical};
 \node[figlabel] at (10.4,-2.58) {values at common indices};
\end{tikzpicture}

%% file: sections/05_motion.tex
\section{Bounds for the motion of one zero}\label{sec:motion}

Sections~\ref{sec:motion}--\ref{sec:passages} prove Theorem~\ref{index}. We have to show that a zero of $F_\rho$ stays at a bounded distance from the balance point. In moving coordinates near the balance point, $F_\rho$ is up to a nonzero factor a sum $\e^{kz}g_++\e^{-kz}g_-$, with one term for each half law. The functions $g_+$ and $g_-$ solve the heat equation with the opposite drifts $k$ and $-k$, and they have few zeros.
This section contains bounds for the motion of a zero of one such function or of a sum of two. Section~\ref{sec:box} improves them for times comparable to the distance from the balance point, and Section~\ref{sec:passages} combines them with the integrability of the variance.

A zero is moved by all the other zeros, and close to a collision its velocity is unbounded. Our bounds for the displacement hold through collisions. The idea is that the forces between any two zeros are opposite (Figure~\ref{fig:maximum}). Instead of following one zero directly, we follow a running maximum of a potential generated by all zeros. In its velocity, the large pair forces cancel.

We write $B(c,r)$ for the open disc with center $c$ and radius $r$. The functions in Sections~\ref{sec:motion}--\ref{sec:passages} are holomorphic in time and space, and all times are real. We always assume that a function whose zeros we follow does not vanish identically at any time. This includes the sum of two factors in \eqref{twofactors}. We say that $g$ has \emph{the drift} $\beta\in\R$ if
\begin{equation}\label{drift}
 g_t=\tfrac12g_{zz}+\beta g_z .
\end{equation}

\subsection{Local factorization}
To study the zeros of a holomorphic function in a disc, we factor out the nearby zeros and bound the logarithmic derivative of the remaining part. We say that a function $G$ on $B(c,r)$ is \emph{represented} with $(N,b)$ if
\begin{equation}\label{represented}
 G(z)=h(z)\prod_{i=1}^n(z-p_i),\qquad n\le N,\qquad h\ne0,\qquad\Big|\frac{h'}h\Big|\le b\qquad\text{on }B(c,r).
\end{equation}
We say that $G$ \emph{has the size} $M\ge0$ \emph{near} $c$ \emph{at the scale} $r$ if $G$ is holomorphic on $B(c,32r)$ and if there is a real number $\Lambda$ such that
\begin{equation}\label{sized}
 |G|\le\e^{\Lambda+M}\ \text{ on }B(c,32r),\qquad|G(w)|\ge\e^{\Lambda-M}\ \text{ for some }w\text{ with }|w-c|\le r .
\end{equation}

\begin{lemma}\label{localrep}\lean{localrep}
Let $G$ be holomorphic on $B(0,32r)$ with $|G|\le\e^M$ there, and let $|G(w)|\ge\e^{-M'}$ for some $|w|\le r$, where $M+M'>0$. Then $G$ is represented on $B(0,6r)$ with
$N=5(M+M')$ and $b=12(M+M')/r$.
\end{lemma}

\begin{proof}
Let $p_1,\dots,p_n$ be the zeros in $|z|\le12r$, with multiplicities, and $h=G/\prod(z-p_i)$. On a circle of radius close to $32r$ we have $|z-p_i|\ge20r$, up to a small error, and
$|w-p_i|\le13r$. The maximum principle for $h$ gives $\e^{-M'}(13r)^{-n}\le\e^M(20r)^{-n}$, and so $n\le(M+M')/\log\frac{20}{13}$. It also gives $|h|\le\e^{M+M'}|h(w)|$. Since $h$ has no zeros in
$|z|\le12r$, the inequality of Borel and Carath\'eodory for $\log(h/h(w))$ and Cauchy's estimate give the bound for $h'/h$ on $|z|<6r$.
\end{proof}

So a function of size $M$ at the scale $r$ is represented on the disc of radius $6r$ with $(10M,24M/r)$.

\subsection{Forces}
We now express the velocities of zeros in terms of pair interactions. Let $g$ have the drift $\beta$ and let $p$ be a simple zero. Then $p'=-g_t/g_z=-\beta-g_{zz}/(2g_z)$ at $p$, and with \eqref{represented}
\begin{equation}\label{force}
 p_i'=-\beta-\sum_{l\ne i}\frac1{p_i-p_l}-\frac{h'}h(p_i).
\end{equation}
The force of $p_l$ on $p_i$ is the negative of the force of $p_i$ on $p_l$. For $\beta=0$ such equations were used in \cite{csv,rt}.

We also need a similar description for the zeros of a sum of two solutions. The sum is itself a solution, but in our applications it has many zeros, whereas the two terms and their Wronskian have few. Let $A_1$ and $A_2$ satisfy $A_t=\frac12A_{zz}+\kappa A$ with a constant $\kappa$, and let
\[
 f=A_1+A_2,\qquad D=\partial_zA_1\,A_2-A_1\,\partial_zA_2 .
\]
At a zero of $f$ with $D\ne0$ we have $D=-A_1f_z$ and $D_z=-A_1f_{zz}$, so a zero $Z$ of $f$ moves with the velocity
\begin{equation}\label{zeroofsum}
 Z'=-\frac{f_{zz}}{2f_z}=-\frac{D_z}{2D}.
\end{equation}
It is therefore moved by the zeros of the Wronskian $D$. With $P=\partial_zA_1/A_1$ and $Q=D_z/D$ one computes
\begin{equation}\label{wronskian}
 \frac{D_t}D=\tfrac12(Q_z+Q^2)-PQ+P_z+P^2+2\kappa .
\end{equation}
We consider the combined list of the zeros of $D$ and the zeros of $A_1$. At a zero of $D$ with multiplicity $m$, the residue of $D_t/D$ is $-m$ times its velocity. In the same way, the residues of $\frac12(P_z+P^2)$ give the velocities of the zeros of $A_1$. We add \eqref{wronskian} and $\frac12(P_z+P^2)$, and insert \eqref{represented} for $D$ and $A_1$. Products of two simple fractions have opposite residues at two different points. Squares and derivatives of one simple fraction have no residue, and products of a simple fraction with a regular part give a term of size $Cb$ for each zero. So the sums of velocities at the different locations are again given by opposite pair forces, each at most a constant times $1/|p-q|$, together with a term of size $Cb$ for each zero.

To integrate velocity bounds across collisions, we note that at all but finitely many times of a compact interval the zeros in a compact set are locally analytic functions of $t$ with constant multiplicities. Indeed, the power sums of the zeros in a small disc are holomorphic in $t$, and the number of distinct zeros is the rank of a Hankel matrix of power sums. This rank is constant except at isolated times. At the exceptional times the list of zeros is continuous, so we can integrate the bounds below on both sides.

\subsection{The running maximum}
We now construct a running maximum that stays close to a chosen coordinate $x$, while its time derivative weights the zeros so that opposite pair forces cancel. Let $x_1,\dots,x_n$ be real numbers and let $\alpha>0$. For $s,x\in\R$ put
\begin{equation}\label{envelope}
\begin{gathered}
 \psi(s)=2\alpha\sgn(s)\log\Big(1+\frac{|s|}\alpha\Big),\qquad\ell(s)=\psi'(s)=\frac{2\alpha}{\alpha+|s|},\qquad L(s)=\sum_i\ell(s-x_i),\\
 P(s)=s-\sum_i\psi(s-x_i),\qquad H(x)=\max_{s\le x}P(s),\qquad U(x)=x-H(x).
\end{gathered}
\end{equation}
The derivative of $P$ is $1-L$. So $L(s)\le1$ at each point $s$ with $H(x)=P(s)$, with equality if $s<x$. Since $\ell(s-x_i)\le1$ means $|s-x_i|\ge\alpha$, such a point $s$ keeps the distance $\alpha$ from all points $x_i$, and in particular $s\neq x$ if $x$ is one of them. The functions $H$ and $U$ are nondecreasing in $x$. If all $x_i$ and $x$ are in an interval of length $r$, then
\begin{equation}\label{envsize}
 |x-H(x)|\le Cn\alpha\log\Big(1+\frac{Cr}\alpha\Big),
\end{equation}
provided that $n\alpha\log(1+Cr/\alpha)\le r$. Now let the points $x_i$ and $x$ depend on time. At a time at which $H(x)$ is differentiable, its derivative is
\begin{equation}\label{envvelocity}
 \sum_i\ell(s-x_i)\,x_i'+(1-L(s))\,x'
\end{equation}
for every $s\le x$ with $H(x)=P(s)$. To see this, keep $s-x$ fixed and differentiate the resulting function of time, which touches $H(x)$ from below. The second term is zero if $s<x$.

The first term in \eqref{envvelocity} is a weighted sum of the velocities. Let $x_i=\phi(p_i)$, where $\phi(z)$ is the real or the imaginary part of $z-c$ multiplied by a cutoff function of $(z-c)/r$, and $c$ is the center of the disc, so that $\nabla\phi$ is bounded and has Lipschitz constant $C/r$. The number of zeros in a disc can change with time, but we need a list of fixed length. So we choose $\phi=0$ close to the boundary of the disc and complete the list by points $x_i=0$ until it has $N$ entries, where $N$ is
a bound for the number of zeros at all times. A zero that enters the disc then takes the place of one of these points, and a zero that leaves is replaced by one, so the list depends continuously on time. The added points do not move. In \eqref{envsize} and \eqref{cancel} below, $n$ is replaced by $N$. If the velocities $p_i'$ are given by opposite pair forces of size at most $C/|p_i-p_l|$ and a remainder of size at most $b$, then
\begin{equation}\label{cancel}
 \Big|\sum_i\ell(s-x_i)\,x_i'\Big|\le C\,L(s)\Big(\frac1\alpha+b+\frac nr\Big)\qquad\text{if }L(s)\le1 .
\end{equation}
For the proof we combine the two terms of each pair and use the Lipschitz bound for $\nabla\phi$ together with
\[
 |\ell(s-x)-\ell(s-y)|\le\frac{|x-y|}{2\alpha}\,\ell(s-x)\,\ell(s-y),
\]
so that the sum over all pairs is at most $CL(s)^2/\alpha+CnL(s)/r$. The remainders contribute at most $CbL(s)$. The factor $1/|p_i-p_l|$ is cancelled, and this is why collisions do no harm.

\begin{figure}[t]
\centering
\input{figures/03_maximum}
\caption{Left: four zeros and their velocities $-\sum_l1/(p_i-p_l)$. The two close zeros move fast, but the forces between them are opposite. Right: the
function $P$ in \eqref{envelope} and its running maximum $H$, computed for four points $x_i$ and $\alpha=\frac1{10}$. On each interval where $H$ is constant, it is equal to the value of $P$ at the left end, which is marked.}
\label{fig:maximum}
\end{figure}

\subsection{Three estimates}
We now combine the force identities with the running maximum to bound the motion of a zero in three situations: a single solution with drift, a sum of two solutions, and a sum of two solutions with opposite drifts.

\begin{lemma}\label{motion}\lean{motion}
There is a constant $C$ with the following properties. Let $Z$ be a continuous path on $[t_0,t_1]$ with values in the closed disc of radius $r$ about $c$, let $\tau=t_1-t_0$, $\alpha>0$ and $b\ge0$, and put
\[
 \mathcal D=\Big(\frac1\alpha+b+\frac Nr\Big)\tau+N\alpha\log\Big(1+\frac{Cr}\alpha\Big).
\]
All functions below are holomorphic for complex $t$ near $[t_0,t_1]$ and $z\in B(c,3r)$, in \ref{mo3} for $z\in B(c,5r)$, and they satisfy their equations there.
\begin{enumerate}
\item\label{mo1} Let $g$ have the drift $\beta$, let $g(t,\cdot)$ be represented on $B(c,3r)$ with $(N,b)$ for all $t$, and let $g(t,Z(t))=0$. Then
$|Z(t_1)-Z(t_0)|\le C(\mathcal D+|\beta|\tau)$.
\item\label{mo2} Let $A_1$, $A_2$, $D$ be as in \eqref{wronskian}, let $D(t,\cdot)$ and $A_1(t,\cdot)$ be represented on $B(c,3r)$ with $(N,b)$ for all $t$, and let $(A_1+A_2)(t,Z(t))=0$. Then
$|Z(t_1)-Z(t_0)|\le C\mathcal D$.
\item\label{mo3} Let $k_0>0$, and let $C$ depend on $k_0$. Let $g_+$ and $g_-$ have the drifts $k$ and $-k$ with $k\ge k_0$, let $r\ge1$, $k\tau\le r/2$ and
$C(1/\alpha+b+N/r)\le1$. Let the functions $g_\pm(t,\cdot\mp k(t-t_0))$ be represented on $B(c,3r)$ with $(N,b)$ for all $t$. If $Z$ stays in the disc of radius $r/2$ and
\begin{equation}\label{twofactors}
 \e^{kz}g_+(t,z)+\e^{-kz}g_-(t,z)=0\qquad\text{at }z=Z(t),
\end{equation}
then $|\im Z(t_1)-\im Z(t_0)|\le C\mathcal D$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $N\alpha\log(1+Cr/\alpha)>r$ there is nothing to prove in \ref{mo1} and \ref{mo2}, since the displacement is at most $2r$, and \ref{mo3} is similar. Otherwise let $x=\phi(Z)$, where $\phi$ is one of the two coordinates with a cutoff, equal to the coordinate on the disc of
radius $r$. The points $x_i$ are the values of $\phi$ at the zeros in $B(c,3r)$, completed by points $x_i=0$ to a list of length $CN$ as above. By \eqref{envsize} the
number $H(x)$ differs from $x$ by at most the second term of $\mathcal D$. We bound the derivative of $H(x)$.

In \ref{mo1} the list consists of the zeros of $g$. Then $Z$ belongs to the list, so $s<x$, and the claim follows from \eqref{envvelocity} and \eqref{cancel}.

In \ref{mo2} we use the list of the zeros of $D$ and $A_1$. If $s<x$ we argue as before. If $s=x$, then $L(x)\le1$. So all points of the list satisfy $|x-x_i|\ge\alpha$, which implies $1/|x-x_i|\le\ell(x-x_i)/\alpha$. The function $\phi$ has a bounded Lipschitz constant, so $|x-x_i|=|\phi(Z)-\phi(p_i)|\le C|Z-p_i|$ for every zero $p_i$ in $B(c,3r)$.
Hence $\sum_i1/|Z-p_i|\le CL(x)/\alpha\le C/\alpha$, and \eqref{zeroofsum} gives $|Z'|\le C(1/\alpha+b)$.

In \ref{mo3} we take the imaginary part and the list of all zeros of $g_+$ and $g_-$, where the cutoff moves with the drift. The drift is real and does not change the imaginary part. There are pair forces only within each of the two lists. If $s=x$ we also need to bound the velocity of $Z$. With $P_\pm=\partial_zg_\pm/g_\pm$ one finds for $f=\e^{kz}g_++\e^{-kz}g_-$ at a zero
\begin{equation}\label{quotient}
 \frac{f_{zz}}{f_z}=P_++P_-+\frac{\partial_zP_+-\partial_zP_-}{2k+P_+-P_-} .
\end{equation}
As before, $|P_\pm|\le C\epsilon$ and $|\partial_zP_\pm|\le C\epsilon$ with $\epsilon=1/\alpha+b+N/r$. By assumption $\epsilon$ is small compared with $k_0$, so the denominator is at least $k_0$, and $|Z'|\le C\epsilon$.
\end{proof}

The first two estimates do not use opposite drifts. The third one uses them to separate the two lists of zeros and make the denominator in \eqref{quotient} large.

\subsection{Consequences}
In our applications we know the sizes of the two factors rather than their local representations directly. Combining Lemma~\ref{localrep} with Lemma~\ref{motion} gives the following bounds on how fast a zero can move or leave a disc.

\begin{lemma}\label{exit}\lean{exit}
Let $0<k_0\le k\le k_1$. Let $g_+$ and $g_-$ have the drifts $k$ and $-k$, and suppose that both have the size $M\ge1$ near $c$ at the scale $r$ for all $t\in[t_0,t_1]$. Let $Z$ be a continuous path of zeros as in \eqref{twofactors}. The constant $C$ below depends on $k_0$ and $k_1$ only.
\begin{enumerate}
\item\label{ex1} The Wronskian $2kg_+g_-+\partial_zg_+g_--g_+\partial_zg_-$ has the size $CM$ near $c$ at the scale $3r/4$ if $CM\le r$.
\item\label{ex2} If $CM\le r$, $|Z-c|\le r$ on $[t_0,t_1]$ and $|Z(t_1)-Z(t_0)|\ge r/2$, then
\begin{equation}\label{exittime}
 r\le C\Big(1+\frac{M\log(2+r)}r\Big)(t_1-t_0).
\end{equation}
\item\label{ex3} For every $\eta>0$ there is $C_\eta$ such that $|\im Z(t_1)-\im Z(t_0)|\le\eta r$ if $r\ge1$, $C_\eta M\log(2+r)\le r$, $|Z-c|\le r/2$ on $[t_0,t_1]$ and $k(t_1-t_0)\le r/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The upper bound in \ref{ex1} is Cauchy's estimate. For the lower bound we use Lemma~\ref{localrep}. Each of the two functions has $O(M)$ zeros in a disc of radius $6r$, and on most of the disc of radius $3r/4$ both have a modulus of at least $\e^{\Lambda_\pm-CM}$ and a logarithmic
derivative of at most $CM/r$. At such a point the Wronskian is $g_+g_-(2k+O(M/r))$.

For \ref{ex2} we apply Lemma~\ref{motion}\ref{mo2} to $A_1=\e^{kz}g_+$ and $A_2=\e^{-kz}g_-$, which satisfy the equation with $\kappa=-k^2/2$. The Wronskian of $A_1$ and $A_2$ is the function in \ref{ex1}. By \ref{ex1} and Lemma~\ref{localrep}, both the Wronskian and $A_1$ are represented on $B(c,3r)$ with $N=CM$ and $b=C$. We choose $\alpha=c\min(1,r/(M\log(2+r)))$ with a small $c$. Then the second term in $\mathcal D$ is at most a small multiple of $r$, and the first one is the right side of \eqref{exittime}. In \ref{ex3} we use
Lemma~\ref{motion}\ref{mo3} with $N=CM$, $b=CM/r$ and $\alpha=\sqrt{r/(M\log(2+r))}$.
\end{proof}

If there is only one factor, shifting the spatial variable at velocity $-\beta$ removes the drift. The same argument with Lemma~\ref{motion}\ref{mo1} then gives a stronger statement: for a solution with the drift $\beta$ and the size $M$, where $M\log(2+r)$ is small compared with $r$, a zero stays within distance $\eta r$ of a point moving at velocity $-\beta$ over a time $Cr$.

Finally, we prove the large-distance bound for a single law that was used in the proof of Proposition~\ref{late}. For a law $\rho$ with support in $[-K,K]$ and $T_0<T_1$,
\[
 |F_\rho(T,z)|\le C\e^{K|z|},\qquad F_\rho(\re T,0)\ge c>0\qquad(T_0\le\re T\le T_1).
\]
For $T$ near the real axis $|F_\rho(T,0)|\geq c/2$. So $F_\rho(T,\cdot)$ has the size $CR$ near $0$ at every scale $R\ge1$, with $\Lambda=0$ in \eqref{sized}, and it is represented on $B(0,3R)$ with $N=CR$ and $b=C$.

\begin{lemma}\label{global}\lean{global}
Let $L_0\ge1$, let $g$ be an entire solution of $g_t=\frac12g_{zz}$, and for $t\in[T_0,T_1]$ let $g(t,\cdot)$ have the size $L_0R$ near $0$ at every scale $R\ge1$, with $\Lambda=0$ in \eqref{sized}. There are $\epsilon_0>0$ and $R_0\ge1$ that depend only on $L_0$, such that every continuous path $Z$ of zeros on an interval
$[t_0,t_1]\subset[T_0,T_1]$ with $t_1-t_0\le\epsilon_0$ and $|Z(t_0)|\le R/2$ for some $R\ge R_0$ stays in $|z|\le R$. Moreover, for every $r_0$ there is a bound for $|Z|$ that depends only on $L_0$, $T_0$, $T_1$ and $r_0$ and holds for all such $g$ and all continuous paths $Z$ of zeros on an interval $[T_0,t_1]\subset[T_0,T_1]$ with $|Z(T_0)|\le r_0$.
\end{lemma}

\begin{proof}
Until the path leaves the disc of radius $R$, Lemma~\ref{motion}\ref{mo1} with $N=CR$, $b=C$ and $\alpha=1/R$ gives a displacement of at most $C(R+1)(t_1-t_0)+C\log(1+CR^2)$. This is less than $R/2$ if $t_1-t_0$ is small and $R$ is large. For the last statement we use this in a finite number of steps, and double $R$ in each step.
\end{proof}

%% file: figures/03_maximum.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[black!5,rounded corners=2pt] (-2.05,-1.15) rectangle (2.05,4.55);
 \fill[black!5,rounded corners=2pt] (3.15,-1.15) rectangle (12.45,4.55);
 \node[figlabel,anchor=base] at (0,4.8) {forces between zeros};
 \node[figlabel,anchor=base] at (7.8,4.8) {the running maximum};
 \draw[black!45,line width=.5pt] (0,2.1) circle (1.72);
 \figcross[ink,line width=1.1pt]{0.000,1.950}
 \draw[rust,line width=1.3pt,-{Stealth[length=5pt]}] (0.015,1.821)--(0.116,0.961);
 \figcross[ink,line width=1.1pt]{0.030,2.270}
 \draw[rust,line width=1.3pt,-{Stealth[length=5pt]}] (0.016,2.399)--(-0.083,3.319);
 \figcross[ink,line width=1.1pt]{-1.200,2.320}
 \draw[rust,line width=1.3pt,-{Stealth[length=5pt]}] (-1.072,2.344)--(-0.539,2.442);
 \figcross[ink,line width=1.1pt]{1.150,1.750}
 \draw[rust,line width=1.3pt,-{Stealth[length=5pt]}] (1.025,1.713)--(0.491,1.555);
 \node[figlabel] at (0,-.02) {close zeros move fast,};
 \node[figlabel] at (0,-.42) {but the two forces};
 \node[figlabel] at (0,-.82) {are opposite};
 \begin{scope}[shift={(3.95,.15)}]
  \fill[ink!14] plot coordinates {(0.814,1.268) (0.856,1.265) (0.898,1.256) (0.940,1.239) (0.982,1.211) (1.024,1.168) (1.066,1.102) (1.080,1.071) (1.108,1.015) (1.150,0.950) (1.192,0.899) (1.233,0.854) (1.275,0.809) (1.317,0.761) (1.359,0.702) (1.401,0.623) (1.404,0.617) (1.443,0.542) (1.485,0.490) (1.527,0.455) (1.569,0.432) (1.611,0.418) (1.653,0.411) (1.695,0.409) (1.737,0.412) (1.779,0.418) (1.821,0.427) (1.863,0.439) (1.905,0.453) (1.947,0.469) (1.989,0.486) (2.031,0.505) (2.073,0.525) (2.115,0.547) (2.157,0.569) (2.199,0.592) (2.241,0.616) (2.282,0.641) (2.324,0.667) (2.366,0.692) (2.408,0.719) (2.450,0.745) (2.492,0.772) (2.534,0.800) (2.576,0.827) (2.618,0.855) (2.660,0.882) (2.702,0.910) (2.744,0.937) (2.786,0.965) (2.828,0.992) (2.870,1.019) (2.912,1.046) (2.954,1.072) (2.996,1.098) (3.038,1.123) (3.080,1.147) (3.122,1.171) (3.164,1.193) (3.206,1.214) (3.248,1.234) (3.290,1.252) (3.331,1.268)}--cycle;
  \fill[ink!14] plot coordinates {(3.486,1.299) (3.500,1.299) (3.515,1.298) (3.529,1.296) (3.544,1.292) (3.558,1.288) (3.573,1.283) (3.587,1.276) (3.601,1.267) (3.616,1.256) (3.630,1.243) (3.645,1.227) (3.659,1.207) (3.672,1.186) (3.674,1.183) (3.688,1.160) (3.703,1.141) (3.717,1.126) (3.731,1.113) (3.746,1.103) (3.760,1.095) (3.775,1.088) (3.789,1.083) (3.804,1.079) (3.818,1.077) (3.833,1.075) (3.847,1.074) (3.861,1.074) (3.876,1.075) (3.890,1.077) (3.905,1.079) (3.919,1.081) (3.934,1.084) (3.948,1.088) (3.962,1.092) (3.977,1.097) (3.991,1.101) (4.006,1.107) (4.020,1.112) (4.035,1.118) (4.049,1.124) (4.064,1.131) (4.078,1.137) (4.092,1.144) (4.107,1.151) (4.121,1.159) (4.136,1.166) (4.150,1.174) (4.165,1.182) (4.179,1.190) (4.194,1.199) (4.208,1.207) (4.222,1.216) (4.237,1.225) (4.251,1.233) (4.266,1.242) (4.280,1.252) (4.295,1.261) (4.309,1.270) (4.324,1.280) (4.338,1.289) (4.352,1.299)}--cycle;
  \fill[ink!14] plot coordinates {(5.891,2.335) (5.903,2.334) (5.915,2.333) (5.926,2.332) (5.938,2.329) (5.949,2.326) (5.961,2.322) (5.973,2.316) (5.984,2.310) (5.996,2.302) (6.007,2.292) (6.019,2.281) (6.031,2.267) (6.042,2.251) (6.048,2.241) (6.054,2.232) (6.065,2.216) (6.077,2.202) (6.089,2.191) (6.100,2.181) (6.112,2.173) (6.123,2.167) (6.135,2.161) (6.147,2.157) (6.158,2.154) (6.170,2.152) (6.181,2.151) (6.193,2.150) (6.205,2.150) (6.216,2.150) (6.228,2.152) (6.239,2.153) (6.251,2.155) (6.263,2.158) (6.274,2.161) (6.286,2.164) (6.297,2.168) (6.309,2.172) (6.321,2.176) (6.332,2.181) (6.344,2.186) (6.355,2.191) (6.367,2.197) (6.379,2.202) (6.390,2.208) (6.402,2.214) (6.413,2.221) (6.425,2.227) (6.437,2.234) (6.448,2.241) (6.460,2.248) (6.471,2.255) (6.483,2.262) (6.495,2.270) (6.506,2.278) (6.518,2.285) (6.529,2.293) (6.541,2.301) (6.553,2.309) (6.564,2.318) (6.576,2.326) (6.587,2.335)}--cycle;
  \draw[axis] (-0.594,0)--(8.262,0) node[above,figlabel,black,inner sep=2pt]{$s$};
  \draw[black!35,line width=.5pt,densely dashed] (1.080,0)--(1.080,1.071);
  \figcross[ink,line width=1.1pt]{1.080,0} \node[figlabel,anchor=north,inner sep=5pt,xshift=-2pt] at (1.080,0) {$x_1$};
  \draw[black!35,line width=.5pt,densely dashed] (1.404,0)--(1.404,0.617);
  \figcross[ink,line width=1.1pt]{1.404,0} \node[figlabel,anchor=north,inner sep=5pt,xshift=3pt] at (1.404,0) {$x_2$};
  \draw[black!35,line width=.5pt,densely dashed] (3.672,0)--(3.672,1.186);
  \figcross[ink,line width=1.1pt]{3.672,0} \node[figlabel,anchor=north,inner sep=5pt] at (3.672,0) {$x_3$};
  \draw[black!35,line width=.5pt,densely dashed] (6.048,0)--(6.048,2.241);
  \figcross[ink,line width=1.1pt]{6.048,0} \node[figlabel,anchor=north,inner sep=5pt] at (6.048,0) {$x_4$};
  \draw[ink,line width=1.1pt,line join=round] plot coordinates {(-0.432,0.426) (-0.324,0.528) (-0.216,0.628) (-0.108,0.724) (0.000,0.817) (0.108,0.905) (0.216,0.988) (0.324,1.064) (0.432,1.132) (0.540,1.191) (0.648,1.236) (0.756,1.264) (0.864,1.264) (0.929,1.245) (0.972,1.219) (0.983,1.210) (1.015,1.178) (1.048,1.134) (1.064,1.105) (1.080,1.071) (1.096,1.036) (1.112,1.006) (1.145,0.957) (1.177,0.915) (1.188,0.903) (1.231,0.856) (1.253,0.833) (1.296,0.786) (1.307,0.774) (1.339,0.732) (1.372,0.682) (1.388,0.652) (1.404,0.617) (1.420,0.582) (1.436,0.553) (1.469,0.508) (1.501,0.475) (1.512,0.466) (1.555,0.439) (1.620,0.416) (1.728,0.411) (1.836,0.431) (1.944,0.467) (2.052,0.515) (2.160,0.571) (2.268,0.633) (2.376,0.698) (2.484,0.767) (2.592,0.837) (2.700,0.909) (2.808,0.979) (2.916,1.048) (3.024,1.115) (3.132,1.176) (3.240,1.231) (3.348,1.274) (3.456,1.298) (3.521,1.297) (3.564,1.286) (3.575,1.282) (3.607,1.263) (3.640,1.233) (3.656,1.212) (3.672,1.186) (3.688,1.160) (3.704,1.139) (3.737,1.109) (3.769,1.091) (3.780,1.086) (3.823,1.076) (3.888,1.076) (3.996,1.103) (4.104,1.150) (4.212,1.209) (4.320,1.278) (4.428,1.352) (4.536,1.430) (4.644,1.512) (4.752,1.595) (4.860,1.680) (4.968,1.766) (5.076,1.851) (5.184,1.935) (5.292,2.017) (5.400,2.096) (5.508,2.170) (5.616,2.237) (5.724,2.292) (5.832,2.328) (5.897,2.335) (5.940,2.329) (5.951,2.326) (5.983,2.310) (6.016,2.284) (6.032,2.266) (6.048,2.241) (6.064,2.217) (6.080,2.198) (6.113,2.173) (6.145,2.158) (6.156,2.155) (6.199,2.150) (6.264,2.158) (6.372,2.199) (6.480,2.260) (6.588,2.335) (6.696,2.419) (6.804,2.511) (6.912,2.607) (7.020,2.708) (7.128,2.813) (7.236,2.920) (7.344,3.031) (7.452,3.143) (7.560,3.258) (7.668,3.374) (7.776,3.492) (7.884,3.612) (7.992,3.733)};
  \draw[rust,line width=1.7pt,line join=round] plot coordinates {(-0.432,0.426) (-0.380,0.475) (-0.328,0.524) (-0.276,0.573) (-0.224,0.620) (-0.172,0.667) (-0.121,0.713) (-0.069,0.759) (-0.017,0.803) (0.035,0.846) (0.087,0.888) (0.139,0.929) (0.191,0.969) (0.243,1.007) (0.295,1.044) (0.347,1.079) (0.399,1.112) (0.451,1.143) (0.502,1.172) (0.554,1.198) (0.606,1.221) (0.658,1.240) (0.710,1.255) (0.762,1.265) (0.814,1.268) (3.331,1.268) (3.331,1.268) (3.338,1.270) (3.344,1.273) (3.351,1.275) (3.357,1.277) (3.364,1.279) (3.370,1.281) (3.377,1.282) (3.383,1.284) (3.389,1.286) (3.396,1.287) (3.402,1.289) (3.409,1.290) (3.415,1.292) (3.422,1.293) (3.428,1.294) (3.434,1.295) (3.441,1.296) (3.447,1.297) (3.454,1.298) (3.460,1.298) (3.467,1.299) (3.473,1.299) (3.479,1.299) (3.486,1.299) (4.352,1.299) (4.352,1.299) (4.417,1.344) (4.481,1.389) (4.545,1.437) (4.609,1.485) (4.673,1.534) (4.737,1.584) (4.801,1.634) (4.865,1.684) (4.930,1.735) (4.994,1.786) (5.058,1.837) (5.122,1.887) (5.186,1.937) (5.250,1.986) (5.314,2.034) (5.378,2.081) (5.443,2.126) (5.507,2.169) (5.571,2.210) (5.635,2.247) (5.699,2.280) (5.763,2.308) (5.827,2.327) (5.891,2.335) (6.587,2.335) (6.587,2.335) (6.675,2.403) (6.763,2.475) (6.851,2.552) (6.939,2.632) (7.026,2.714) (7.114,2.799) (7.202,2.886) (7.290,2.975) (7.377,3.065) (7.465,3.157) (7.553,3.251) (7.641,3.345) (7.729,3.440) (7.816,3.537) (7.904,3.634) (7.992,3.733)};
  \fill[rust] (0.814,1.268) circle (1.9pt);
  \fill[rust] (3.486,1.299) circle (1.9pt);
  \fill[rust] (5.891,2.335) circle (1.9pt);
  \node[figlabel,anchor=south east,inner sep=3pt] at (7.614,3.316) {$H$};
  \node[figlabel,anchor=west,inner sep=4pt] at (2.484,0.627) {$P$};
 \end{scope}
 \node[figlabel] at (7.8,-.82) {points with $H=P$ have at least the distance $\alpha$ from all $x_i$};
\end{tikzpicture}

%% file: sections/06_box.tex
\section{Motion during a time comparable to the distance}\label{sec:box}

A zero at distance $R$ from the balance point must be controlled over time intervals much longer than $R$. We divide such a time into intervals of length comparable to $R$. The estimates of the previous section bound the motion on one such interval in general only by a small multiple of $R$, and the sum of these bounds over many intervals can be too large. The next lemma uses the opposite drifts and gives a bound that is linear in the size $M$ of the two factors, up to a logarithm. In our application the number $M$ will be a constant times $R$ times the integral of the variance over a longer interval around it.

\begin{lemma}\label{box}\lean{box}
Let $0<k_0\le k_1$ and $0<\eta\le\min(\frac1{100},\frac{k_0}{32})$. There are $h\ge4$, $C>0$ and $c>0$ with the following property. Let $k_0\le k\le k_1$, $D\ge1$, $M>0$ and $M\log(2+D)\le cD$. Let $g_+$ and $g_-$ be entire with the drifts $k$ and $-k$, and suppose that for
$|t-T|\le hD$
\begin{equation}\label{boxhyp}
 |g_\pm(t,z)|\le\e^M\ \text{ for }|z|<hD,\qquad |g_\pm(t,w_\pm)|\ge\e^{-M}\ \text{ for some }|w_\pm|\le D .
\end{equation}
Let $Z$ be a continuous path of zeros of $\e^{kz}g_++\e^{-kz}g_-$ on $[T-3D,T]$ with $|Z|\le\eta D$. Then
\begin{equation}\label{boxbound}
 |Z(s)-Z(T)|\le CM\log(2+D)\qquad(T-D\le s\le T).
\end{equation}
\end{lemma}

The rest of this section is the proof. The two factors have about $M$ zeros at a distance of the order $D$. The zeros of $g_+$ drift to the left with speed $k$, and those of $g_-$ drift to the right. So each zero of $g_+$ or $g_-$ stays close to $Z$ only briefly, and there are few of them (Figure~\ref{fig:drift}). To turn this into a bound on $Z$, we first build a nondecreasing function that measures how many zeros pass near a path. We then bisect the time interval to separate times when zeros of the two factors are nearby from times when they stay away, and finally sum the motion of $Z$ over the resulting intervals.

\subsection{Two increasing functions}\label{sec:increase}
We construct one such function for the zeros of $g_+$ and one for the zeros of $g_-$, along a slowly varying real path. If $h$ is large, then by Lemma~\ref{localrep} the functions $g_\pm(t,\cdot)$ are represented with $(CM,CM/D)$ on a disc about zero whose radius is a large multiple of $D$. Let $\phi$ be the real part with a cutoff at this large scale. With a fixed large number $\alpha$, we
apply the construction \eqref{envelope} to the two lists
\begin{equation}\label{lists}
 x_i^\pm(t)=\phi\big(p_i^\pm\pm k(t-T)\big),
\end{equation}
where $p_i^\pm$ are the zeros of $g_\pm(t,\cdot)$. As in Section~\ref{sec:motion} we complete each list by points $x_i^\pm=0$ to a fixed length $CM$. In these coordinates the drift is removed, and the velocities of the points come only from pair forces and a remainder $O(M/D)$. Let $\ell$, $L_\pm$ and $U_\pm$ be the functions in \eqref{envelope} for the two lists. For a Lipschitz function $x(t)$ with
$|x'|\le k_0/2$ and $|x|\leq CD$ we put
\[
 W_x(t)=U_+\big(t,x+k(t-T)\big)-U_-\big(t,x-k(t-T)\big).
\]
Let $s\le X=x\pm k(t-T)$ be a point at which the maximum $H_\pm(t,X)$ is attained. By \eqref{envvelocity} the derivative of $\pm U_\pm(t,X)$ is
\[
 \pm\Big(L_\pm(s)X'-\sum_i\ell(s-x_i^\pm)(x_i^\pm)'\Big)\ge L_\pm(s)\Big(k-|x'|-\frac C\alpha-\frac{CM}D\Big)\ge\frac{k_0}4L_\pm(s),
\]
because the bound \eqref{cancel} contains a factor $L_\pm(s)$. Since $L_\pm(s)=1$ or $s=X$,
\begin{equation}\label{growth}
 W_x'\ge\frac{k_0}4\Big(\min\big(1,L_+(x+k(t-T))\big)+\min\big(1,L_-(x-k(t-T))\big)\Big).
\end{equation}
So $W_x$ is nondecreasing, and each of its two parts is nondecreasing too. By \eqref{envsize},
\begin{equation}\label{total}
 0\le W_x(t_1)-W_x(t_0)\le CM\log(2+D)
\end{equation}
for all times under consideration. The number on the right is the bound that we want, and the growth of $W_x$ measures how many zeros come close to $x$.

To detect times when many zeros cluster near a point, we also need a lower bound for the spatial growth of $U_\pm$. For a point $x_0$, $r\ge\alpha$ and a list $(x_i)$ let
\begin{equation}\label{push}
 \Pi(x_0,r)=\sum_{|x_i-x_0|\le r}\alpha\log\Big(1+\frac r\alpha\Big)+\sum_{|x_i-x_0|>r}\frac{\alpha r}{\alpha+|x_i-x_0|}.
\end{equation}

\begin{lemma}\label{spreadlemma}\lean{spreadlemma}
There is $c>0$ such that $U(x_0+4r)-U(x_0-4r)\ge c\min(r,\Pi(x_0,r))$.
\end{lemma}

\begin{proof}
If $H$ is constant on $[x_0-4r,x_0-2r]$ or on $[x_0+2r,x_0+4r]$, then $U$ increases by $2r$ there. Otherwise there are points $s_-$ and $s_+$ in these two intervals with $H(s_\pm)=P(s_\pm)$, and
\[
 U(s_+)-U(s_-)=\sum_i\big(\psi(s_+-x_i)-\psi(s_--x_i)\big).
\]
A point with $|x_i-x_0|\le r$ is at a distance of at least $r$ from both $s_\pm$ and between them, so its term is at least $4\alpha\log(1+r/\alpha)$. For the other points we use $\psi'=\ell$.
\end{proof}

\begin{figure}[t]
\centering
\input{figures/04_drift}
\caption{Left: the zeros of the two factors in space and time, and the path $Z$ (schematic). The zeros of $g_+$ and $g_-$ move in opposite directions, and only during the
shaded times some of them are close to $Z$. Right: the function $W_x$ for $x=0$, computed for zeros that move with the constant speeds shown on the left. It grows fastest when zeros pass.}
\label{fig:drift}
\end{figure}

\subsection{Bisection}
To separate the times when zeros of the two factors are nearby from the times when they stay away, we bisect $[T-D,T]$ repeatedly. For an interval $I=[t_I-d,t_I]$ let $\Pi_\pm(I,t)$ be the number \eqref{push} for the list $(x_i^\pm(t))$, with $x_0=\re Z(t_I)\pm k(t-T)$ and $r=8h_0d$, where $h_0\ge\max(1,6k_1,\alpha)$ is a constant. We call $I$ \emph{quiet} if
\[
 \Pi_\pm(I,t)\le\epsilon d\qquad(t_I-3d\le t\le t_I)
\]
for both signs, where $\epsilon>0$ is a small fixed number. We bisect an interval if it is quiet and $d\ge2$, and we stop otherwise. This leaves final intervals of two kinds: quiet ones with $1\le d<2$, where no zero of the two factors comes close to $Z$, and ones that are not quiet, near which $W_x$ grows by at least a multiple of $d$. The next lemma bounds the motion of $Z$ on a quiet interval. It starts from a bound for the variation of $\re Z$ and improves it, so that the improved bound can be used on the two halves of the interval.

\begin{lemma}\label{sparse}\lean{sparse}
Let $0<k_0\le k_1$, $0<\eta\le\min(\frac1{100},\frac{k_0}5)$ and $h_0\ge\max(1,6k_1)$. There is $\epsilon_1>0$ with the following property. Let $k_0\le k\le k_1$, $d\ge1$, and let $g_\pm$ be entire with the drifts $\pm k$. Let $Z$ be a continuous path of zeros of $\e^{kz}g_++\e^{-kz}g_-$ on
$[t_I-3d,t_I]$. Suppose that at all these times $g_+$ and $g_-$ are represented on $B(Z(t_I),4h_0d)$ with $(n,\epsilon_1)$, where $n$ is an integer with $n\log(2+d)\le\epsilon_1d$, and that $|\re Z(t)-\re Z(t_I)|\le2\eta d$. Then
\begin{align}
 |\re Z(t)-\re Z(t_I)|&\le\tfrac12\eta d&&(t_I-2d\le t\le t_I),\label{realstep}\\
 |\im Z(t)-\im Z(t_I)|&\le\eta d&&(t_I-3d\le t\le t_I).\label{imstep}
\end{align}
\end{lemma}

\begin{proof}
We write $\epsilon$ for $\epsilon_1$. If $n=0$, there are no zeros nearby. Then $P_\pm=\partial_zg_\pm/g_\pm$ and their derivatives are $O(\epsilon)$ near the path, and \eqref{quotient} gives $|Z'|\le C\epsilon$. This proves both claims.

Now let $n\ge1$. The assumption on $n$ forces $d$ to be large when $\epsilon$ is small. The estimate \eqref{imstep} follows from Lemma~\ref{motion}\ref{mo3} with $\alpha=\epsilon^{-1/2}$ in a bounded number of steps. To prove \eqref{realstep}, we compare the sizes of the two factors. We show that these sizes change slowly, so that the two terms of the sum balance near a fixed vertical line. Away from this line one term dominates, and there a zero would follow the drift, which contradicts the assumption on $\re Z$. Let $\pi_\pm(t)$ be the maximum of $|g_\pm(t,\cdot)|$ on the disc of radius $d$ about
$Z(t_I)$. It changes slowly in time. Indeed, the maximum of $|g_\pm(t,\cdot)|$ on the disc of radius $4d$ is at most $\exp(C(n+\epsilon d))\,\pi_\pm(t)$. By the three circles theorem the maximum on the disc of radius $(1+\theta)d$ is at most
$\exp(C\theta(n+\epsilon d))\,\pi_\pm(t)$ for $0<\theta\le1$. We choose $\theta=\min(1,1/(n+\epsilon d))$. Let $z_0$ be a point at which the maximum $\pi_\pm(t)$ is attained. Cauchy's estimate on the disc of radius $\theta d$ about $z_0$ gives
\[
 \Big|\frac{\partial_zg_\pm}{g_\pm}\Big|\le C\Big(\frac nd+\epsilon+\frac1d\Big),\qquad\Big|\frac{\partial_z^2g_\pm}{g_\pm}\Big|\le C\Big(\frac nd+\epsilon+\frac1d\Big)^2\qquad\text{at }z_0 .
\]
So $\log\pi_\pm$ changes by at most $C\epsilon' d$ over a time of length $3d$, where $\epsilon'\to0$ as $\epsilon\to0$. Here we use that $d$ is large, so that $1/d$ is small.

Hence there are constants $\Lambda_\pm$, independent of $t$, such that $\log\pi_\pm(t)=\Lambda_\pm+O(\epsilon'd)$. Let $x_*=(\Lambda_--\Lambda_+)/(2k)$. At points with $\re z\ge x_*+\theta_1d$ the term $\e^{kz}g_+$ is larger than $\e^{-kz}g_-$ by a factor $\exp(ck\theta_1d)$, except near the zeros of $g_+$. So in this region the function
\[
 \e^{-kz}\big(\e^{kz}g_++\e^{-kz}g_-\big)=g_++\e^{-2kz}g_- ,
\]
which has the drift $k$, is up to the zero-free factor of $g_+$ close to a polynomial of degree $n$. By Lemma~\ref{localrep} it is represented on discs of a radius comparable to $\theta_1d$ with $(Cn,C\epsilon+Cn/d)$. Suppose that $\re Z(t)\ge x_*+2\theta_1d$ for some $t\in[t_I-2d,t_I]$. We follow the zero backwards in time, so that the drift pushes it further to the right and keeps it in this region. Applying Lemma~\ref{motion}\ref{mo1} in moving discs, we see that it follows the drift up to a small error, so $\re Z(t-d)\ge\re Z(t)+\frac9{10}kd$. This contradicts the assumption on $\re Z$, which bounds the difference of the two real parts by $4\eta d\le\frac45k_0d$. Hence $\re Z(t)$ stays below $x_*+2\theta_1d$ on $[t_I-2d,t_I]$, and in the same way $\re Z(t)\ge x_*-2\theta_1d$. Comparing the values at $t$ and $t_I$ with $\theta_1=\eta/8$ gives \eqref{realstep}.
\end{proof}

Lemma~\ref{sparse} applies to a quiet interval if $\epsilon$ and $M/D$ are small. Indeed, by \eqref{push} at most $C\epsilon d/\log(2+d)$ points of each list satisfy $|x_i^\pm-x_0|\le8h_0d$. We put the corresponding zeros into the product in \eqref{represented}. For every other zero and every point $z$ of $B(Z(t_I),4h_0d)$ the distance is at least
$\frac12|x_i^\pm-x_0|$. So by the second sum in \eqref{push} these zeros contribute $O(\epsilon)$ to the logarithmic derivative, and the factor without zeros contributes $O(M/D)$.

If $I$ satisfies \eqref{realstep}, then its two halves satisfy the assumption on $\re Z$, since for $d'=d/2$ the interval of length $3d'$ before the end of a half is contained in $[t_I-2d,t_I]$, and $2\cdot\frac12\eta d=2\eta d'$. The interval $[T-D,T]$ satisfies the assumption because $|Z|\le\eta D$. So the assumption holds for all intervals that
occur, the final ones included.

\subsection{The sum over the final intervals}

\begin{proof}[Proof of Lemma~\ref{box}]
Let $x(t)$ be the piecewise linear function that agrees with $\re Z$ at the end points of the final intervals. By the assumption on $\re Z$, which holds for all final intervals, its slope is at most $2\eta\le k_0/16$. We extend $x$ by constants outside $[T-D,T]$ and use the function $W=W_x$ from Section~\ref{sec:increase}. By \eqref{total} its total growth is at most $CM\log(2+D)$. We now bound the oscillation of $Z$ separately on the quiet final intervals and on the remaining ones.

\emph{Quiet final intervals.} Let $I$ be quiet with $1\le d<2$. If $\epsilon$ is small, then the first sum in \eqref{push} is empty, so all zeros of the two factors stay at least a constant distance from $Z$. Hence
\[
 \Big|\frac{\partial_zg_\pm}{g_\pm}\Big|+\Big|\partial_z\frac{\partial_zg_\pm}{g_\pm}\Big|\le C\Big(L_\pm\big(x\pm k(t-T)\big)+\frac MD\Big)
\]
at $Z(t)$ for $t\in I$, where $L_\pm$ is also small. By \eqref{quotient} and \eqref{growth} we have $|Z'|\le CW'+CM/D$. Integrating over all quiet final intervals, whose total length is at most $D$, we see that the sum of the oscillations of $Z$ over these intervals is at most $C(M\log(2+D)+M)$.

\emph{Other final intervals.} Let $I$ not be quiet. Then there are a sign and a time $t\in[t_I-3d,t_I]$ with $\Pi_\pm(I,t)>\epsilon d$. We take the sign $+$. By Lemma~\ref{spreadlemma} the function $U_+(t,\cdot)$ increases by at least $cd$ on an interval about $\re Z(t_I)+k(t-T)$ whose length is a multiple of $d$. We join its end points to the graph of $x$: there is a constant $\beta$ such that $x(t-\beta d)$ can be joined to the left end point, and the right end point to $x(t+\beta d)$, by lines of slope at most $k_0/2$. By \eqref{growth} the function $U_+$ is nondecreasing along each such line. Following $U_+$ from $x(t-\beta d)$ to the left end point, across the interval at time $t$, and then from the right end point to $x(t+\beta d)$, and using that the other term of $W$ is nondecreasing along the graph of $x$, we obtain
\[
 W(t+\beta d)-W(t-\beta d)\ge cd .
\]
We choose a disjoint subfamily among the intervals $[t-\beta d,t+\beta d]$, beginning with the longest ones, whose threefold enlargements cover all of them. Taking $\beta$ large enough that each final interval $I$ is contained in its interval $[t-\beta d,t+\beta d]$, and using that the final intervals are disjoint, we see that the sum of their lengths $d$ is at most a constant times the sum over the disjoint subfamily, and hence at most a constant times the total growth of $W$. If $I$ is not $[T-D,T]$, then its parent interval is quiet, so Lemma~\ref{sparse} and the assumption on $\re Z$ for the parent interval show that the oscillation of $Z$ on $I$ is at most $Cd$. If $[T-D,T]$ itself is not quiet, then it is the only final interval, and this bound follows from $|Z|\le\eta D$. Summing over these intervals gives a total oscillation of at most $CM\log(2+D)$.

Together we have \eqref{boxbound}.
\end{proof}

%% file: figures/04_drift.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[black!5,rounded corners=2pt] (-2.75,-.95) rectangle (2.75,5.15);
 \fill[black!5,rounded corners=2pt] (4.35,-.95) rectangle (8.45,5.15);
 \node[figlabel,anchor=base] at (0,5.4) {zeros of the two factors};
 \node[figlabel,anchor=base] at (6.4,5.4) {growth of $W_x$};
 \fill[ink!14] (-2.45,0.560) rectangle (2.45,1.288); \fill[ink!14] (4.65,0.560) rectangle (8.2,1.288);
 \node[figlabel] at (3.55,0.924) {not quiet};
 \draw[black!35,line width=.4pt] (2.45,0.560)--(2.75,0.560) (2.45,1.288)--(2.75,1.288);
 \fill[ink!14] (-2.45,2.744) rectangle (2.45,3.584); \fill[ink!14] (4.65,2.744) rectangle (8.2,3.584);
 \node[figlabel] at (3.55,3.164) {not quiet};
 \draw[black!35,line width=.4pt] (2.45,2.744)--(2.75,2.744) (2.45,3.584)--(2.75,3.584);
 \node[figlabel] at (3.55,2.016) {quiet};
 \begin{scope}
  \clip (-2.45,0) rectangle (2.45,4.480);
  \draw[ink,line width=1.1pt] (1.330,0)--(-6.270,4.480);
  \draw[ink,line width=1.1pt] (1.520,0)--(-6.080,4.480);
  \draw[ink,line width=1.1pt] (1.758,0)--(-5.843,4.480);
  \draw[ink,line width=1.1pt] (5.178,0)--(-2.422,4.480);
  \draw[ink,line width=1.1pt] (5.510,0)--(-2.090,4.480);
  \draw[ink,line width=1.1pt] (-2.090,0)--(-9.690,4.480);
  \draw[ink,line width=1.1pt] (10.640,0)--(3.040,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (-1.425,0)--(6.175,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (-5.035,0)--(2.565,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (-5.320,0)--(2.280,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (-5.652,0)--(1.947,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (2.280,0)--(9.880,4.480);
  \draw[rust,line width=1.1pt,densely dashed] (-9.880,0)--(-2.280,4.480);
 \end{scope}
 \draw[white,line width=3.6pt] plot[smooth,tension=.6] coordinates {(0.000,0.000) (0.000,0.280) (0.000,0.560) (-0.070,0.784) (0.060,0.980) (0.150,1.176) (0.150,1.456) (0.150,2.016) (0.150,2.632) (0.200,2.884) (0.080,3.136) (-0.040,3.360) (-0.030,3.640) (-0.020,4.032) (-0.020,4.480)};
 \draw[black,line width=1.6pt] plot[smooth,tension=.6] coordinates {(0.000,0.000) (0.000,0.280) (0.000,0.560) (-0.070,0.784) (0.060,0.980) (0.150,1.176) (0.150,1.456) (0.150,2.016) (0.150,2.632) (0.200,2.884) (0.080,3.136) (-0.040,3.360) (-0.030,3.640) (-0.020,4.032) (-0.020,4.480)};
 \node[figlabel,anchor=west,inner sep=4pt] at (.1,1.680) {$Z$};
 \draw[axis] (-2.45,-.12)--(2.6,-.12) node[below,figlabel,black,inner sep=3pt,xshift=-6pt]{$\re z$}; \draw[axis] (-2.45,-.12)--(-2.45,4.85) node[right,figlabel,black,inner sep=3pt,yshift=-2pt]{$t$};
 \draw[ink,line width=1.4pt,line join=round] plot coordinates {(4.750,0.000) (4.764,0.045) (4.778,0.090) (4.793,0.134) (4.808,0.179) (4.824,0.224) (4.840,0.269) (4.857,0.314) (4.876,0.358) (4.895,0.403) (4.915,0.448) (4.937,0.493) (4.962,0.538) (4.988,0.582) (5.019,0.627) (5.054,0.672) (5.097,0.717) (5.158,0.762) (5.221,0.806) (5.283,0.851) (5.344,0.896) (5.395,0.941) (5.441,0.986) (5.485,1.030) (5.527,1.075) (5.568,1.120) (5.608,1.165) (5.648,1.210) (5.687,1.254) (5.725,1.299) (5.764,1.344) (5.802,1.389) (5.840,1.434) (5.878,1.478) (5.916,1.523) (5.954,1.568) (5.992,1.613) (6.030,1.658) (6.064,1.702) (6.080,1.747) (6.096,1.792) (6.112,1.837) (6.127,1.882) (6.143,1.926) (6.159,1.971) (6.174,2.016) (6.190,2.061) (6.206,2.106) (6.222,2.150) (6.238,2.195) (6.254,2.240) (6.271,2.285) (6.288,2.330) (6.305,2.374) (6.323,2.419) (6.353,2.464) (6.394,2.509) (6.434,2.554) (6.476,2.598) (6.517,2.643) (6.559,2.688) (6.602,2.733) (6.646,2.778) (6.690,2.822) (6.737,2.867) (6.785,2.912) (6.837,2.957) (6.895,3.002) (6.958,3.046) (7.020,3.091) (7.082,3.136) (7.145,3.181) (7.207,3.226) (7.269,3.270) (7.332,3.315) (7.394,3.360) (7.456,3.405) (7.513,3.450) (7.564,3.494) (7.613,3.539) (7.640,3.584) (7.665,3.629) (7.687,3.674) (7.707,3.718) (7.727,3.763) (7.745,3.808) (7.762,3.853) (7.779,3.898) (7.795,3.942) (7.810,3.987) (7.825,4.032) (7.839,4.077) (7.852,4.122) (7.866,4.166) (7.879,4.211) (7.891,4.256) (7.903,4.301) (7.915,4.346) (7.927,4.390) (7.939,4.435) (7.950,4.480)};
 \draw[axis] (4.65,-.12)--(8.35,-.12) node[below,figlabel,black,inner sep=3pt,xshift=-6pt]{$W_x$}; \draw[axis] (4.65,-.12)--(4.65,4.85) node[right,figlabel,black,inner sep=3pt,yshift=-2pt]{$t$};
 \draw[ink,line width=1.1pt] (-2.3,-.72)--(-1.85,-.72) node[right,figlabel,black,inner sep=3pt]{zeros of $g_+$};
 \draw[rust,line width=1.1pt,densely dashed] (.2,-.72)--(.65,-.72) node[right,figlabel,black,inner sep=3pt]{zeros of $g_-$};
\end{tikzpicture}

%% file: sections/07_passages.tex
\section{A zero stays near the balance point}\label{sec:passages}

We return to a law $\rho$ with the ends $\pm K$ and to a continuous path $z(T)$ of zeros of $F=F_\rho$. Let
\[
 \gamma(T)=\max\big(|\re z(T)-a(T)|,\,|\im z(T)|\big)
\]
be its distance to the balance point. Suppose that $\gamma$ is not bounded. Then for every large $R$ of the form $2^i$ there is a \emph{passage}, that is, a time interval in which $\gamma$ grows from $R$ to $2R$ for the first time. During a passage we can bound the motion by an integral of the variance $v$. The bound from Section~\ref{sec:box} also contains the variance at earlier times, so close to the beginning of a passage it would count the same times for many passages. We therefore use it only after an initial time comparable to $R$, and for the initial part we prove a bound that contains only later times. This bound also shows that no passage with a small integral is short. Since $v$ is integrable, the integrals in these bounds, suitably normalized, have a finite sum over all passages. So in some passage the integral remains small after multiplication by the logarithms in our bounds, and then $\gamma$ cannot reach $2R$ (Figure~\ref{fig:passages}).

\begin{figure}[t]
\centering
\input{figures/08_passages}
\caption{The proof of Theorem~\ref{index} (schematic). Left: if $\gamma$ is not bounded, then it grows from $R=2^i$ to $2R$ for every large $i$, between the times $T_i$ and $T_{i+1}$. The number $e_i$, defined at the end of the section, is the sum of $1/R$ and of integrals of $v$ after the time $T_i$. Since $\sum_ie_i<\infty$, there are passages for which $e_i$ is small even after multiplication by $\log R\,\log\log R$. The shaded passage is of this kind. Right: such a passage in more detail. Proposition~\ref{start} gives $\gamma\le\frac95R$ up to the time $T_i+JR$, and after that $\gamma$ changes by less than $R/10$. So $\gamma$ cannot reach $2R$, a contradiction.}
\label{fig:passages}
\end{figure}

\subsection{Moving coordinates}
To study $F$ near a time $T_1$, we shift to moving coordinates and split $F$ into the two half laws. Fix $T_1$ and choose real numbers $d$ and $k>0$. Put $m_\pm=d\pm k$, let $\E_\pm$ be the expectation for the weighted half laws at the time $T_1$, and let
\begin{equation}\label{factors}
 g_\pm(t,u)=\E_\pm\exp\Big(uD_\pm+t\Big(\pm kD_\pm+\frac{D_\pm^2}2\Big)\Big),\qquad D_\pm=X-m_\pm .
\end{equation}
Then
\begin{equation}\label{splitF}
 F(T_1+t,a(T_1)-dt+u)=S(T_1)\,\e^{du+t(k^2-d^2)/2}\big(\e^{ku}g_+(t,u)+\e^{-ku}g_-(t,u)\big),
\end{equation}
since $\frac12X^2-dX=\frac12(k^2-d^2)\pm kD_\pm+\frac12D_\pm^2$. The functions $g_\pm$ are entire and have the drifts $\pm k$. We will choose $d$ and $k$ so that $m_\pm$ are the means of the two half laws at $T_1$ or at a later time. Then
$\frac K2\le k\le2K$, and $\pm kD_\pm+\frac12D_\pm^2=\pm D_\pm(k\pm\frac12D_\pm)$ has the sign of $\pm D_\pm$ and is comparable to $\pm D_\pm$.

\subsection{Long passages}
We first bound the motion of $\gamma$ near a time $T_1$ that is late compared with $R$. For $D\ge1$ let
\begin{equation}\label{Ndef}
 M=D\int_{T_1-h_1D}^{T_1+h_1D}v(T)\dd T
\end{equation}
with a sufficiently large constant $h_1\ge3$, and let $d,k$ belong to the time $T_1$ itself. Then for $|t|\le hD$ and $|u|\le hD$ with the number $h$ of Lemma~\ref{box}
\begin{equation}\label{twosided}
 |g_\pm(t,u)|\le\e^{CM},\qquad g_\pm(t,0)\ge\e^{-CM},\qquad|a(T_1+t)-a(T_1)+dt|\le CM .
\end{equation}
The last estimate follows from \eqref{aprime} and \eqref{rates}. For $u=0$ we compare $g_\pm(t,0)$ with the half mass at the balance point of the time $T_1+t$. By \eqref{rates} the derivative of its logarithm differs from $\frac12(k^2-d^2)$ by $O(v)+O(\int v)$, and so $\log g_\pm(t,0)=O(M)$ for $|t|\le h_1D$. This also gives the first estimate. Indeed, let $V=\pm kD_\pm+\frac12D_\pm^2$. By the bound for $g_\pm(t,0)$ at the endpoints, $\E_\pm\e^{h_1DV}+\E_\pm\e^{-h_1DV}$ is at most $2\e^{CM}$, and for $|u|,|t|\le hD$ we have $|uD_\pm+tV|\le h_1D|V|$ if $h_1$ is large. Therefore
\[
 |g_\pm-1-\E_\pm(uD_\pm+tV)|\le\E_\pm\big(\e^{h_1DV}+\e^{-h_1DV}-2\big)\le2\big(\e^{CM}-1\big),
\]
where we have used $|\e^x-1-x|\le\e^{|x|}+\e^{-|x|}-2$, and the linear term is $\frac12tv_\pm(T_1)=O(M)$ by \eqref{unit}. Hence Lemma~\ref{box} applies, where we replace $M$ by an arbitrarily small positive number if $M=0$, and gives a large constant $h_2$ such that for large $R$, $D=h_2R$ and late $T_1$,
\begin{equation}\label{longstep}
 \sup_{T_1-D\le T\le T_1}|\gamma(T)-\gamma(T_1)|\le CM\log R\qquad\text{if }\gamma\le2R\text{ on }[T_1-3D,T_1]\text{ and }M\log R\le cR .
\end{equation}

\subsection{Only later times}
At the beginning of a passage we cannot use \eqref{twosided}. The integral in \eqref{Ndef} contains times before the passage, and it would be counted again in many other passages. We need a bound that contains only later times, with a weight that vanishes at the beginning.

\begin{lemma}\label{entropy}\lean{entropy}
Let $\pi_t$ be the weighted probability measure of one of the half laws at the balance point of the time $T_1+t$. If $|a'|\le A_0$ on $[T_1,T_1+l]$, then the relative entropy of $\pi_l$ with respect to $\pi_0$ satisfies
\[
 \int\log\frac{\dd\pi_l}{\dd\pi_0}\dd\pi_l\le(K+A_0)^2\int_0^lt\,v_\pm(T_1+t)\dd t .
\]
\end{lemma}

\begin{proof}
Let $\Phi_t(x)=\frac12tx^2+(a(T_1+t)-a(T_1))x$. Then $\dd\pi_t/\dd\pi_0=\e^{\Phi_t}/\int\e^{\Phi_t}\dd\pi_0$, and the relative entropy of $\pi_t$ with respect to $\pi_0$ is
$\int\Phi_t\dd\pi_t-\log\int\e^{\Phi_t}\dd\pi_0$. Its derivative in $t$ is the covariance of $\Phi_t$ and $\partial_t\Phi_t$ under $\pi_t$. On the support, the functions $\Phi_t$ and $\partial_t\Phi_t$ have the Lipschitz constants $(K+A_0)t$ and $K+A_0$. So the covariance is at most
$(K+A_0)^2t\,v_\pm(T_1+t)$.
\end{proof}

We now bound $g_\pm$ in terms of later times. Fix $J\ge1$. Let $A$ be a large constant, let $l=\Theta R$ with a constant $\Theta$ that is large compared with $A$ and $J$, let $d,k$ belong to the time $T_1+l$, and put
\begin{equation}\label{Mlater}
 M=C_1\Big(1+\int_0^{\Theta R}t\,v(T_1+t)\dd t\Big).
\end{equation}
Then there are $c,\varkappa>0$ such that for $0\le t\le JR$ and with a suitable $C_1$
\begin{align}
 |g_\pm(t,u)|&\le\e^M&&(-ct\le\pm\re u\le AR),\label{later1}\\
 g_\pm(t,x)&\ge\e^{-M}&&(x\in\R),\label{later2}\\
 |\e^{\pm2ku}g_\pm(t,u)|&\le\e^{M+\varkappa\re(\pm u)}&&(\pm\re u\le0).\label{later3}
\end{align}
We prove this for the sign $+$. If $D_+\le0$, then the real part of the exponent in \eqref{factors} is not positive for $\re u\ge-ct$. If $D_+>0$, it is at most $\Phi_l(X)-\Phi_l(m_+)$ for $\re u\le AR$, because $\Theta$ is large and $a'$ is small. Hence
$|g_+|\le1+\e^{-\Phi_l(m_+)}\int\e^{\Phi_l}\dd\pi_0$. The relative entropy of $\pi_l$ with respect to $\pi_0$ is not negative, so by the formula in the proof of Lemma~\ref{entropy} $\log\int\e^{\Phi_l}\dd\pi_0\le\int\Phi_l\dd\pi_l$, and
$\int\Phi_l\dd\pi_l-\Phi_l(m_+)=\frac12lv_+(T_1+l)$, which is at most $CM$ by \eqref{unit}. This is \eqref{later1}. For \eqref{later2} we use Jensen's inequality for the measure $\pi_l$, whose mean value is $m_+$: the logarithm of $g_+(t,x)$ is at least the mean value of the exponent
under $\pi_l$, which is $\geq0$, minus the relative entropy, and Lemma~\ref{entropy} bounds the relative entropy by $CM$. For \eqref{later3} we write $2ku+uD_+=u(X+k-d)$. On the support of the positive half $X+k-d\ge\varkappa$, and the rest of the exponent is the one in \eqref{later1} for $u=0$.

There is also a relation between different times. If $\xi$ is a standard Gaussian variable, then for $s\ge0$
\begin{equation}\label{backward}
 g_\pm(0,u)=\E\,g_\pm\big(s,\,u\mp ks+\ii\sqrt s\,\xi\big).
\end{equation}
This follows from $\E\,\e^{\ii\sqrt s\xi D}=\e^{-sD^2/2}$. So a lower bound at the time $0$ gives a lower bound at the time $s$ at some point nearby.

\subsection{Good heights}
At the beginning of the passage, at small times $t$, we need lower bounds for $|g_\pm|$ at a distance of about $t$ from the imaginary axis. By \eqref{later2} we only have them on the real axis, and by \eqref{later1} the upper bound holds only up to the distance $ct$ beyond the imaginary axis, so for small $t$ a chain of discs from the real axis would be too long. The next lemma gives lower bounds at the time zero, for most heights and for all scales at once, and \eqref{backward} carries them to later times.

\begin{lemma}\label{heights}\lean{heights}
Let $g$ be holomorphic in the strip $0<\re z<A_1$ with $|g|\le\e^M$ there, and let $|g(A_1/2)|\ge\e^{-M}$, where $M\ge1$. Let $B_0\ge1$, $B_0R\le A_1/20$ and $L\ge168B_0^2$. Then the set of all $y\in[-A_1/20,A_1/20]$ for which there is $r\in(0,R]$ with
\[
 |g|<\e^{-L}\quad\text{on the disc of radius }\tfrac r4\text{ about }B_0r+\ii y
\]
has a measure of at most $5040A_1B_0M/L$.
\end{lemma}

\begin{proof}
By a covering argument there are finitely many such points $y_i$ with scales $r_i$ such that the corresponding discs are separated and the sum of the $r_i$ is at least a fixed fraction of the measure. Let $p_i=B_0r_i+\ii y_i$ be the centers. The function
\[
 \mathcal B(z)=\prod_i\frac{z+\overline{p_i}}{z-p_i}
\]
has modulus one on the imaginary axis and modulus at least one in the right half plane. We choose an integer $\theta$ of the order $L/B_0^2$ and apply the maximum principle to $g\,\mathcal B^{\theta}$ on the strip without the discs. On the boundary of a disc the factor with the pole $p_i$ is at most $8B_0+1$, and the other factors are controlled because the discs are separated, so the small size of $g$ compensates for $\mathcal B^\theta$. On the line $\re z=A_1$ the product $\mathcal B^\theta$ is at most $\exp(C\theta\sum r_iB_0/A_1)$. At the point $A_1/2$ it is at least $\exp(c\theta\sum r_iB_0/A_1)$, with a larger constant in the exponent. Since $|g(A_1/2)|\ge\e^{-M}$ and $|g|\le\e^M$, this gives $\theta B_0\sum r_i\le CMA_1$.
\end{proof}

\subsection{Short passages}
The next proposition shows that a passage lasts at least $JR$ if the integral in \eqref{Mlater} is small.

\begin{prop}\label{start}\lean{start}
For every $J>0$ there are $\Theta\geq 0$, $\epsilon>0$ and $R_0$ with the following property. Let $R\ge R_0$, $T_1\ge R_0$ and $0\le s\le JR$, and suppose that
\begin{equation}\label{light}
 \Big(\frac1R+\frac1R\int_0^{\Theta R}t\,v(T_1+t)\dd t\Big)\log R\,\log\log R<\epsilon .
\end{equation}
If $\gamma(T_1)\le R$ and $\gamma\le2R$ on $[T_1,T_1+s]$, then $\gamma(T_1+s)\le\frac95R$.
\end{prop}

\begin{proof}
We use the coordinates \eqref{splitF} with $d,k$ at the time $T_1+\Theta R$, and we write $Z(t)=z(T_1+t)-a(T_1)+dt$. Since $a'$ and $d$ are small, $Z(t)$ and $z-a$ differ by a small multiple of $R$. Let $M$ be the number \eqref{Mlater}. By \eqref{light}, $M\log R\log\log R\le C\epsilon R$.

\emph{The real part.} Let $\re Z\ge\frac R2$. In this region we multiply by $\e^{-ku}$ and use the function $g_++\e^{-2ku}g_-$, which has the drift $k$. By \eqref{later1} and \eqref{later3} its modulus is at most $2\e^{M}$, and at real points it is at least $\e^{-M}$ by \eqref{later2}. A finite chain of discs carries this lower bound from the real axis to all points of this region with $|\im u|\le3R$. Hence the function has the size $CM$ at the scale $cR$ near these points. By the remark after Lemma~\ref{exit}, $Z$ follows the drift, which goes to the left, so $\re Z$ cannot exceed $\frac{17}{10}R$. The same argument applies when $\re Z\leq-\frac R2$.

\emph{The imaginary part at small times.} We show that $|\im Z|$ grows by at most a small multiple of $R$ up to a time $c_0R$, with a small constant $c_0$. By symmetry, it is enough to bound upward growth. Up to the time $c_1R/\log R$ this follows from Lemma~\ref{motion}\ref{mo1}. We apply it to $\e^{k^2t/2}(\e^{ku}g_++\e^{-ku}g_-)$, which has the drift zero, with $N=CR$, $b=C$ and $\alpha=c_2/\log R$. The second term of $\mathcal D$ is a small multiple of $R$ if $c_2$ is small, and then the first one is a small multiple of $R$ if $c_1$ is small compared with $c_2$.

After the time $c_1R/\log R$, the time $t$ is large compared with $M$. We estimate the measure of the set of all heights that $Z$ reaches for the first time between $c_1R/\log R$ and $c_0R$. At most heights the local bounds of Section~\ref{sec:motion} limit the speed at which $Z$ climbs, and after a change of the time variable this gives a bound for the measure.
Let $t\in[c_1R/\log R,c_0R]$ be a time at which $Z$ reaches a height $y=\im Z(t)$ for the first time, and suppose that $y$ is not in the exceptional sets of Lemma~\ref{heights} for the functions $g_+(0,u)$ and $g_-(0,-u)$. We apply this lemma with $2R$ in place of $R$ and with $B_0=2K+3$, $A_1=AR$, $A\ge40B_0$ and $L=C_2M$. Here $C_2$ is a large constant, so that these exceptional sets have measure at most a small multiple of $R$. Let $r=t+|\re Z(t)|$. This is at most $2R$, by the bound for the real part. We claim that near $Z(t)$, at the scale $\epsilon_1r$
and for the times in $[(1-\epsilon_1)t,t]$ with a small constant $\epsilon_1\le\frac12$, either both factors have the size $CM$, or one of the functions $g_++\e^{-2ku}g_-$ and $\e^{2ku}g_++g_-$ has the size $CM$.

To prove the claim, take a point near $B_0r+\ii y$ at which $|g_+(0,\cdot)|\ge\e^{-L}$. By \eqref{backward} and \eqref{later1}, for every $s\le t$ there is a point at distance at most a constant multiple of $r$ from $Z(t)$, with real part at least $r$, at which $|g_+(s,\cdot)|\ge\e^{-CM}$. For this we use that the part of the expectation in \eqref{backward} with
$\sqrt s|\xi|>r$ is at most $2\e^{M-r/2}$, and that $M$ is small compared with $r\ge c_1R/\log R$. For $g_-$ there is such a point on the left side. If $|\re Z(t)|$ is small compared with $t$, then $Z(t)$ lies in the regions of \eqref{later1} for both signs, at distance of order $r$ from the boundary. A finite chain of discs carries the lower bounds to $Z(t)$, and both
factors have the size $CM$. If $\re Z(t)$ is positive and comparable to $r$, then we argue in the same way for $g_++\e^{-2ku}g_-$, since the second term is exponentially small in $r$ by \eqref{later3}. If it is negative, we use $\e^{2ku}g_++g_-$.

By the claim the functions are represented near $Z(t)$ with $N=CM$ and $b=C$, and this remains true on smaller discs. We use discs of radius $\epsilon_1t$, which is at most $\epsilon_1r$ and large compared with $M$. Let $l=\frac12\epsilon_1t$. If $|Z-Z(t)|\le l$ on $[(1-\epsilon_1)t,t]$, we put $t'=(1-\epsilon_1)t$. Otherwise let $t'$ be the last time before $t$ with $|Z(t')-Z(t)|=l$. Then the proof of \eqref{exittime}, or the corresponding
argument for one factor, bounds $l$ from above by a multiple of $t-t'$. In both cases
\begin{equation}\label{hit}
 \im Z(t')\ge y-l,\qquad l\le C\Big(1+\frac{M\log R}t\Big)(t-t').
\end{equation}
We change the time variable to $\Omega(t)=t+M\log R\,\log t$ for $t\ge t_*=c_1R/(2\log R)$, and we put $\Omega(t)=\Omega(t_*)$ for $t<t_*$. The derivative is decreasing on $[t_*,\infty)$ and $t'\ge t_*$, so \eqref{hit} gives $l\le C(\Omega(t)-\Omega(t'))$. Let $w(y)$ be the value of $\Omega$ at the first time with $\im Z\ge y$. This is a nondecreasing function of $y$, and $w(y)-w(y-l)\ge l/C$ for all heights $y$ that are reached after the time $c_1R/\log R$ and are not exceptional. By a covering argument the measure of the set
of these heights is at most a constant times the total growth of $w$, which is at most
\[
 \Omega(c_0R)-\Omega(t_*)\le c_0R+M\log R\,\big(\log\log R+C\big).
\]
If $c_0$ and $\epsilon$ are small, this is a small multiple of $R$. Together with the exceptional heights, the path covers only a small multiple of $R$ in height.

\emph{The imaginary part at later times.} For $c_0R\le t\le JR$ we use a scale that is a small multiple of $R$. If $|\re Z|$ is small compared with $t$, then both factors have the size $CM$ near $Z$ by \eqref{later1}, \eqref{later2} and a chain of discs, and Lemma~\ref{exit}\ref{ex2} and~\ref{ex3} show that $Z$ stays in the disc for a time of at least $cR$ and that $\im Z$ changes by at most
$\eta R$, with $\eta$ as small as we like. Otherwise we use one function as before. A bounded number of such steps covers the remaining time, so $|\im Z|$ changes by at most a small multiple of $R$. Combining the bounds on $\re Z$ and $\im Z$ gives $\gamma(T_1+s)\le\frac95R$.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{index}]
Suppose that $\gamma$ is not bounded, and for large $i$ let $T_i$ be the first time with $\gamma(T_i)=2^i$. Let $R=2^i$. We choose $h_2$ as in \eqref{longstep}, then $J$ large compared with $h_1h_2$, and then $\Theta$ and $\epsilon$ as in
Proposition~\ref{start}. Let $D=h_2R$ and
\[
 e_i=\frac1R+\frac1R\int_0^{\Theta R}t\,v(T_i+t)\dd t+\mathbf 1_{\{T_{i+1}-T_i\ge JR\}}\int_{T_i}^{T_{i+1}+h_1D}v(T)\dd T .
\]
We claim that $\sum_ie_i<\infty$. For the first term this is clear. For the second one, let $T$ be fixed. The numbers $(T-T_i)/2^i$ with $T_i\le T\le T_i+\Theta2^i$ are at most $\Theta$ and decrease at least by the factor $2$ from one $i$ to the next. So their sum is at most $2\Theta$, and the sum of the second terms is at most $2\Theta\int v$. For the last
term, the intervals $[T_i,T_{i+1}]$ are disjoint. The intervals $[T_{i+1},T_{i+1}+h_1D]$ that belong to long passages are disjoint as well, because $D=h_22^i$, and a long passage with a larger number $j>i$ has the length $T_{j+1}-T_j\ge J2^j>h_1h_22^i$. So this sum is at most $2\int v$.

Since $\sum1/(i\log i)$ diverges and $\sum_ie_i<\infty$, for every $\epsilon'>0$ there are infinitely many $i$ with $e_i\log R\log\log R<\epsilon'$, where $R=2^i$. Fix a small $\epsilon'>0$ and take such a large $i$. If $T_{i+1}-T_i\le JR$, then Proposition~\ref{start} with $s=T_{i+1}-T_i$ gives $\gamma(T_{i+1})\le\frac95R$, but $\gamma(T_{i+1})=2R$. So the passage is long. By
Proposition~\ref{start}, $\gamma(T_i+JR)\le\frac95R$. We divide the time from $T_i+JR$ to $T_{i+1}$ into intervals of length $D$, where the last two may overlap, and apply \eqref{longstep} to each of them. The intervals in \eqref{Ndef} for the different steps overlap a bounded number of times and are contained in $[T_i,T_{i+1}+h_1D]$. So the sum of the numbers $M$ is at most $CRe_i$, and
$\gamma$ changes by at most
\[
 CRe_i\log R\le\frac{C\epsilon'}{\log\log R}\,R<\frac R{10} .
\]
This contradicts $\gamma(T_{i+1})=2R$. So $\gamma$ is bounded, and the theorem follows, as we explained after its statement.
\end{proof}

%% file: figures/08_passages.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[black!5,rounded corners=2pt] (-1.05,-2.75) rectangle (8.05,4.05);
 \fill[black!5,rounded corners=2pt] (8.75,-2.75) rectangle (13.65,4.05);
 \node[figlabel,anchor=base] at (3.5,4.3) {the passages of a zero that escapes};
 \node[figlabel,anchor=base] at (11.2,4.3) {a passage with small $e_i$};
 \fill[ink!10] (2.500,-1.62) rectangle (5.750,3.55);
 \draw[black!35,line width=.5pt,densely dashed] (0,0.000)--(7.45,0.000); \node[figlabel,anchor=east,inner sep=3pt] at (0,0.000) {$2^{i-1}$};
 \draw[black!35,line width=.5pt,densely dashed] (0,1.050)--(7.45,1.050); \node[figlabel,anchor=east,inner sep=3pt] at (0,1.050) {$2^{i}$};
 \draw[black!35,line width=.5pt,densely dashed] (0,2.100)--(7.45,2.100); \node[figlabel,anchor=east,inner sep=3pt] at (0,2.100) {$2^{i+1}$};
 \draw[black!35,line width=.5pt,densely dashed] (0,3.150)--(7.45,3.150); \node[figlabel,anchor=east,inner sep=3pt] at (0,3.150) {$2^{i+2}$};
 \draw[black!35,line width=.5pt] (1.200,-1.62)--(1.200,0.000); \node[figlabel,anchor=north,inner sep=3pt] at (1.200,-1.62) {$T_{i-1}$}; \fill[ink] (1.200,0.000) circle (1.9pt);
 \draw[black!35,line width=.5pt] (2.500,-1.62)--(2.500,1.050); \node[figlabel,anchor=north,inner sep=3pt] at (2.500,-1.62) {$T_i$}; \fill[ink] (2.500,1.050) circle (1.9pt);
 \draw[black!35,line width=.5pt] (5.750,-1.62)--(5.750,2.100); \node[figlabel,anchor=north,inner sep=3pt] at (5.750,-1.62) {$T_{i+1}$}; \fill[ink] (5.750,2.100) circle (1.9pt);
 \draw[black!35,line width=.5pt] (7.000,-1.62)--(7.000,3.150); \node[figlabel,anchor=north,inner sep=3pt] at (7.000,-1.62) {$T_{i+2}$}; \fill[ink] (7.000,3.150) circle (1.9pt);
 \draw[axis] (0,-.42)--(0,3.8) node[right,figlabel,black,inner sep=3pt,yshift=-2pt]{$\gamma$};
 \draw[ink,line width=1.4pt] plot coordinates {(0.000,-0.367) (0.048,-0.339) (0.097,-0.307) (0.145,-0.273) (0.193,-0.238) (0.242,-0.206) (0.290,-0.176) (0.338,-0.152) (0.387,-0.135) (0.435,-0.127) (0.483,-0.128) (0.532,-0.138) (0.580,-0.152) (0.628,-0.169) (0.677,-0.186) (0.725,-0.200) (0.773,-0.209) (0.822,-0.209) (0.870,-0.200) (0.918,-0.183) (0.967,-0.160) (1.015,-0.131) (1.063,-0.099) (1.112,-0.064) (1.160,-0.029) (1.208,0.006) (1.257,0.054) (1.305,0.116) (1.353,0.184) (1.402,0.251) (1.450,0.309) (1.498,0.350) (1.547,0.367) (1.595,0.363) (1.643,0.351) (1.692,0.336) (1.740,0.323) (1.788,0.315) (1.837,0.325) (1.885,0.365) (1.933,0.427) (1.982,0.502) (2.030,0.584) (2.078,0.662) (2.127,0.730) (2.175,0.781) (2.223,0.827) (2.272,0.871) (2.320,0.912) (2.368,0.952) (2.417,0.989) (2.465,1.025) (2.513,1.060) (2.562,1.097) (2.610,1.135) (2.658,1.173) (2.707,1.207) (2.755,1.235) (2.803,1.254) (2.852,1.260) (2.900,1.256) (2.948,1.245) (2.997,1.229) (3.045,1.210) (3.093,1.189) (3.142,1.170) (3.190,1.153) (3.238,1.140) (3.287,1.134) (3.335,1.140) (3.383,1.166) (3.432,1.208) (3.480,1.260) (3.528,1.316) (3.577,1.373) (3.625,1.424) (3.673,1.463) (3.722,1.487) (3.770,1.490) (3.818,1.483) (3.867,1.470) (3.915,1.453) (3.963,1.433) (4.012,1.413) (4.060,1.394) (4.108,1.379) (4.157,1.368) (4.205,1.365) (4.253,1.376) (4.302,1.401) (4.350,1.438) (4.398,1.482) (4.447,1.530) (4.495,1.578) (4.543,1.623) (4.592,1.661) (4.640,1.688) (4.688,1.700) (4.737,1.700) (4.785,1.695) (4.833,1.688) (4.882,1.679) (4.930,1.669) (4.978,1.658) (5.027,1.648) (5.075,1.639) (5.123,1.632) (5.172,1.628) (5.220,1.629) (5.268,1.641) (5.317,1.665) (5.365,1.699) (5.413,1.741) (5.462,1.789) (5.510,1.841) (5.558,1.896) (5.607,1.951) (5.655,2.005) (5.703,2.056) (5.752,2.101) (5.800,2.150) (5.848,2.205) (5.897,2.263) (5.945,2.318) (5.993,2.365) (6.042,2.399) (6.090,2.414) (6.138,2.410) (6.187,2.392) (6.235,2.368) (6.283,2.346) (6.332,2.332) (6.380,2.337) (6.428,2.372) (6.477,2.429) (6.525,2.502) (6.573,2.583) (6.622,2.666) (6.670,2.742) (6.718,2.806) (6.767,2.870) (6.815,2.936) (6.863,3.000) (6.912,3.060) (6.960,3.113) (7.008,3.157) (7.057,3.192) (7.105,3.223) (7.153,3.251) (7.202,3.279) (7.250,3.308)};
 \begin{scope}[shift={(0,-1.62)}]
  \fill[rust!28] plot coordinates {(0,0) (0.000,0.399) (0.048,0.470) (0.097,0.545) (0.145,0.623) (0.193,0.701) (0.242,0.776) (0.290,0.845) (0.338,0.904) (0.387,0.950) (0.435,0.982) (0.483,0.996) (0.532,0.993) (0.580,0.973) (0.628,0.936) (0.677,0.885) (0.725,0.822) (0.773,0.751) (0.822,0.675) (0.870,0.597) (0.918,0.520) (0.967,0.449) (1.015,0.384) (1.063,0.329) (1.112,0.285) (1.160,0.254) (1.208,0.238) (1.257,0.237) (1.305,0.252) (1.353,0.283) (1.402,0.330) (1.450,0.389) (1.498,0.459) (1.547,0.535) (1.595,0.611) (1.643,0.680) (1.692,0.736) (1.740,0.775) (1.788,0.792) (1.837,0.785) (1.885,0.755) (1.933,0.705) (1.982,0.638) (2.030,0.562) (2.078,0.480) (2.127,0.400) (2.175,0.326) (2.223,0.260) (2.272,0.204) (2.320,0.160) (2.368,0.126) (2.417,0.101) (2.465,0.083) (2.513,0.072) (2.562,0.065) (2.610,0.062) (2.658,0.061) (2.707,0.062) (2.755,0.064) (2.803,0.067) (2.852,0.070) (2.900,0.074) (2.948,0.079) (2.997,0.083) (3.045,0.088) (3.093,0.094) (3.142,0.099) (3.190,0.105) (3.238,0.111) (3.287,0.116) (3.335,0.122) (3.383,0.128) (3.432,0.133) (3.480,0.139) (3.528,0.143) (3.577,0.148) (3.625,0.152) (3.673,0.155) (3.722,0.158) (3.770,0.160) (3.818,0.162) (3.867,0.162) (3.915,0.162) (3.963,0.162) (4.012,0.160) (4.060,0.158) (4.108,0.155) (4.157,0.151) (4.205,0.147) (4.253,0.143) (4.302,0.138) (4.350,0.132) (4.398,0.126) (4.447,0.120) (4.495,0.114) (4.543,0.108) (4.592,0.102) (4.640,0.096) (4.688,0.090) (4.737,0.084) (4.785,0.079) (4.833,0.074) (4.882,0.069) (4.930,0.064) (4.978,0.060) (5.027,0.056) (5.075,0.052) (5.123,0.049) (5.172,0.046) (5.220,0.043) (5.268,0.041) (5.317,0.039) (5.365,0.037) (5.413,0.035) (5.462,0.034) (5.510,0.033) (5.558,0.033) (5.607,0.033) (5.655,0.033) (5.703,0.035) (5.752,0.038) (5.800,0.043) (5.848,0.050) (5.897,0.060) (5.945,0.072) (5.993,0.086) (6.042,0.103) (6.090,0.121) (6.138,0.139) (6.187,0.156) (6.235,0.170) (6.283,0.180) (6.332,0.184) (6.380,0.184) (6.428,0.177) (6.477,0.166) (6.525,0.151) (6.573,0.133) (6.622,0.115) (6.670,0.096) (6.718,0.080) (6.767,0.065) (6.815,0.054) (6.863,0.044) (6.912,0.037) (6.960,0.032) (7.008,0.029) (7.057,0.026) (7.105,0.025) (7.153,0.024) (7.202,0.023) (7.250,0.023) (7.25,0)}--cycle;
  \draw[rust,line width=1.1pt] plot coordinates {(0.000,0.399) (0.048,0.470) (0.097,0.545) (0.145,0.623) (0.193,0.701) (0.242,0.776) (0.290,0.845) (0.338,0.904) (0.387,0.950) (0.435,0.982) (0.483,0.996) (0.532,0.993) (0.580,0.973) (0.628,0.936) (0.677,0.885) (0.725,0.822) (0.773,0.751) (0.822,0.675) (0.870,0.597) (0.918,0.520) (0.967,0.449) (1.015,0.384) (1.063,0.329) (1.112,0.285) (1.160,0.254) (1.208,0.238) (1.257,0.237) (1.305,0.252) (1.353,0.283) (1.402,0.330) (1.450,0.389) (1.498,0.459) (1.547,0.535) (1.595,0.611) (1.643,0.680) (1.692,0.736) (1.740,0.775) (1.788,0.792) (1.837,0.785) (1.885,0.755) (1.933,0.705) (1.982,0.638) (2.030,0.562) (2.078,0.480) (2.127,0.400) (2.175,0.326) (2.223,0.260) (2.272,0.204) (2.320,0.160) (2.368,0.126) (2.417,0.101) (2.465,0.083) (2.513,0.072) (2.562,0.065) (2.610,0.062) (2.658,0.061) (2.707,0.062) (2.755,0.064) (2.803,0.067) (2.852,0.070) (2.900,0.074) (2.948,0.079) (2.997,0.083) (3.045,0.088) (3.093,0.094) (3.142,0.099) (3.190,0.105) (3.238,0.111) (3.287,0.116) (3.335,0.122) (3.383,0.128) (3.432,0.133) (3.480,0.139) (3.528,0.143) (3.577,0.148) (3.625,0.152) (3.673,0.155) (3.722,0.158) (3.770,0.160) (3.818,0.162) (3.867,0.162) (3.915,0.162) (3.963,0.162) (4.012,0.160) (4.060,0.158) (4.108,0.155) (4.157,0.151) (4.205,0.147) (4.253,0.143) (4.302,0.138) (4.350,0.132) (4.398,0.126) (4.447,0.120) (4.495,0.114) (4.543,0.108) (4.592,0.102) (4.640,0.096) (4.688,0.090) (4.737,0.084) (4.785,0.079) (4.833,0.074) (4.882,0.069) (4.930,0.064) (4.978,0.060) (5.027,0.056) (5.075,0.052) (5.123,0.049) (5.172,0.046) (5.220,0.043) (5.268,0.041) (5.317,0.039) (5.365,0.037) (5.413,0.035) (5.462,0.034) (5.510,0.033) (5.558,0.033) (5.607,0.033) (5.655,0.033) (5.703,0.035) (5.752,0.038) (5.800,0.043) (5.848,0.050) (5.897,0.060) (5.945,0.072) (5.993,0.086) (6.042,0.103) (6.090,0.121) (6.138,0.139) (6.187,0.156) (6.235,0.170) (6.283,0.180) (6.332,0.184) (6.380,0.184) (6.428,0.177) (6.477,0.166) (6.525,0.151) (6.573,0.133) (6.622,0.115) (6.670,0.096) (6.718,0.080) (6.767,0.065) (6.815,0.054) (6.863,0.044) (6.912,0.037) (6.960,0.032) (7.008,0.029) (7.057,0.026) (7.105,0.025) (7.153,0.024) (7.202,0.023) (7.250,0.023)};
  \draw[axis] (0,0)--(7.75,0) node[above,figlabel,black,inner sep=2pt,xshift=-2pt]{$T$};
  \node[figlabel] at (.52,.42) {$v$};
 \end{scope}
 \node[figlabel] at (3.5,-2.42) {$\sum e_i<\infty$, so $e_i\log R\,\log\log R$ is small for some large $i$};
 \begin{scope}[shift={(9.75,-1.62)}]
  \fill[ink!14] (0,0)--(0,4.120)--(1.15,4.120)--(1.15,4.120)--(3.1,4.510)--(3.1,0)--cycle;
  \draw[black!35,line width=.5pt,densely dashed] (0,1.000)--(3.45,1.000); \node[figlabel,anchor=east,inner sep=3pt] at (0,1.000) {$R$};
  \draw[black!35,line width=.5pt,densely dashed] (0,4.120)--(3.45,4.120); \node[figlabel,anchor=east,inner sep=3pt] at (0,4.070) {$\frac95R$};
  \draw[black!35,line width=.5pt,densely dashed] (0,4.900)--(3.45,4.900); \node[figlabel,anchor=east,inner sep=3pt] at (0,4.940) {$2R$};
  \draw[rust,line width=1.1pt,densely dashed] (0,4.120)--(1.15,4.120)--(3.1,4.510);
  \draw[ink,line width=1.4pt] plot coordinates {(0.000,1.000) (0.039,1.123) (0.077,1.264) (0.116,1.408) (0.155,1.538) (0.194,1.639) (0.233,1.695) (0.271,1.696) (0.310,1.657) (0.349,1.594) (0.388,1.523) (0.426,1.455) (0.465,1.407) (0.504,1.391) (0.542,1.458) (0.581,1.615) (0.620,1.829) (0.659,2.069) (0.698,2.300) (0.736,2.493) (0.775,2.613) (0.814,2.634) (0.853,2.594) (0.891,2.530) (0.930,2.470) (0.969,2.443) (1.008,2.497) (1.046,2.629) (1.085,2.786) (1.124,2.911) (1.163,2.956) (1.201,2.974) (1.240,2.991) (1.279,3.005) (1.318,3.018) (1.356,3.029) (1.395,3.038) (1.434,3.045) (1.472,3.051) (1.511,3.055) (1.550,3.058) (1.589,3.059) (1.628,3.058) (1.666,3.055) (1.705,3.049) (1.744,3.041) (1.782,3.032) (1.821,3.022) (1.860,3.012) (1.899,3.001) (1.938,2.992) (1.976,2.983) (2.015,2.976) (2.054,2.972) (2.093,2.970) (2.131,2.971) (2.170,2.976) (2.209,2.984) (2.248,2.994) (2.286,3.006) (2.325,3.019) (2.364,3.033) (2.403,3.046) (2.441,3.059) (2.480,3.070) (2.519,3.078) (2.558,3.084) (2.596,3.086) (2.635,3.086) (2.674,3.084) (2.712,3.081) (2.751,3.077) (2.790,3.073) (2.829,3.068) (2.868,3.062) (2.906,3.056) (2.945,3.050) (2.984,3.044) (3.022,3.038) (3.061,3.033) (3.100,3.028)};
  \fill[ink] (0,1.000) circle (1.9pt);
  \draw[black!35,line width=.5pt] (1.15,0)--(1.15,4.120);
  \draw[axis] (0,0)--(3.65,0) node[above,figlabel,black,inner sep=2pt,xshift=-2pt]{$T$}; \draw[axis] (0,0)--(0,5.42) node[right,figlabel,black,inner sep=3pt,yshift=-2pt]{$\gamma$};
  \node[figlabel,anchor=north,inner sep=3pt] at (0,0) {$T_i$}; \node[figlabel,anchor=north,inner sep=3pt] at (1.25,0) {$T_i+JR$};
 \end{scope}
 \node[figlabel] at (11.2,-2.42) {$\gamma$ does not reach $2R=2^{i+1}$};
\end{tikzpicture}

%% file: sections/08_common.tex
\section{Two laws with common zeros}\label{sec:common}

Sections~\ref{sec:common}--\ref{sec:open} prove Theorem~\ref{coincide}. Throughout, $\mu$
and $\nu$ are laws with the ends $\pm K$ and with infinitely many common indices. Quantities that belong to one of them carry its name as
an index, and
\[
 v_*=v_\mu+v_\nu .
\]
For a common index $n$ we write $z_n$ and $y_n$ for the zeros of $F_\mu$ and $F_\nu$ in
Definition~\ref{commondef}, and $r_n=z_n-y_n$. All statements are about large real $T$, and
$C,c>0$ are constants that depend on the two laws and on the indices, but not on $T$. We assume that $\mu\ne\nu$ and look for a contradiction. In this section we show that the parameters of $\mu$ and $\nu$ are close, introduce the transform $G$ of the difference of their distribution functions, and locate a zero of $G$ near each matched pair of zeros.

\subsection{The parameters are close}

We first use the agreement of the weights at two common indices to show that the parameters of $\mu$ and $\nu$ are close at large times.

\begin{prop}\label{params}\lean{params}
Let $j$ and $l$ be common indices with $q_j^2\ne q_l^2$. Then for large $T$
\begin{equation}\label{paramsclose}
 |k_\mu-k_\nu|+|\delta_\mu-\delta_\nu|+|\log B_\mu-\log B_\nu|\le C v_* .
\end{equation}
Moreover there is a continuous function $u\ge0$ such that $|a_\mu-a_\nu|\le Tu(T)$,
$Tu(T)\to0$ and $\int^\infty u\dd T<\infty$.
\end{prop}

\begin{proof}
Denote differences between $\mu$ and $\nu$ by $\Delta$. By \eqref{weightformeq} the weight at a
zero with index $n$ is $\ii(-1)^n\exp(E_n)(1+O(v))$, where
\[
 E_n=\log B+\ii\,\frac{q_n\delta}k-\frac{q_n^2}{2Tk^2} .
\]
Since the weights at a common index agree, $\exp(\Delta E_n)=1+O(v_*)$. The imaginary part of
$\Delta E_n$ tends to zero, because $\delta\to0$, and so $\Delta E_n=O(v_*)$ without a multiple
of $2\pi\ii$. We take imaginary parts at $n=j$ and real parts at $n=j,l$. As $q_j^2\ne q_l^2$,
this gives
\begin{equation}\label{firstclose}
 \Delta(\delta/k)=O(v_*),\qquad \Delta\log B=O(v_*).
\end{equation}

The two real parts also give $\Delta k=O(Tv_*)$, which is not sufficient because of the factor $T$. For a better bound we compare $\Delta\log B$ at the times $T$ and $T+1$. Put $\theta=\delta/k\to0$.
By \eqref{rates},
\[
 (\Delta\log B)'=\tfrac12\Delta\big(k^2(1-\theta^2)\big)+O(v_*)
 =\varrho\,\Delta k+O(v_*),\qquad \varrho=\tfrac12(k_\mu+k_\nu)(1-\theta_\mu^2)\to K .
\]
On $[T,T+1]$ we have $v_*(t)\le Cv_*(T)$ by \eqref{unit} and $(\Delta k)'=O(v_*)$ by \eqref{rates}.
Integration over this interval therefore gives
\[
 O(v_*(T))=\Delta\log B(T+1)-\Delta\log B(T)=\Delta k(T)\int_T^{T+1}\varrho\dd t+O(v_*(T)),
\]
so $\Delta k=O(v_*)$. With \eqref{firstclose} we also get $\Delta\delta=O(v_*)$.

By \eqref{rates}, $(a/T)'=-\delta/T+O(v/T)$, and hence $(\Delta a/T)'=O(v_*/T)$. Since $a/T\to0$, we have
\[
 \frac{|\Delta a|}T\le u(T):=C\int_T^\infty\frac{v_*(t)}t\dd t .
\]
Now $Tu(T)\le C\int_T^\infty v_*\to0$, and $\int_{T_0}^\infty u\le C\int_{T_0}^\infty v_*<\infty$ by
Fubini's theorem.
\end{proof}

There are at least three common indices, and at most two integers have the same value of
$q_n^2$, so the proposition applies. From now on $u$ is the function in Proposition~\ref{params}, and we put
\begin{equation}\label{gdef}
 g=v_*+u .
\end{equation}
Then $g\to0$ and $\int^\infty g<\infty$. By \eqref{zeroform} and
Proposition~\ref{params}, every common index satisfies
\begin{equation}\label{rsize}
 r_n=(a_\mu-a_\nu)+O(v_*),\qquad |r_n|\le C(Tu+v_*)\to0 .
\end{equation}
Let $S=S_\mu$. The bounds for $\log B$, $k$ and $a$ also show that
\begin{equation}\label{masses}
 S_\nu\le CS .
\end{equation}

\subsection{The difference of the two laws}
To work with the critical values directly, we compare the distribution functions instead of the laws. Put
\[
 f(x)=\mu([x,\infty))-\nu([x,\infty)),\qquad
 G(T,z)=\int_\R \e^{Tx^2/2+zx}f(x)\dd x .
\]
The function $f$ is real and bounded, and it vanishes outside of $[-K,K]$. So $G$ is entire,
$G_T=\frac12G_{zz}$ and $G(T,\overline z)=\overline{G(T,z)}$ for real $T$.

\begin{lemma}\label{tails}\lean{tails}
For real $T>0$ and $z\in\C$,
\begin{align}
 F_\mu(T,z)-F_\nu(T,z)&=T\,G_z(T,z)+z\,G(T,z),\label{difftransform}\\
 H_\mu(T,z)-H_\nu(T,z)&=\sqrt T\,\e^{z^2/(2T)}\,G(T,z).\label{diffcrit}
\end{align}
If $\mu\ne\nu$, then for every $T>0$ the zeros of $G(T,\cdot)$ have no accumulation point in $\C$.
\end{lemma}

\begin{proof}
If $\varphi$ is continuously differentiable, then integration by parts gives
$\int\varphi\dd\mu-\int\varphi\dd\nu=\int\varphi'f\dd x$. We take $\varphi(x)=\e^{Tx^2/2+zx}$ for the first
identity, and $\varphi(x)=J(\sqrt Tx+z/\sqrt T)$ for the second, where $J$ is the function in
\eqref{critdef}. In the second case $\varphi'(x)=\sqrt T\exp\big(\tfrac12(\sqrt Tx+z/\sqrt T)^2\big)$.

If the zeros of $G(T,\cdot)$ have an accumulation point, then $G(T,\cdot)=0$, and
\eqref{difftransform} gives $F_\mu(T,\cdot)=F_\nu(T,\cdot)$. On the imaginary axis these are the Fourier
transforms of the measures $\e^{Tx^2/2}\mu$ and $\e^{Tx^2/2}\nu$, so $\mu=\nu$.
\end{proof}

At a common index the critical values and weights of $\mu$ and $\nu$ agree. We use this to find a zero of $G$ near $z_n$ and to control its motion. The next proposition contains all the information that we take from the critical values.

\begin{prop}\label{diffzero}\lean{diffzero}
Let $n$ be a common index. For large $T$ there is a number $w_n(T)$ with
\begin{equation}\label{zeroG}
 G(T,z_n+w_n)=0,\qquad |w_n|\le2|r_n| ,
\end{equation}
such that $w_n$ is continuously differentiable and
\begin{equation}\label{wsize}
 |\im w_n|+|w_n'|\le C g .
\end{equation}
For each large $T$ the function $t\mapsto w_n(T+t)$, $|t|<1$, extends to a holomorphic function
on the complex unit disc whose modulus is at most one.
\end{prop}

\begin{proof}
By \eqref{diffcrit} a zero of $G$ is a point at which $H_\mu$ and $H_\nu$ agree. At their critical points $z_n$ and $y_n$, which are close to each other, the two functions have the same value and the same second derivative. We write the increments of $H_\mu$ and $H_\nu$ as multiples of squares, so that $H_\mu-H_\nu$ is a product of two factors, and one of the factors vanishes near $z_n$.

\emph{Square roots of the critical values.} Let $\rho$ be one of the two laws and $z$ its zero with
index $n$ at the time $T$. By \eqref{critderiv} the function $s\mapsto H_\rho(T,z+s)-H_\rho(T,z)$
vanishes to second order at $s=0$, and its second derivative there is $T^{-1/2}W$, where
$W=W_\rho(T,z)$. We write
\begin{equation}\label{rootform}
 H_\rho(T,z+s)-H_\rho(T,z)=\frac{W}{2\sqrt T}\,\Lambda_\rho(s)^2,\qquad
 \Lambda_\rho(s)=s\Big(2\int_0^1(1-\theta)I_\rho(\theta s)\dd\theta\Big)^{1/2},
\end{equation}
where $I_\rho$ is the second derivative divided by its value at zero,
\[
 I_\rho(s)=W^{-1}\,\partial_s\Big(\e^{(z+s)^2/(2T)}F_\rho(T,z+s)\Big).
\]
By \eqref{frameeq} and \eqref{localzeroeq}, and since $z/T=a/T+O(1/T)$, for $|s|\le1$
\begin{equation}\label{model}
 I_\rho(s)=I^0_\rho(s)+O(v_\rho+1/T),\qquad
 I^0_\rho(s)=\partial_s\Big(\e^{\delta s}\,\frac{\sinh(ks)}k\Big).
\end{equation}
There is $\sigma>0$, depending only on $K$, such that $|I_\rho-1|\le\frac1{16}$ and
$|I_\rho^0-1|\le\frac1{16}$ on $|s|<\sigma$ for large $T$. In this disc the square root in
\eqref{rootform} is the one near $1$, and $\Lambda_\rho(s)-s$ has Lipschitz constant at most $\frac12$ on
$|s|\le\sigma/2$.

\emph{The equation.} At a common index the weights $W$ and the critical values of the two laws
agree. By \eqref{diffcrit} and \eqref{rootform},
\[
 \sqrt T\,\e^{(z_n+s)^2/(2T)}\,G(T,z_n+s)
 =\frac W{2\sqrt T}\big(\Lambda_\mu(s)^2-\Lambda_\nu(s+r_n)^2\big).
\]
So $G(T,z_n+s)=0$ as soon as
\begin{equation}\label{rootequation}
 \Lambda_\mu(s)+\Lambda_\nu(s+r_n)=0 .
\end{equation}
The map $s\mapsto s-\frac12(\Lambda_\mu(s)+\Lambda_\nu(s+r_n))$ is a contraction of a small disc with
constant $\frac12$. Hence \eqref{rootequation} has exactly one small solution $w_n$, and
$|w_n|\le|\Lambda_\nu(r_n)|\le2|r_n|$.

\emph{Complex times.} We now extend $w_n$ to complex times, which also yields the bounds on $\im w_n$ and $w_n'$. Fix a large $T$ and let $|t|<1$ be complex. By \eqref{localzeroeq} the zeros
$z_n(T+t)$ and $y_n(T+t)$ are holomorphic in $t$. All the functions above, with $T+t$ in place of $T$,
are then holomorphic in $t$, and \eqref{model} holds for them with the model $I^0_\rho$ taken at the real
time $T$. The solution $w_n(T+t)$ of \eqref{rootequation} is a uniform limit of iterates of the
contraction, and so it is holomorphic in $t$. It is small, and for real $t$ it is the solution at
the time $T+t$.

By \eqref{localzeroeq}, \eqref{paramsclose} and $\Delta d=\Delta\delta-\Delta a/T$,
\[
 r_n(T+t)=x_0+O(g),\qquad x_0=a_\mu(T)-a_\nu(T)\in\R .
\]
Let $x$ be the small solution of $\Lambda^0_\mu(x)+\Lambda_\nu^0(x+x_0)=0$, where $\Lambda^0_\rho$ is formed
with $I^0_\rho$. It is real by uniqueness, because $I^0_\rho$ is real on the real axis. Since
$\Lambda_\rho-\Lambda^0_\rho=O(|s|(v_\rho+1/T))$ and $|x_0|/T\le u$,
\[
 |w_n(T+t)-x|\le C\big(|x_0|(v_*+1/T)+g\big)\le C'g\qquad(|t|<1).
\]
Since $x$ is real and independent of $t$, setting $t=0$ bounds $\im w_n$, and Cauchy's estimate bounds $w_n'$.
\end{proof}

To compare $G$ with $F_\mu$ in the next section, we also need an upper bound on $|G|$. By \eqref{frameeq} and \eqref{masses} the functions $F_\mu(T,\cdot)$ and
$F_\nu(T,\cdot)$ are at most $CS$ on a disc of fixed radius about $a_\mu$. By
\eqref{difftransform},
\[
 \partial_z\Big(T\,\e^{z^2/(2T)}G(T,z)\Big)=\e^{z^2/(2T)}\big(F_\mu(T,z)-F_\nu(T,z)\big).
\]
We integrate from the zero $z_n+w_n$. Since $a_\mu=o(T)$, the exponential factors at two points of
the disc have a bounded quotient, and we obtain, for every fixed $U$,
\begin{equation}\label{Gsmall}
 |G(T,z)|\le C_U\,\frac{S(T)}T\qquad(|z-a_\mu(T)|\le U).
\end{equation}

%% file: sections/09_modes.tex
\section{One mode on a moving segment}\label{sec:modes}

The function $G$ vanishes at $z_n+w_n$ and at its conjugate, and we study it on the vertical segment between them. Along this segment the heat equation runs backwards, so a single sine mode wins as $T\to\infty$. For $F_\mu$ this is the mode $2n+1$, whereas \eqref{Gsmall} forces $G$ to be won by a lower mode. This makes $G$ exponentially smaller than $F_\mu$ (Figure~\ref{fig:modes}). At the end of the section we use the winning mode of $G$ to exclude the case in which both ends of $\mu$ are isolated.

\begin{figure}[t]
\centering
\input{figures/05_modes}
\caption{One mode wins, for $n=1$ (schematic). Left: the segment between a zero $z_1$ of $F_\mu$ and its conjugate. The function $G$ has a zero $z_1+w_1$ close to $z_1$. Middle: on the segment, rescaled to $[-1,1]$, the function $F_\mu$ is close to a multiple of
the sine with $2n+1=3$ half waves, and $G$ to a multiple of a sine with one or two. Right: the logarithms of the sizes of three modes, without lower-order terms. The mode $j$ grows with the rate $\frac12\big(\frac{j}{2n+1}\big)^2K^2$.}
\label{fig:modes}
\end{figure}

\subsection{The equation on a segment}

We rescale a moving vertical segment to $[-1,1]$ so that we can expand in a fixed sine basis. Since the segment moves, this produces a term of first order in the equation. We multiply by an exponential factor, the \emph{gauge factor}, to cancel most of it.
For $j\ge1$ let
\[
 \varphi_j(x)=\sin\Big(\frac{j\pi(x+1)}2\Big),\qquad\lambda_j=\Big(\frac{j\pi}2\Big)^2 .
\]
These functions are an orthonormal basis of $L^2(-1,1)$, and they vanish at $\pm1$.

\begin{lemma}\label{flow}\lean{flow}
Let $\Phi(T,z)=\int \e^{Tx^2/2+zx}\dd\tau(x)$ with a finite real signed measure $\tau$ of compact
support, and let $A$, $b>0$, $\alpha$, $\beta$ be continuously differentiable real functions of $T$ such that
$\Phi(T,A\pm\ii b)=0$. Put
\[
 V(T,x)=\exp\Big(-\frac{b\alpha x^2}2+\ii b\beta x\Big)\,\Phi(T,A+\ii bx)\qquad(x\in\R).
\]
Then $V(T,\pm1)=0$ and
\begin{equation}\label{flowequation}
 V_T=-\kappa V_{xx}+(p_0+p)V+(\varepsilon_1x-\ii\varepsilon_2)V_x ,
\end{equation}
where
\[
 \kappa=\frac1{2b^2},\qquad p_0=-\frac{\beta^2}2-\frac\alpha{2b},\qquad
 \varepsilon_1=\frac{b'-\alpha}b,\qquad\varepsilon_2=\frac{A'-\beta}b,
\]
and, with $\eta(T,x)=b\alpha x^2/2-\ii b\beta x$,
\begin{equation}\label{potential}
 p=\frac{\alpha^2x^2}2-\ii\alpha\beta x-\eta_T+(\varepsilon_1x-\ii\varepsilon_2)\eta_x .
\end{equation}
\end{lemma}

\begin{proof}
We have $V=\e^{-\eta}\Phi$ and $\Phi_T=\frac12\Phi_{zz}$, with $\Phi$ and its derivatives taken at
$A+\ii bx$. Hence
\begin{align*}
 V_{xx}&=\e^{-\eta}\big((\eta_x^2-\eta_{xx})\Phi-2\ii b\eta_x\Phi_z-b^2\Phi_{zz}\big),\\
 V_T&=\e^{-\eta}\big(-\eta_T\Phi+\tfrac12\Phi_{zz}+(A'+\ii b'x)\Phi_z\big).
\end{align*}
In $V_T+\kappa V_{xx}$ the terms with $\Phi_{zz}$ cancel. The coefficient of $\e^{-\eta}\Phi_z$ is
$A'+\ii b'x-\ii\eta_x/b=(A'-\beta)+\ii(b'-\alpha)x$. We insert
$\ii b\,\e^{-\eta}\Phi_z=V_x+\eta_xV$ and
$(\eta_x^2-\eta_{xx})/(2b^2)=\frac12(\alpha^2x^2-2\ii\alpha\beta x-\beta^2)-\alpha/(2b)$.
\end{proof}

In the lemma $\alpha$ and $\beta$ are free. The first order terms vanish if $\alpha=b'$ and
$\beta=A'$, but then $p$ contains $A''$ and $b''$. We have no bound for the second
derivative of $w_n$, and so we use the velocity of the zero $z_n$ of $\mu$ in the gauge.

Let $V_j=\int_{-1}^1\varphi_jV\dd x$ and $E=\int_{-1}^1|V|^2\dd x=\sum_{j\ge1}|V_j|^2$. We say that the
mode $j$ \emph{wins} if $|V_j|^2/E\to1$ as $T\to\infty$.

\begin{lemma}\label{onemode}\lean{onemode}
Let $V$ satisfy \eqref{flowequation} for large $T$ and all $x\in\R$, with $V(T,\pm1)=0$ and $E(T)>0$, and let $V$, $V_T$, $V_x$, $V_{xx}$ and all coefficients be continuous. Suppose that
$\kappa\ge\kappa_0>0$, and that $|\varepsilon_1|+|\varepsilon_2|+\sup_{|x|\le1}|p|\le h$, where $h$ is continuous, $h\to0$ and $\int^\infty h<\infty$. For
$j\ge1$ let $\Omega_j$ be a primitive of $\kappa\lambda_j+p_0$.
\begin{enumerate}
\item\label{wins1} If the mode $j$ wins, then $c\,\e^{\Omega_j}\le|V_j|\le C\e^{\Omega_j}$ for large $T$.
\item\label{wins2} If $\e^{-2\Omega_i}E\to0$ for some $i\ge1$, then a mode $j<i$ wins.
\end{enumerate}
\end{lemma}

\begin{proof}
We multiply \eqref{flowequation} by $\varphi_j$ and integrate by parts. The boundary terms vanish, and
\begin{equation}\label{component}
 V_j'=(\kappa\lambda_j+p_0)V_j+O_j\big(h\sqrt E\big).
\end{equation}
If the mode $j$ wins, the error is $O(h|V_j|)$ for large $T$. Since $h$ is integrable,
$\log|V_j|-\Omega_j$ is bounded, which is \ref{wins1}.

For $i\ge1$ let $\sigma_i=1-E^{-1}\sum_{j\le i}|V_j|^2\in[0,1]$ be the share of the energy above the
mode $i$. Integration by parts in the derivative of $E$ gives
\[
 E'\ge(2\kappa-|\varepsilon_2|)\int_{-1}^1|V_x|^2\dd x+(2p_0-Ch)E ,
\]
and Parseval's identity for $V$ together with Bessel's inequality for $V_x$ gives the spectral gap
\begin{equation}\label{gap}
 \int_{-1}^1|V_x|^2\dd x\ge\sum_{j\le i}\lambda_j|V_j|^2+\lambda_{i+1}\sigma_iE .
\end{equation}
With \eqref{component} we obtain, for large $T$,
\begin{equation}\label{share}
 \sigma_i'\ge2\kappa_0(\lambda_{i+1}-\lambda_i)\,\sigma_i(1-\sigma_i)-C_ih .
\end{equation}
Such a function tends to zero or to one. Indeed, let $0<\epsilon<\frac12$. For large $T$ the right side
of \eqref{share} is positive and bounded below when $\epsilon\le\sigma_i\le1-\epsilon$. So $\sigma_i$ can only cross this range upwards, and it leaves the range in a bounded time. Hence either $\sigma_i<\epsilon$ for all large $T$, or $\sigma_i>1-\epsilon$ for all large $T$. Since $\epsilon$ is arbitrary, $\sigma_i$ tends to zero or to one.

Now let $\e^{-2\Omega_i}E\to0$. If $\sigma_i\to1$, then \eqref{gap} gives $E'\ge2(\kappa\lambda_i+p_0+c)E$ for large $T$
with some $c>0$, and $\e^{-2\Omega_i}E$ grows, a contradiction. So $\sigma_i\to0$. Put $\sigma_0=1$ and let
$j\le i$ be the smallest number with $\sigma_j\to0$. Then $\sigma_{j-1}\to1$ and
$|V_j|^2/E=\sigma_{j-1}-\sigma_j\to1$, so the mode $j$ wins. By \ref{wins1} we cannot have $j=i$.
\end{proof}

\subsection{The difference is won by a lower mode}

Let $n\ge0$ be a common index. We apply Lemma~\ref{flow} to $\Phi=G$ with
\begin{equation}\label{segment}
 A+\ii b=z_n+w_n,\qquad \alpha=\im z_n',\qquad\beta=\re z_n' .
\end{equation}
By \eqref{localzeroeq} and Cauchy's estimate,
\begin{equation}\label{speed}
 z_n=a+\ii\frac{q_n}k+O(v),\qquad z_n'=-d+O(v),\qquad z_n''=O(v),
\end{equation}
where $a,k,d,v$ belong to $\mu$. With \eqref{wsize} this gives $b=q_n/k+O(g)$, $\alpha=O(g)$ and
$\varepsilon_1,\varepsilon_2,p=O(g)$. So the assumptions of Lemma~\ref{onemode} hold with $h=Cg$ and $\kappa_0>0$. The
energy $E$ is positive by Lemma~\ref{tails}, and
\begin{equation}\label{rateofmode}
 \kappa\lambda_j+p_0=\frac12\Big(\Big(\frac j{2n+1}\Big)^2k^2-d^2\Big)+O_j(g),
\end{equation}
because $\lambda_j/q_n^2=j^2/(2n+1)^2$.

\begin{prop}\label{rival}\lean{rival}
On the segment of a common index $n\ge0$ the function $G$ is won by a mode $j<2n+1$.
\end{prop}

\begin{proof}
By \eqref{rates} the derivative of $\log S$ is $\frac12(k^2-d^2)+O(v)$. This is the rate \eqref{rateofmode}
of the mode $i=2n+1$, up to an integrable error. So $\log S-\Omega_{2n+1}$ is
bounded. Since $b\alpha$ is bounded, the gauge factor in $V$ is bounded, and \eqref{Gsmall} gives $E\le CS^2/T^2$. Therefore $\e^{-2\Omega_{2n+1}}E\to0$, and Lemma~\ref{onemode}\ref{wins2} applies.
\end{proof}

\subsection{Exponential closeness}

Since $G$ is won by a mode $j<2n+1$, its energy on the segment is exponentially smaller than $S^2$. We now propagate this smallness from the segment to fixed discs around $a_\mu$, and then deduce that $r_n$, $w_n$ and $w_n'$ are exponentially small. In Section~\ref{sec:open} this will allow us to neglect them. We use three bounds for holomorphic functions.

\begin{lemma}\label{smallness}\lean{smallness}
Let $0<m\le M$.
\begin{enumerate}
\item\label{sm1} If $f$ is entire and $|f|\le M$ on $|z|\le2$, then
\begin{equation}\label{energytodisc}
 |f(z)|^6\le8M^4\int_{-1}^1|f(x)|^2\dd x\qquad(|z|\le\tfrac14).
\end{equation}
\item\label{sm2} If $f$ is holomorphic in a neighborhood of the closed unit disc, $|f|\le M$ on this disc and $|f|\le m$ on $[-1,1]$, then $|f|\le\sqrt{mM}$ on $|z|\le\frac14$.
\item\label{sm3} If $f$ is entire, $r>\frac14$, $|f|\le M$ on $|z|\le4r^2$ and $|f|\le m$ on $|z|\le\frac14$, then $|f|\le\sqrt{mM}$ on $|z|\le r$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \ref{sm2} we use the three lines theorem for $\zeta\mapsto f(\tanh(\zeta/2))$ in the strips $0\le\pm\im\zeta\le\pi/2$. Real $\zeta$ correspond to the real
diameter, the other boundary lines correspond to the unit circle, and the points with $|z|\le\frac14$ have
$|\im\zeta|\le\pi/4$. For \ref{sm1} we have $|f'|\le M$ on $[-1,1]$ by Cauchy's estimate. If $|f(x)|=y\le M$ at a point of $[-1,1]$, then
$|f|\ge y/2$ on an interval in $[-1,1]$ of length at least $y/(2M)$. So $y^3\le8M\int_{-1}^1|f|^2$, and \ref{sm2} gives \eqref{energytodisc}. The statement \ref{sm3} is the three circles theorem for the
radii $\frac14$, $r$ and $4r^2$.
\end{proof}

\begin{prop}\label{close}\lean{close}
For every $U$ there is $c>0$ such that for large $T$
\begin{equation}\label{hush}
 |G(T,z)|+|F_\mu(T,z)-F_\nu(T,z)|\le C\e^{-cT}S(T)\qquad(|z-a_\mu(T)|\le U).
\end{equation}
For every common index $n$ there is $c>0$ such that for large $T$
\begin{equation}\label{fast}
 |r_n|+|w_n|+|w_n'|\le C\e^{-cT}.
\end{equation}
\end{prop}

\begin{proof}
Let $n\ge0$ be a common index and let $j$ be the mode in Proposition~\ref{rival}. The difference of the rates
\eqref{rateofmode} of the modes $2n+1$ and $j$ is at least a positive constant, up to an integrable error. By
Lemma~\ref{onemode}\ref{wins1}, $E\le C\e^{-cT}S^2$. The gauge factor in $V$ is bounded above and below, because $b\alpha$ is
bounded. So the same bound holds for the integral of $|G|^2$ over the segment. By \eqref{Gsmall} and
Lemma~\ref{smallness}\ref{sm1} and~\ref{sm3}, applied in the coordinate $(z-A)/(\ii b)$, the function $G$ is at most $C\e^{-cT}S$ on every
fixed disc about $a_\mu$, with $c$ depending on the disc. Cauchy's estimate gives the same type of bound for $G_z$. Inserting these bounds into \eqref{difftransform}, where $z=O(T)$, and absorbing the factors $T$ and $z$ into the exponential gives \eqref{hush}.

By \eqref{frameeq} the derivative of $F_\mu$ at $z_n$ has modulus at least $cS$, and its second derivative is at most $CS$
nearby. Since $F_\nu(T,y_n)=0$, \eqref{hush} gives $|F_\mu(T,y_n)|\le C\e^{-cT}S$. As $r_n\to0$, we get
$|r_n|\le C\e^{-cT}$, and $|w_n|\le2|r_n|$. By Proposition~\ref{diffzero} the function $t\mapsto w_n(T+t)$ is
holomorphic and bounded by one on the unit disc, and it is exponentially small on the real diameter. So it is
exponentially small on a smaller disc, by Lemma~\ref{smallness}\ref{sm2}. Cauchy's estimate
bounds $w_n'$.
\end{proof}

\subsection{Both ends isolated}\label{sec:alone}

In Section~\ref{sec:open} the variance $v$ must be larger than all exponentially small quantities. This is false if there are gaps in the support next to both ends, and so we treat this case first. We say that the \emph{ends of $\mu$ are isolated} if $\mu$ has no mass in $(K-\eta,K)$ and in
$(-K,-K+\eta)$ for some $\eta>0$. In this case all parameters converge exponentially fast, and the energy of $G$ on a segment is a pure exponential up to bounded factors. We show that the transform of a real function on a bounded interval cannot have such a size, which excludes that both ends are isolated. The next lemma turns a bound for a Laplace integral into the vanishing of integrals over the sets where the exponent is large. We will use it to show that the function vanishes on a larger set than assumed.

\begin{lemma}\label{laplace}\lean{laplace}
Let $\psi$ be an integrable real function on a measure space, and let $\phi$ be a measurable function with $\phi\le M$. Suppose that
$\int \e^{T\phi}\psi$ is bounded for $T\ge T_0$. Then $\int_{\{\phi>t\}}\psi=0$ for every $t>0$ such that
$\phi\ne t$ almost everywhere.
\end{lemma}

\begin{proof}
We expand the exponential function and integrate term by term, for $T\ge\max(T_0,0)$,
\[
 \int\Big(1-\exp\big(-\e^{T(\phi-t)}\big)\Big)\psi
 =\sum_{m\ge1}\frac{(-1)^{m-1}}{m!}\,\e^{-mTt}\int\e^{mT\phi}\psi .
\]
As $T\to\infty$ the left side tends to $\int_{\{\phi>t\}}\psi$ by dominated convergence. If $C$ bounds the integrals,
then the right side is at most $C(\exp(\e^{-Tt})-1)\to0$.
\end{proof}

\begin{lemma}\label{nopure}\lean{nopure}
Let $f$ be a real integrable function that vanishes outside of $[-K,K]$, and let $G(T,z)=\int\e^{Tx^2/2+zx}f(x)\dd x$. Let
$A(T)$ converge to a real number, and let $b(T)$ stay in a compact subset of $(0,\infty)$. Then there are no $\varkappa\ge0$
and $C\ge1$ such that for all large $T$
\begin{equation}\label{pure}
 C^{-1}\e^{\varkappa^2T}\le\int_{-1}^1|G(T,A+\ii bx)|^2\dd x\le C\e^{\varkappa^2T} .
\end{equation}
\end{lemma}

\begin{proof}
Suppose that \eqref{pure} holds. Let $r$ be the smallest number in $[0,K]$ such that $f=0$ almost everywhere outside of
$[-r,r]$. If $r\le\varkappa$, then on bounded sets
\[
 \e^{-\varkappa^2T/2}|G(T,z)|\le\int\e^{T(x^2-\varkappa^2)/2+|z||x|}|f(x)|\dd x\longrightarrow0
\]
by dominated convergence. This contradicts the lower bound in \eqref{pure}.

Let $r>\varkappa$, and let $\alpha=\lim A$. We have $|G|\le C\e^{r^2T/2}$ on bounded sets. This bound, the upper bound in \eqref{pure}
and Lemma~\ref{smallness}\ref{sm1} in the coordinate $(z-A)/(\ii b)$ give, with
\[
 \sigma=\frac{r^2}3+\frac{\varkappa^2}6,\qquad 2\sigma<r^2,
\]
and a small $y>0$ with $yK<\pi/2$,
\[
 \Big|\int\e^{T(x^2/2-\sigma)}\e^{(\alpha+\ii y)x}f(x)\dd x\Big|\le C\qquad(T\ge T_0).
\]
We apply Lemma~\ref{laplace} to the real and the imaginary part, with $\phi(x)=x^2/2-\sigma$ and
all $t>0$. It follows that the even part of $\e^{(\alpha+\ii y)x}f(x)$ vanishes for almost every $x$ with
$x^2>2\sigma$, that is,
\[
 f(-x)=-\e^{2\alpha x}\,\e^{2\ii yx}f(x)\qquad\text{for almost every }x>\sqrt{2\sigma}.
\]
For $0<x\le K$ the number $\e^{2\ii yx}$ is not real, whereas $f$ is real. So $f=0$ almost everywhere outside of
$[-\sqrt{2\sigma},\sqrt{2\sigma}]$, which contradicts the choice of $r$.
\end{proof}

\begin{prop}\label{alone}\lean{alone}
The ends of $\mu$ are not isolated.
\end{prop}

\begin{proof}
Suppose that they are. Since the balance point $a$ is $o(T)$, the weighted half laws under $\e^{Tx^2/2+ax}$ put an exponentially small mass outside $\{K\}$ and $\{-K\}$, so $v\le C\e^{-cT}$. By \eqref{rates},
$k-K$ and $d$ are $O(\e^{-cT})$ and $a$ converges. Let $n\ge0$ be a common index and let $j<2n+1$ be the mode of $G$ on
its segment. Then \eqref{rateofmode} gives
\[
 2\Omega_j=\varkappa^2T+O(1),\qquad\varkappa=\frac{jK}{2n+1},
\]
and $E$ lies between two multiples of $\e^{\varkappa^2T}$ by Lemma~\ref{onemode}\ref{wins1}. The gauge factor is bounded
above and below, $A$ converges and $b\to q_n/K$. This contradicts Lemma~\ref{nopure}.
\end{proof}

%% file: figures/05_modes.tex
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \c in {0,1,2} \fill[black!5,rounded corners=2pt] (\c*5.2-2.05,-2.87) rectangle (\c*5.2+2.05,2.25);
 \node[figlabel,minimum height=4mm] (a) at (0,2.55) {a segment};
 \node[figlabel,minimum height=4mm] (b) at (5.2,2.55) {the winning modes};
 \node[figlabel,minimum height=4mm] (c) at (10.4,2.55) {their sizes};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (a.east)--(b.west) node[midway,yshift=7pt,figlabel,black!75]{\strut restrict};
 \draw[-{Stealth[length=4.5pt]},black!65,line width=.5pt] (b.east)--(c.west) node[midway,yshift=7pt,figlabel,black!75]{\strut $T\to\infty$};
 \draw[axis] (-1.7,0)--(1.75,0); \draw[axis] (-1.4,-1.85)--(-1.4,2.05) node[right,figlabel,black,inner sep=2pt,yshift=-3pt]{$z$};
 \draw[black!45,line width=.5pt,densely dashed] (-.5,-1.85)--(-.5,1.95);
 \draw[ink,line width=1.9pt] (-.5,-1.35)--(-.5,1.35);
 \foreach \y in {-1.35,-.45,.45,1.35} {\figcross[ink,line width=1.2pt]{-.5,\y}}
 \filldraw[rust,fill=white,line width=1.1pt] (-.4,1.45) circle (2.1pt) (-.4,-1.45) circle (2.1pt);
 \node[figlabel,anchor=west,inner sep=6pt] at (-.4,1.43) {$z_1$, $z_1+w_1$};
 \node[figlabel,anchor=west,inner sep=6pt] at (-.4,-1.43) {$\overline{z_1}$, $\overline{z_1+w_1}$};
 \node[figlabel,anchor=west,inner sep=6pt] at (-.5,.45) {$z_0$};
 \node[figlabel,anchor=west,inner sep=6pt] at (-.5,-.45) {$\overline{z_0}$};
 \begin{scope}[shift={(5.2,0)}]
  \draw[axis] (-1.75,0)--(1.8,0) node[above,figlabel,black,inner sep=3pt,xshift=-2pt]{$x$};
  \fill[ink!14] plot[domain=-1:1,samples=90,variable=\x] ({1.45*\x},{1.25*sin(270*(\x+1))})--cycle;
  \draw[ink,line width=1.4pt] plot[domain=-1:1,samples=90,variable=\x] ({1.45*\x},{1.25*sin(270*(\x+1))});
  \draw[rust,line width=1.4pt,densely dashed] plot[domain=-1:1,samples=60,variable=\x] ({1.45*\x},{.62*sin(90*(\x+1))});
  \draw[black!45,line width=.5pt] (-1.45,-.06)--(-1.45,.06) (1.45,-.06)--(1.45,.06);
  \node[figlabel,anchor=north,inner sep=4pt] at (-1.5,0) {$-1$}; \node[figlabel,anchor=north,inner sep=4pt] at (1.45,0) {$1$};
  \node[figlabel] at (-.95,1.5) {$F_\mu$}; \node[figlabel] at (.02,.88) {$G$};
 \end{scope}
 \begin{scope}[shift={(8.75,-1.6)}]
  \draw[axis] (0,0)--(3.4,0) node[above,figlabel,black,inner sep=3pt,xshift=-3pt]{$T$};
  \draw[axis] (0,0)--(0,3.6) node[right,figlabel,black,inner sep=3pt,yshift=-3pt]{$\log$ of the size};
  \fill[ink!14] (0,.25)--(2.75,3.0)--(2.75,1.472)--cycle;
  \draw[ink,line width=1.4pt] (0,.25)--(2.75,3.0);
  \draw[rust,line width=1.4pt,densely dashed] (0,.25)--(2.75,1.472);
  \draw[rust,line width=1.4pt,densely dashed] (0,.25)--(2.75,.556);
  \node[figlabel,anchor=west,inner sep=3pt] at (2.75,3.0) {$j=3$};
  \node[figlabel,anchor=west,inner sep=3pt] at (2.75,1.472) {$j=2$};
  \node[figlabel,anchor=west,inner sep=3pt] at (2.75,.6) {$j=1$};
 \end{scope}
 \node[figlabel] at (0,-2.2) {zeros of $F_\mu$ (crosses)};
 \node[figlabel] at (0,-2.58) {and of $G$ (circles)};
 \node[figlabel] at (5.2,-2.2) {$F_\mu$ has $2n+1$ half waves,};
 \node[figlabel] at (5.2,-2.58) {$G$ has fewer};
 \node[figlabel] at (10.4,-2.2) {fewer half waves};
 \node[figlabel] at (10.4,-2.58) {mean slower growth};
\end{tikzpicture}

%% file: sections/10_open.tex
\section{An end that is not isolated}\label{sec:open}

By Proposition~\ref{alone} at least one end of $\mu$ is not isolated. We show first that the variance $v=v_\mu$ is not
exponentially small and changes slowly, so it dominates all exponentially small errors. We then expand the zeros and the
winning modes to first order in $v$ and compare two common indices $n\ge0$ for which the winning modes of $G$ have the same parity. The main terms cancel, and there remains
a function of the exact size $v$ whose derivative is only of the order $v^2$. This contradicts the integrability of $v$. So the winning modes of any two common indices $n\ge0$ have different parity, which is impossible for three indices.

In this section $a,k,d,v,\delta,S$ belong to $\mu$, and $c>0$ may change from line to line. We write
$D=X-m_\pm$ for a random variable $X$ whose law is the weighted half law of $\mu$ on the side $\pm$, and
$\E_\pm$ for its expectation.

\subsection{The variance changes slowly}

\begin{lemma}\label{slow}\lean{slow}
As $T\to\infty$,
\[
 \E_+|D|^3+\E_-|D|^3=o(v),\qquad v'=o(v),
\]
and for every $\epsilon>0$ we have $v\ge \e^{-\epsilon T}$ for large $T$.
\end{lemma}

\begin{proof}
Suppose that $K$ is not isolated. The other case is the same. Given $\epsilon>0$, choose two disjoint compact
intervals of positive $\mu$-mass in $(0,K)$ near $K$. Since $a=o(T)$, if the intervals are close enough to $K$, each
has mass at least $\e^{-\epsilon T}$ under the weighted half law for large $T$. The variance of $X$ is
half of the mean square distance of two independent copies, and this gives the lower bound for $v$.

Let $\epsilon>0$ be small. The mass of $\{|D|>\epsilon\}$ is $O(\e^{-cT})$ with $c=c(\epsilon)$, because the weighted half laws
concentrate at the ends $\pm K$, and $m_\pm\to\pm K$. So
$\E_\pm|D|^3\le\epsilon v_\pm+C\e^{-cT}\le2\epsilon v$ for large $T$. The derivative of $v_\pm$ is
\begin{equation}\label{thirdorder}
 v_\pm'=(m_\pm+a')\,\E_\pm D^3+\tfrac12\big(\E_\pm D^4-v_\pm^2\big),
\end{equation}
and this is $o(v)$.
\end{proof}

In particular every quantity $O(\e^{-cT})$ is $O(v^2)$. By Proposition~\ref{close} this holds for $r_n$, $w_n$ and $w_n'$ at all common
indices. We now expand the zeros of $F_\mu$ to first order in $v$.

\begin{lemma}\label{second}\lean{second}
For each index $n$ of a continuous zero $z_n$ of $F_\mu$, uniformly for complex $|t|<1$,
\begin{equation}\label{secondorder}
 z_n(T+t)=a-dt+\ii\frac{q_n}k-\frac1{4k}\Big((v_+-v_-)\Big(k^2t^2-\frac{q_n^2}{k^2}+t\Big)+2\ii q_nt\,v\Big)+o(v),
\end{equation}
where the parameters on the right are taken at $T$. Consequently
\begin{equation}\label{sharp}
 \im z_n=\frac{q_n}k+o(v),\qquad\im z_n'=-\frac{q_n}{2k}\,v+o(v),\qquad\im z_n''=o(v),
\end{equation}
and for two indices $\re z_n-\re z_m=O(v)$.
\end{lemma}

\begin{proof}
For $|t|\le1$ and bounded $u$ put $s=u-dt$. On the half with sign $\pm$ we expand
$\E_\pm\exp(tX^2/2+sX)$ about $m_\pm$. With $\tau_\pm=tm_\pm+s=u\pm tk$ and Lemma~\ref{slow},
\[
 \E_\pm\exp\Big(\frac{tX^2}2+sX\Big)
 =\exp\Big(\frac{tm_\pm^2}2+sm_\pm\Big)\Big(1+\frac{\tau_\pm^2+t}2\,v_\pm+o(v)\Big).
\]
The exponents on the two sides are equal to $\pm ku$ plus a common term. So $a-dt+u$ is a zero of
$F_\mu(T+t,\cdot)$ if and only if
\[
 \e^{ku}\Big(1+\frac{(u+tk)^2+t}2v_+\Big)+\e^{-ku}\Big(1+\frac{(u-tk)^2+t}2v_-\Big)=o(v).
\]
By \eqref{localzeroeq} we can write $u=\ii q_n/k+\omega$ with $\omega=O(v)$, and we insert this into the equation. Then $\e^{\pm ku}=\pm\ii(-1)^n(1\pm k\omega+O(v^2))$, and
\eqref{secondorder} follows. Cauchy's estimate allows us to differentiate \eqref{secondorder} in $t$ at $t=0$. The first derivative of the
bracket is $(v_+-v_-)+2\ii q_nv$, and the second derivative is real. This proves \eqref{sharp}. The real part of \eqref{secondorder} at
$t=0$ gives the last statement.
\end{proof}

\subsection{The profile of the winning mode}\label{sec:profile}

Next we determine the profile and the growth rate of the winning mode to order $v$ on the segment of a common index $n\ge0$.
The main term $\kappa\lambda_j$ of the growth rate contains the length of the segment, which we know only up to $o(v)$. This is not sufficient. But the growth rate of $F_\mu$ on the segment between $z_n$ and its conjugate has the same main term up to a constant factor, so we will be able to cancel it. We therefore consider two functions $\Phi$. The first is $G$, on the segment between $z_n+w_n$ and its conjugate, where by
Proposition~\ref{rival} it is won by a mode $j<2n+1$. The second is $F_\mu$, on the segment between $z_n$ and its conjugate. By \eqref{frameeq},
\[
 F_\mu(T,a+u)=2S\,\e^{du}\big(\cosh(ku)+O(v)\big).
\]
On the second segment $u=\ii q_nx/k+O(v)$, and $\cosh(\ii q_nx)=\cos(q_nx)=\pm\varphi_{2n+1}(x)$. So $F_\mu$ is won by the mode
$2n+1$. To treat the two functions together, we say that $(\Phi,n,j)$ is \emph{admissible} if it is $(G,n,j)$ with the winning mode
$j$, or $(F_\mu,n,2n+1)$. In both cases we use $\alpha=\im z_n'$ and $\beta=\re z_n'$ in Lemma~\ref{flow}, and we put
\[
 \rho=\frac j{2n+1}\le1 .
\]

\begin{lemma}\label{profile}\lean{profile}
Let $(\Phi,n,j)$ be admissible. Then for large $T$
\begin{equation}\label{profileest}
 \Big\|\frac V{V_j}-\varphi_j\Big\|_{L^2(-1,1)}\le Cv,\qquad
 \Big\|\re\frac V{V_j}-\varphi_j\Big\|_{L^2(-1,1)}=o(v),
\end{equation}
and
\begin{equation}\label{fineRate}
 \big(\log|V_j|\big)'=\kappa\lambda_j+p_0-\frac{b\,\im z_n''}2\Big(\frac13-\frac1{2\lambda_j}\Big)+O(v^2).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{speed}, \eqref{sharp} and $w_n'=O(\e^{-cT})$ the coefficients in Lemma~\ref{flow} satisfy
\[
 \varepsilon_1,\varepsilon_2=O(\e^{-cT}),\qquad p=O(v),\qquad
 \re p=-\frac{b\,\im z_n''}2\,x^2+O(v^2)=o(v).
\]
Indeed $\alpha=O(v)$, $b'=O(v)$ and $\alpha'=\im z_n''$, and the terms with $\beta$ in \eqref{potential} are imaginary, up to
$O(\e^{-cT})$.

For $m\ne j$ put $\xi_m=V_m/V_j$. The equations of the components give
\begin{equation}\label{quotients}
 \xi_m'=\kappa(\lambda_m-\lambda_j)\,\xi_m+f_m,\qquad|f_m|\le C(m+1)v,
\end{equation}
where the factor $m+1$ comes from the integration by parts in the terms with $\varepsilon_1,\varepsilon_2$. We have $|\xi_m|\le2$ for large $T$,
because the mode $j$ wins. We bound $\xi_m$ by integrating \eqref{quotients} in the direction in which the homogeneous equation decays. If $m>j$, then the homogeneous equation
grows exponentially, and since $\xi_m$ is bounded, it is the integral of $-f_m$ from $T$ to $\infty$ against a decaying exponential.
If $m<j$, the homogeneous equation decays, and we integrate from a fixed time. As $v$ changes slowly, both integrals are bounded by a multiple of the
supremum of $|f_m|/(\kappa|\lambda_m-\lambda_j|)$ near $T$, up to an error $O(\e^{-cT})=o(v)$. Since
$|\lambda_m-\lambda_j|\ge c|m-j|(m+j)$,
\begin{equation}\label{xibound}
 |\xi_m|\le\frac{Cv}{|m-j|}\qquad(m\ne j),
\end{equation}
with $C$ independent of $m$. By Parseval's identity this gives the first estimate in \eqref{profileest}.

We insert this estimate into $f_m$. The part of $\re f_m$ that is linear in $p$ is $\int\varphi_m\varphi_j\re p\dd x=o(v)$, and all other
terms are $O(v^2)$ or $O((m+1)\e^{-cT})$. So $|\re f_m|\le(m+1)\,o(v)$ uniformly in $m$. Since $\kappa$ is real, the same argument for
$\re\xi_m$ gives $|\re\xi_m|\le o(v)/|m-j|$ uniformly in $m$, and the second estimate in \eqref{profileest} follows.

Finally, by \eqref{flowequation},
\[
 (\log|V_j|)'=\kappa\lambda_j+p_0+\re\int_{-1}^1\varphi_j\,p\,\frac V{V_j}\dd x+O(\e^{-cT})
 =\kappa\lambda_j+p_0+\int_{-1}^1\varphi_j^2\,\re p\dd x+O(v^2),
\]
and $\int_{-1}^1x^2\varphi_j^2\dd x=\frac13-\frac1{2\lambda_j}$.
\end{proof}

For both functions the main term $\kappa\lambda_j+p_0$ in \eqref{fineRate} is $\frac12(\rho^2k^2-d^2)+O(v)$. This is \eqref{rateofmode} with a better error term. By \eqref{speed} and \eqref{fast} the errors in its proof are now of the order $v$.

\subsection{The function near a segment}
The segments of two common indices have different real parts, at distance $O(v)$. To compare the two profiles, we need a bound
for $\Phi$ in a neighborhood of its segment.

\begin{lemma}\label{near}\lean{near}
Let $(\Phi,n,j)$ be admissible. For large $T$
\begin{equation}\label{nearbound}
 |\Phi(T,z)|\le C\,|V_j(T)|\qquad\text{if}\quad|\re z-A|\le\frac\pi{256K}\quad\text{and}\quad|\im z|\le\frac\pi{16K} .
\end{equation}
\end{lemma}

\begin{proof}
We bound $\Phi(T,\cdot)$ on a bent curve by moving the curve back to the straight segment at time $T+1$. For small $|\theta|$ put $\gamma_\theta(x)=A+\ii bx+\theta(1-x^2)$, which has the same end points as the segment. Fix a
large time $T$ and a small $\theta_0$, and let $\theta(t)=\theta_0(T+1-t)$ for $T\le t\le T+1$. We consider
\[
 \mathcal E(t)=\int_{-1}^1\big|\Phi(t,\gamma_{\theta(t)}(x))\big|^2\dd x,
\]
where $A$ and $b$ are also taken at the time $t$. Let $\gamma=\gamma_{\theta(t)}$. Since $\Phi$ vanishes at the end points, integration by parts gives
\[
 \int_{-1}^1\overline\Phi\,\Phi_{zz}\dd x
 =-\int_{-1}^1\frac{\overline{\gamma_x}}{\gamma_x}\,|\Phi_z|^2\dd x
 -\int_{-1}^1\overline\Phi\,\Phi_z\,\partial_x\Big(\frac1{\gamma_x}\Big)\dd x .
\]
For $\theta=0$ we have $\gamma_x=\ii b$ and $-\overline{\gamma_x}/\gamma_x=1$. So for small $\theta_0$ the real part of the left side is at
least $\frac12\int|\Phi_z|^2-C\int|\Phi||\Phi_z|$. The velocity $\gamma_t$ is bounded, and with $\Phi_t=\frac12\Phi_{zz}$ we get
\[
 \mathcal E'(t)=\re\int_{-1}^1\overline\Phi\,\Phi_{zz}\dd x+2\re\int_{-1}^1\overline\Phi\,\Phi_z\gamma_t\dd x\ge-C\mathcal E(t).
\]
Hence $\mathcal E(T)\le C\mathcal E(T+1)$. On the right the path is the segment at the time $T+1$, and
$\mathcal E(T+1)\le C|V_j(T+1)|^2\le C'|V_j(T)|^2$ by \eqref{fineRate}.

So $\Phi(T,\cdot)$ is bounded in $L^2$ by $C|V_j(T)|$ on the two curves $\gamma_{\theta_0}$ and $\gamma_{-\theta_0}$, which enclose a lens
about the segment. Cauchy's formula on the lens gives the bound at interior points that have a positive distance to the curves. Since
$b$ is at least $\pi/(4K)$ for large $T$, the points in \eqref{nearbound} have this property if $\theta_0=\pi/(32K)$, and this number is small enough for the first part of the proof.
\end{proof}

\subsection{Two segments}

To relate the winning modes on two segments of the same function $\Phi$, we compare its means over short vertical segments. For means it is sufficient to know the profile in $L^2$. The weight in the means is holomorphic, so that we can shift the short segments by Cauchy's theorem, and it cancels the gauge factor up to $O(v)$. Let $\eta_0=1/(8K)$ and
\[
 N_\Phi(T,s)=\int_0^{\eta_0}\e^{-d(s+\ii y-a)}\,\Phi(T,s+\ii y)\dd y\qquad(s\in\R).
\]
For $0<\rho\le1$ and $j\ge1$ let
\begin{equation}\label{target}
 \tau_{\rho,j}(T)=\log\Big|\int_0^{\eta_0}\Big(1-\frac{vy^2}4\Big)\sin\Big(\rho ky+\frac{j\pi}2\Big)\dd y\Big| .
\end{equation}
Since $0\le\rho ky<\frac\pi2$ and $\sin(\cdot+j\pi/2)$ is $\pm\sin$ or $\pm\cos$, the integral stays away from zero. For
large $T$, $\tau_{\rho,j}$ depends on $j$ only through its parity. So these numbers, including their part of the order $v$, cancel for two segments with the same $\rho$ and the same parity of $j$.

\begin{prop}\label{compare}\lean{compare}
Let $(\Phi,n_1,j_1)$ and $(\Phi,n_2,j_2)$ be admissible with the same function $\Phi$, and let $V^{(1)}$, $V^{(2)}$ be the functions on the two segments. Then
\[
 \log\big|V^{(1)}_{j_1}\big|-\log\big|V^{(2)}_{j_2}\big|=\tau_{\rho_2,j_2}-\tau_{\rho_1,j_1}+o(v),
\]
and $\rho_1=\rho_2$.
\end{prop}

\begin{proof}
Let $(\Phi,n,j)$ be admissible. We first show that for every fixed $C_0$
\begin{equation}\label{meansize}
 \log|N_\Phi(T,s)|=\log|V_j|+\tau_{\rho,j}+o(v)\qquad(|s-A|\le C_0v)
\end{equation}
uniformly in $s$. First take $s=A$. With $x=y/b$ we have $\Phi(T,A+\ii y)=V(T,x)\exp(\alpha y^2/(2b)-\ii\beta y)$. By \eqref{sharp} and
\eqref{speed}, $\alpha/(2b)=-v/4+o(v)$ and $\beta+d=O(v)$. By \eqref{secondorder} $A-a=O(v)$, and $d\to0$. So
\[
 \e^{-d(A+\ii y-a)}\Phi(T,A+\ii y)=V(T,y/b)\Big(1-\frac{vy^2}4+o(v)+\ii\,O(v)\Big),
\]
where $O(v)$ denotes a real function. By Lemma~\ref{profile} and
$j\pi/(2b)=\rho k+o(v)$, the quotient $N_\Phi(T,A)/V_j$ has real part
$\int_0^{\eta_0}(1-vy^2/4)\sin(\rho ky+j\pi/2)\dd y+o(v)$ and imaginary part $O(v)$. This is \eqref{meansize} for $s=A$.

Now let $|s-A|\le C_0v$, and let $\Theta(z)$ be the function $\e^{-d(z-a)}\Phi(T,z)/V_j$. By Cauchy's theorem on a thin rectangle
\[
 \int_0^{\eta_0}\Theta(s+\ii y)\dd y-\int_0^{\eta_0}\Theta(A+\ii y)\dd y
 =-\ii\int_A^s\big(\Theta(x+\ii\eta_0)-\Theta(x)\big)\dd x .
\]
The function $\Theta$ is bounded near the segment by Lemma~\ref{near}. By Lemma~\ref{profile} it converges on the segment to a
real function, first in $L^2$ and then, by Cauchy's estimates, uniformly near the points $A$ and $A+\ii\eta_0$. So the imaginary part of
$\Theta$ on the two horizontal sides is $o(1)$, and the right side has real part $o(v)$ and size $O(v)$. This proves
\eqref{meansize}.

By Lemma~\ref{second} the abscissas of the two segments differ by $O(v)$. We apply \eqref{meansize} on both segments with the
same $s$, and the first assertion follows. In particular the difference of the two logarithms is bounded. By \eqref{fineRate} and
\eqref{rateofmode} its derivative is $\frac12(\rho_1^2-\rho_2^2)k^2+O(v)$, and since $k\to K$ and $v$ is integrable, $\rho_1=\rho_2$.
\end{proof}

\subsection{The contradiction}

We now combine the growth rates and the comparison of two segments to reach a contradiction. First we rule out a function of size $v$ whose derivative is of order $v^2$ up to exponentially small terms.

\begin{lemma}\label{notail}\lean{notail}
There is no continuously differentiable function $Y$ with $Y\to0$ and, for large $T$ and some $c,\epsilon>0$,
\[
 |Y|\ge\epsilon v,\qquad|Y'|\le C(v^2+\e^{-cT}).
\]
\end{lemma}

\begin{proof}
Since $v>0$ and $v\to0$, there are arbitrarily large $T$ with $v(T)=\max_{t\ge T}v(t)$. For such $T$
\[
 \epsilon v(T)\le|Y(T)|\le C\int_T^\infty(v^2+\e^{-ct})\dd t\le Cv(T)\int_T^\infty v\dd t+\frac Cc\e^{-cT}.
\]
The right side is $o(v(T))$ by the integrability of $v$ and Lemma~\ref{slow}.
\end{proof}

\begin{prop}\label{finish}\lean{finish}
Let $n_1\ne n_2$ be nonnegative common indices, and let $j_1$, $j_2$ be the winning modes of $G$ on their segments. Then
$j_1-j_2$ is odd.
\end{prop}

\begin{proof}
Suppose that $j_1-j_2$ is even. By Proposition~\ref{compare} the number $\rho=j_i/(2n_i+1)<1$ is the same for $i=1,2$. Let $V^{(i)}$ and
$\widetilde V^{(i)}$ be the functions on the segment of $n_i$ that belong to $G$ and to $F_\mu$, and put
\[
 X_i=\log\big|V^{(i)}_{j_i}\big|,\qquad Q_i=\log\big|\widetilde V^{(i)}_{2n_i+1}\big| .
\]
The numbers $j_1$ and $j_2$ have the same parity, and so do $2n_1+1$ and $2n_2+1$. We subtract $\rho^2$ times the difference for $F_\mu$ from the difference for $G$, because then the main terms of the growth rates cancel in the derivative. Proposition~\ref{compare} for $G$ and for $F_\mu$ gives
\begin{equation}\label{fourterms}
 (X_1-X_2)-\rho^2(Q_1-Q_2)=o(v).
\end{equation}

We compute the derivative of the left side. In what follows $b_i=\im z_{n_i}$, $e_i=\re z_{n_i}'$, $A_i=\re z_{n_i}$ and $h_i=q_{n_i}$. The numbers $w_{n_i}$ and
$w_{n_i}'$ are exponentially small and change \eqref{fineRate} by $O(\e^{-cT})$ only. As
$\lambda_{j_i}=\rho^2h_i^2$ and $\lambda_{2n_i+1}=h_i^2$, the terms $\lambda/(2b_i^2)$ cancel in $X_i'-\rho^2Q_i'$, and
\begin{align*}
 X_i'-\rho^2Q_i'={}&(1-\rho^2)\Big(-\frac{e_i^2}2-\frac{b_i'}{2b_i}-\frac{b_ib_i''}6\Big)
 +\varsigma\,\frac{b_ib_i''}{h_i^2}+O(v^2),\qquad
 \varsigma=\frac14\Big(\frac1{\rho^2}-\rho^2\Big).
\end{align*}
In the difference between $i=1$ and $i=2$, the right side is a derivative up to $O(v^2)$. We have $b_i''b_i=(b_ib_i')'-(b_i')^2$ with $b_i'=O(v)$. Moreover
$e_i=A_i'$, $A_1-A_2=O(v)$ and $e_i'=O(v)$, so
\[
 e_1^2-e_2^2=\big((A_1-A_2)(e_1+e_2)\big)'+O(v^2).
\]
Let therefore
\[
 \Pi=(1-\rho^2)\Big(-\frac{(A_1-A_2)(e_1+e_2)}2-\frac12\log\frac{b_1}{b_2}-\frac{b_1b_1'-b_2b_2'}6\Big)
 +\varsigma\Big(\frac{b_1b_1'}{h_1^2}-\frac{b_2b_2'}{h_2^2}\Big).
\]
The function
\[
 Y=(X_1-X_2)-\rho^2(Q_1-Q_2)-\Pi-\frac{1-\rho^2}2\log\frac{h_1}{h_2}
\]
satisfies $Y'=O(v^2)$. We determine its size with \eqref{sharp}. Since $e_i\to0$, the first term of $\Pi$ is $o(v)$. Next
$\log(b_1/b_2)=\log(h_1/h_2)+o(v)$ and
\[
 b_ib_i'=-\frac{h_i^2}{2K^2}\,v+o(v).
\]
So the bracket with the factor $\varsigma$ is $o(v)$, and with \eqref{fourterms}
\[
 Y=-(1-\rho^2)\,\frac{h_1^2-h_2^2}{12K^2}\,v+o(v).
\]
The coefficient is not zero, because $\rho<1$ and $h_1\ne h_2$ are positive. This contradicts Lemma~\ref{notail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{coincide}]
Suppose that $\mu\ne\nu$. There are infinitely many common indices, and $n$ and $-n-1$ are common indices at the same time. So there are at least three
common indices $n\ge0$. By Proposition~\ref{rival} the function $G$ has a winning mode on each of the three segments. Two of these modes have
the same parity, which contradicts Proposition~\ref{finish}.
\end{proof}

%% file: sections/11_formal.tex
\section{Formal verification}\label{sec:formal}

All numbered theorems, propositions and lemmas of this article have been formalized in Lean~4 with the library Mathlib. The proofs in the text do not depend on the formalization.

\begin{figure}[t]
\centering
\input{figures/06_proof}
\caption{The structure of the proof. The numbers are those of the statements in the text, and an arrow means that the first statement is used in the proof of the second one. Arrows that follow from other
arrows are left out. The dark boxes are the four theorems. Lemmas~\ref{localrep} and~\ref{motion} are both used in all three
statements to which the common point leads.}
\label{fig:proof}
\end{figure}

The formal version of Theorem~\ref{main} uses only notions from Mathlib. The inputs are almost surely bounded random variables, the noise is a standard Gaussian independent of the input, and the error is defined using Mathlib's conditional expectation. The two channels may live on different probability spaces. Four further declarations test this statement: every law of compact support is the law of an input satisfying the assumptions (\id{exists\_input}), the error at $s=0$ is the variance of the input (\id{error\_zero}),
and among all square-integrable estimators that use only the observation there is one with this error (\id{Article.error\_attained}) and none with a smaller error (\id{Article.least\_error}). If the assumption that the inputs are bounded is replaced by a finite second moment, then the same formal statement is false. We proved this in Lean as well, using the formal counterexample of \cite{lb}, in the file \href{\leanbase verification/WithoutBound.lean}{\id{verification/WithoutBound}} of the repository given below. It is compiled together with the library of the counterexample.

Table~\ref{tab:formal} lists the declarations. All names are relative to the namespace \id{MMSE}. Some statements are divided among several declarations. The formal statements differ from the text in the following ways.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item The constants are quantified explicitly. Phrases such as \emph{for large $T$} are replaced by the existence of a number $T_1$.
\item Laws are probability measures on $\R$. In Sections~\ref{sec:balance}--\ref{sec:open} the balance point of a law is given as a function together with its derivative, its defining equation, and the limits of $a'$ and $m_\pm$ from Lemma~\ref{balance}. The declaration \id{Bounded.Tilt.Halves.exists\_balance} constructs such a function for every law with the ends $\pm K$, and the balance point is unique. The formal versions of Proposition~\ref{matching} and
Theorem~\ref{coincide} use only the function and its defining equation.
\item The function $H_\rho$ of \eqref{critdef} is replaced by $\ii H_\rho$ plus a constant that does not depend on $\rho$. This changes neither Proposition~\ref{late} nor the notion of a common index, and it multiplies \eqref{diffcrit} by $\ii$.
\item In Sections~\ref{sec:common}--\ref{sec:open} the assumptions that hold throughout a section, and the consequences of earlier statements that are used there, are collected in structures. The declarations \id{Two.exists\_pair}, \id{Two.Pair.track}, \id{Two.Pair.fine} and \id{Two.Pair.won} construct them from two different laws with two different common indices $n\ge0$. The last two also assume that the ends of $\mu$ are not both isolated, which follows from Proposition~\ref{alone}.
\item The convergence of an integral over $[T_0,\infty)$ is sometimes expressed by a bounded primitive.
\item In Lemma~\ref{spreadlemma} the maximum in \eqref{envelope} is taken over an interval of arbitrary finite length.
\end{itemize}
The formal proof has about 41\,000 lines and is available at
\begin{center}\url{https://github.com/JALB-epsilon/mmse-bounded}\end{center}
under the tag \id{\leantag}. The file names in Table~\ref{tab:formal} are links to the declarations in this release.
The kernel of Lean accepts it, using only the axioms \id{propext}, \id{Classical.choice} and \id{Quot.sound}. We also exported the statements in Table~\ref{tab:formal} with their proofs and all their dependencies. Three further checkers, Nanoda, con-ron and con-leche, accepted this export. The remarks between the numbered statements, for example the one on entropy in the introduction, are not part of the formal proof.

Figure~\ref{fig:proof} shows how the numbered statements depend on one another in the text. The formal proof uses a few of the lemmas in other places as well.

{\footnotesize
\begin{longtable}{@{}l@{\hspace{1em}}l@{\hspace{1em}}l@{}}
\caption{The formal versions of the numbered statements.}\label{tab:formal}\\
\hline\noalign{\smallskip}
Statement & Declaration & File\\
\noalign{\smallskip}\hline\noalign{\smallskip}
\endfirsthead
\hline\noalign{\smallskip}
Statement & Declaration & File\\
\noalign{\smallskip}\hline\noalign{\smallskip}
\endhead
\noalign{\smallskip}\hline
\endlastfoot
\hypertarget{lean:main}{Theorem~\ref{main}} & \id{bounded\_inputs} & \src{Two/Final}{85}\\
\hypertarget{lean:separation}{Theorem~\ref{separation}} & \id{bounded\_separate} & \src{Two/Final}{125}\\
\hypertarget{lean:trace}{Proposition~\ref{trace}} & \id{Symm.paired\_trace} & \src{Contour/Balance}{44}\\
\hypertarget{lean:balance}{Lemma~\ref{balance}} & \id{Bounded.Tilt.Halves.exists\_balance} & \src{Bounded/PointBalance}{146}\\*
 & \id{Bounded.Tilt.Balance.tendsto\_shift\_div} & \src{Bounded/Weight}{62}\\*
 & \id{Bounded.Tilt.Balance.tendsto\_spread} & \src{Bounded/Compare}{88}\\
\hypertarget{lean:variance}{Lemma~\ref{variance}} & \id{Bounded.Tilt.Balance.integrable\_spread} & \src{Bounded/PointBalance}{213}\\*
 & \id{Two.rates} & \src{Two/Params}{18}\\*
 & \id{Bounded.Tilt.hasDerivAt\_mean\_abs} & \src{Bounded/Drift}{48}\\*
 & \id{Two.mass\_rate} & \src{Two/Speed}{124}\\*
 & \id{Two.spread\_next} & \src{Two/Params}{126}\\
\hypertarget{lean:framelemma}{Lemma~\ref{frame}} & \id{Article.frame\_eq} & \src{Two/Paper}{133}\\*
 & \id{Article.zero\_eq} & \src{Two/Paper}{212}\\
\hypertarget{lean:index}{Theorem~\ref{index}} & \id{Bounded.Tilt.Ends.index} & \src{Bounded/Index}{186}\\
\hypertarget{lean:late}{Proposition~\ref{late}} & \id{Symm.late} & \src{Match/Late}{35}\\
\hypertarget{lean:matching}{Proposition~\ref{matching}} & \id{Article.matching} & \src{Two/Paper}{424}\\
\hypertarget{lean:coincide}{Theorem~\ref{coincide}} & \id{Article.coincide} & \src{Two/Paper}{124}\\
\hypertarget{lean:localrep}{Lemma~\ref{localrep}} & \id{Bounded.local\_representation} & \src{Bounded/Regular}{109}\\
\hypertarget{lean:motion}{Lemma~\ref{motion}} & \id{Bounded.exists\_displacement} & \src{Bounded/Displace}{53}\\*
 & \id{Bounded.exists\_general} & \src{Bounded/GeneralScale}{60}\\*
 & \id{Bounded.exists\_opposite} & \src{Bounded/OppositeScale}{82}\\
\hypertarget{lean:exit}{Lemma~\ref{exit}} & \id{Bounded.sized\_slice} & \src{Bounded/WronskianSize}{194}\\*
 & \id{Bounded.exists\_exit} & \src{Bounded/Exit}{40}\\*
 & \id{Bounded.exists\_small\_im} & \src{Bounded/SmallMove}{12}\\
\hypertarget{lean:global}{Lemma~\ref{global}} & \id{Bounded.exists\_stay} & \src{Bounded/NoEscape}{61}\\*
 & \id{Bounded.exists\_bound} & \src{Bounded/NoEscape}{113}\\
\hypertarget{lean:box}{Lemma~\ref{box}} & \id{Bounded.exists\_box} & \src{Bounded/BoxHeat}{71}\\
\hypertarget{lean:spreadlemma}{Lemma~\ref{spreadlemma}} & \id{Bounded.lag\_spread} & \src{Bounded/Contact}{107}\\
\hypertarget{lean:sparse}{Lemma~\ref{sparse}} & \id{Bounded.exists\_sparse\_step} & \src{Bounded/SparseStep}{178}\\
\hypertarget{lean:entropy}{Lemma~\ref{entropy}} & \id{Article.relative\_entropy\_le} & \src{Two/Paper}{349}\\
\hypertarget{lean:heights}{Lemma~\ref{heights}} & \id{Bounded.volume\_badHeights\_le} & \src{Bounded/Common}{38}\\
\hypertarget{lean:start}{Proposition~\ref{start}} & \id{Bounded.Tilt.Balance.initial} & \src{Bounded/InitialProof}{26}\\
\hypertarget{lean:params}{Proposition~\ref{params}} & \id{Two.params\_close} & \src{Two/CloseBoth}{94}\\*
 & \id{Two.shift\_close} & \src{Two/CloseBoth}{308}\\
\hypertarget{lean:tails}{Lemma~\ref{tails}} & \id{Article.heat\_diff} & \src{Two/Paper}{313}\\*
 & \id{Two.peak\_sub} & \src{Two/Tails}{168}\\*
 & \id{Two.eq\_of\_tr} & \src{Two/Unique}{51}\\
\hypertarget{lean:diffzero}{Proposition~\ref{diffzero}} & \id{Two.exists\_diff\_zero} & \src{Two/Zero}{95}\\
\hypertarget{lean:flow}{Lemma~\ref{flow}} & \id{Two.seg\_flow} & \src{Two/Segment}{164}\\
\hypertarget{lean:onemode}{Lemma~\ref{onemode}} & \id{Two.Flow.one\_mode} & \src{Two/Share}{184}\\*
 & \id{Two.Flow.winner\_size} & \src{Two/Slower}{58}\\*
 & \id{Two.Flow.slower} & \src{Two/Slower}{81}\\
\hypertarget{lean:rival}{Proposition~\ref{rival}} & \id{Two.Pair.rival} & \src{Two/Rival}{165}\\
\hypertarget{lean:smallness}{Lemma~\ref{smallness}} & \id{Two.disc\_of\_energy} & \src{Two/Three}{297}\\*
 & \id{Two.small\_disc} & \src{Two/Three}{132}\\*
 & \id{Two.small\_grow} & \src{Two/Three}{201}\\
\hypertarget{lean:close}{Proposition~\ref{close}} & \id{Two.Pair.hush} & \src{Two/Quiet}{146}\\*
 & \id{Two.Pair.meet} & \src{Two/Exact}{166}\\*
 & \id{Two.Pair.zeros} & \src{Two/Exact}{237}\\*
 & \id{Two.tied\_small} & \src{Two/Exact}{291}\\
\hypertarget{lean:laplace}{Lemma~\ref{laplace}} & \id{Two.integral\_level\_eq\_zero} & \src{Two/Laplace}{100}\\
\hypertarget{lean:nopure}{Lemma~\ref{nopure}} & \id{Two.no\_pure\_energy} & \src{Two/Energy}{103}\\
\hypertarget{lean:alone}{Proposition~\ref{alone}} & \id{Two.Pair.alone} & \src{Two/Alone}{224}\\
\hypertarget{lean:slow}{Lemma~\ref{slow}} & \id{Two.third\_small} & \src{Two/Slow}{156}\\*
 & \id{Two.spread\_slow} & \src{Two/Slow}{195}\\*
 & \id{Two.spread\_wide} & \src{Two/Slow}{106}\\
\hypertarget{lean:second}{Lemma~\ref{second}} & \id{Two.second} & \src{Two/Second}{188}\\*
 & \id{Two.sharp\_zero} & \src{Two/Sharp}{46}\\
\hypertarget{lean:profile}{Lemma~\ref{profile}} & \id{Two.Won.profile} & \src{Two/Compare}{275}\\*
 & \id{Two.Fine.rate} & \src{Two/Wave}{299}\\
\hypertarget{lean:near}{Lemma~\ref{near}} & \id{Two.near\_segment} & \src{Two/Lens}{570}\\*
 & \id{Two.Won.near\_bound} & \src{Two/Shift}{93}\\
\hypertarget{lean:compare}{Proposition~\ref{compare}} & \id{Two.Won.compare} & \src{Two/Ratio}{224}\\*
 & \id{Two.Won.log\_at} & \src{Two/Ratio}{159}\\*
 & \id{Two.Won.same\_ratio} & \src{Two/Pure}{266}\\
\hypertarget{lean:notail}{Lemma~\ref{notail}} & \id{Two.no\_tail} & \src{Two/Last}{29}\\
\hypertarget{lean:finish}{Proposition~\ref{finish}} & \id{Two.finish} & \src{Two/Finish}{193}\\
\end{longtable}}

%% file: figures/06_proof.tex
\begin{tikzpicture}[x=1cm,y=1cm,
  st/.style={draw=ink!60,rounded corners=2pt,figlabel,fill=white,minimum width=.98cm,minimum height=.46cm,inner sep=1.5pt},
  big/.style={st,fill=ink!16,line width=.8pt,draw=ink},
  dep/.style={-{Stealth[length=4pt]},black!60,line width=.5pt,rounded corners=2.5pt}]
 \fill[black!5,rounded corners=2pt] (0.0,5.75) rectangle (3.5,9.15);
 \fill[black!5,rounded corners=2pt] (4.15,7.55) rectangle (7.75,9.75);
 \fill[black!5,rounded corners=2pt] (4.15,5.5) rectangle (7.75,7.2);
 \fill[black!5,rounded corners=2pt] (0.0,3.3) rectangle (9.95,5.1);
 \fill[black!5,rounded corners=2pt] (7.0,2.45) rectangle (9.95,3.15);
 \fill[black!5,rounded corners=2pt] (10.6,1.7) rectangle (12.4,5.1);
 \fill[black!5,rounded corners=2pt] (12.7,1.9) rectangle (14.5,4.6);
 \fill[black!5,rounded corners=2pt] (0.0,-0.1) rectangle (3.5,2.35);
 \fill[black!5,rounded corners=2pt] (4.15,-1.6) rectangle (10.25,2.35);
 \fill[black!5,rounded corners=2pt] (0.0,-4.2) rectangle (10.25,-2.45);
 \node[st] (localrep) at (0.75,8.0) {\ref{localrep}};
 \node[st] (motion) at (0.75,6.4) {\ref{motion}};
 \node[st] (exit) at (2.75,8.5) {\ref{exit}};
 \node[st] (global) at (2.75,6.2) {\ref{global}};
 \node[st] (entropy) at (4.9,9.25) {\ref{entropy}};
 \node[st] (heights) at (4.9,8.05) {\ref{heights}};
 \node[st] (start) at (7.0,8.65) {\ref{start}};
 \node[st] (spreadlemma) at (4.9,5.95) {\ref{spreadlemma}};
 \node[st] (sparse) at (4.9,6.75) {\ref{sparse}};
 \node[st] (box) at (7.0,6.35) {\ref{box}};
 \node[st] (balance) at (0.75,4.2) {\ref{balance}};
 \node[st] (variance) at (2.85,3.75) {\ref{variance}};
 \node[st] (frame) at (2.85,4.65) {\ref{frame}};
 \node[st] (late) at (7.0,3.75) {\ref{late}};
 \node[big] (index) at (9.2,4.65) {\ref{index}};
 \node[st] (trace) at (9.2,2.8) {\ref{trace}};
 \node[st] (matching) at (11.5,4.2) {\ref{matching}};
 \node[big] (coincide) at (11.5,2.2) {\ref{coincide}};
 \node[big] (main) at (13.6,3.6) {\ref{main}};
 \node[big] (separation) at (13.6,2.4) {\ref{separation}};
 \node[st] (params) at (0.75,1.6) {\ref{params}};
 \node[st] (tails) at (0.75,0.4) {\ref{tails}};
 \node[st] (diffzero) at (2.75,1.1) {\ref{diffzero}};
 \node[st] (flow) at (4.9,1.6) {\ref{flow}};
 \node[st] (onemode) at (4.9,0.65) {\ref{onemode}};
 \node[st] (rival) at (6.6,1.1) {\ref{rival}};
 \node[st] (smallness) at (4.9,-0.25) {\ref{smallness}};
 \node[st] (laplace) at (4.9,-1.15) {\ref{laplace}};
 \node[st] (nopure) at (6.6,-0.7) {\ref{nopure}};
 \node[st] (close) at (9.6,1.1) {\ref{close}};
 \node[st] (alone) at (8.2,-0.25) {\ref{alone}};
 \node[st] (slow) at (0.75,-3.45) {\ref{slow}};
 \node[st] (second) at (2.75,-2.95) {\ref{second}};
 \node[st] (profile) at (4.9,-2.95) {\ref{profile}};
 \node[st] (near) at (6.35,-2.95) {\ref{near}};
 \node[st] (compare) at (7.8,-2.95) {\ref{compare}};
 \node[st] (notail) at (7.8,-3.75) {\ref{notail}};
 \node[st] (finish) at (9.5,-3.35) {\ref{finish}};
 \coordinate (hub) at (1.75,7.2);
 \draw[dep] (hub)--(exit);
 \draw[dep,-] (motion)--(hub);
 \draw[dep] (hub)--(global);
 \draw[dep,-] (localrep)--(hub);
 \draw[dep] (entropy)--(start);
 \draw[dep] (exit)--(start);
 \draw[dep] (heights)--(start);
 \draw[dep] (variance.east)-|(3.82,5.5)|-(5.5,7.375)-|(start.south);
 \draw[dep] (hub)--(sparse);
 \draw[dep] (sparse)--(box);
 \draw[dep] (spreadlemma)--(box);
 \draw[dep] (balance)--(variance);
 \draw[dep] (balance)--(frame);
 \draw[dep] (global)--(late);
 \draw[dep] (box)--(index);
 \draw[dep] (frame)--(index);
 \draw[dep] (start)--(index);
 \draw[dep] (index)--(matching);
 \draw[dep] (late)--(matching);
 \draw[dep] (trace)--(matching);
 \draw[dep] (finish)--(coincide);
 \draw[dep] (coincide)--(main);
 \draw[dep] (matching)--(main);
 \draw[dep] (main)--(separation);
 \draw[dep] (frame.south west)--(params);
 \draw[dep] (variance)--(params);
 \draw[dep] (params)--(diffzero);
 \draw[dep] (tails)--(diffzero);
 \draw[dep] (diffzero)--(rival);
 \draw[dep] (flow)--(rival);
 \draw[dep] (onemode)--(rival);
 \draw[dep] (laplace)--(nopure);
 \draw[dep] (smallness)--(nopure);
 \draw[dep] (rival)--(close);
 \draw[dep] (smallness)--(close);
 \draw[dep] (nopure)--(alone);
 \draw[dep] (rival)--(alone);
 \draw[dep] (alone.south)--(8.2,-1.9)-|(slow.north);
 \draw[dep] (slow)--(second);
 \draw[dep] (close.south)--(9.6,-2.15)-|(profile.north);
 \draw[dep] (second)--(profile);
 \draw[dep] (profile)--(near);
 \draw[dep] (near)--(compare);
 \draw[dep] (slow)--(notail);
 \draw[dep] (compare)--(finish);
 \draw[dep] (notail)--(finish);
 \fill[black!60] (hub) circle (1.3pt);
 \node[figlabel,black!65,anchor=north west,inner sep=2.5pt] at (0.05,9.10) {Section~\ref{sec:motion}};
 \node[figlabel,black!65,anchor=north east,inner sep=2.5pt] at (7.70,9.70) {Section~\ref{sec:passages}};
 \node[figlabel,black!65,anchor=south east,inner sep=2.5pt] at (7.70,5.55) {Section~\ref{sec:box}};
 \node[figlabel,black!65,anchor=north west,inner sep=2.5pt] at (0.05,5.05) {Section~\ref{sec:balance}};
 \node[figlabel,black!65,anchor=west,inner sep=2.5pt] at (7.05,2.80) {Section~\ref{sec:contour}};
 \node[figlabel,black!65,anchor=north,inner sep=2.5pt] at (11.50,5.05) {Section~\ref{sec:matching}};
 \node[figlabel,black!65,anchor=north,inner sep=2.5pt] at (13.60,4.55) {Section~\ref{sec:intro}};
 \node[figlabel,black!65,anchor=north east,inner sep=2.5pt] at (3.45,2.30) {Section~\ref{sec:common}};
 \node[figlabel,black!65,anchor=north west,inner sep=2.5pt] at (4.20,2.30) {Section~\ref{sec:modes}};
 \node[figlabel,black!65,anchor=south west,inner sep=2.5pt] at (0.05,-4.15) {Section~\ref{sec:open}};
\end{tikzpicture}

%% file: sections/12_declarations.tex
\section*{Acknowledgements}
I thank Lawrence Berkeley National Laboratory, the Department of Statistics at UC Berkeley, and the International Computer Science Institute for providing a stimulating
research environment.

\section*{Statements and declarations}

\noindent\textbf{Funding.} No funding was received for this work.

\smallskip
\noindent\textbf{Competing interests.} The author has no competing interests to declare.

\smallskip
\noindent\textbf{Data and code availability.} No data sets were generated or analyzed. The repository and the tag of the Lean formalization are given in Section~\ref{sec:formal}.

\smallskip
\noindent\textbf{Use of AI tools.} I orchestrated the work: I gave ideas, made the connections with my earlier papers \cite{bmsgauss,lb}, pointed out the directions to follow, and cut the branches that led nowhere. Large language models were used extensively under this guidance. I used OpenAI's Astra~6.3 and Anthropic's Claude Fable~5.2, Claude Opus~5.5 and Claude Opus~5.6 to develop and check the mathematics and to write a first draft of the proof. Most of the Lean proofs were written by Claude Opus~5.6 in Claude Code. During the formalization several steps of the draft were replaced by simpler ones. Claude Opus~5.6 then wrote the present text, following the formal proof, drew the figures, and compared each numbered statement with its formal version. Google's Gemini~4 Neon revised the prose. I take full responsibility for the results and their presentation.